\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Ql}{\QQ_\ell}
\newcommand{\Zl}{\ZZ_\ell}
\newcommand{\Qlbar}{\overline{\QQ}_\ell}
\newcommand{\Fl}{\FF_\ell}

\newcommand{\GQ}{G_{\QQ}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\End}{\mathrm{End}}

\newcommand{\Tr}{\mathrm{Tr}}

\newcommand{\disc}{\mathrm{disc}}

\newcommand{\rk}{\mathrm{rk}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\lift}{\mathcal{A}_*}
\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{computation}{Computation}{Computations}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\begin{document}
\title[Integral cycles and periods of a reciprocal pencil]{Integral cycles, monodromy and differentiated periods of a reciprocal double octic pencil}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}

\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}

\dedicatory{Research manuscript}
\date{1 January 2027}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Integral cycles, monodromy and differentiated periods of a reciprocal double octic pencil}}
\begin{abstract}
We study an explicit pencil of finite covers associated with eight
planes in projective three-space. We determine the joint geometric
monodromy on the two summands of middle cohomology, including
adelic openness and the exact integral image $\Gamma_0(4)$ in rank
two. We obtain the integral Hodge conjecture on all powers of a
very general fibre and represent the generic integral Tate classes
over a constant extension of degree eight. We determine the cyclic
locus for the order-ten Picard--Fuchs equation. Its action on
constant terms of level $s$ has exact Gauss valuation $s$ for all
sufficiently large primes, and a comparison of two levels gains
a further $s$ digits. We extend the coefficient estimates to
cyclic covers of mixed degrees and to minors along character orbits.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}\label{sec:main}

A one-parameter variation can determine both the cycles that persist
on a very general fibre and congruences between successive truncations of
its period. Here the same geometric transvection supplies irreducibility
for the period calculation and the large geometric group required by the
cycle argument. The latter also requires the precise integral position
of a rank-two plane in a unimodular lattice. At the prime two the two
rational projectors cannot simply be applied to integral classes.
We address this point by evaluating symplectic invariants on a pair
of auxiliary vectors before reducing the pairing.

The branch construction and the elliptic interpretation come from
\cite{SevenVIII,SevenIX,SevenX}. Our questions concern integral
monodromy, all powers of the smooth cover and the differential
precision of the resulting family. The last question is related to
the coefficient congruences of Mellit and Vlasenko \cite{R7MV}
and Varchenko and Zudilin \cite{R7VZ}. We apply the digit expansion
to a differential relation whose constant term in a formal parameter
vanishes in de Rham cohomology.
\subsection{Setting and standing facts}\label{ss:setting}
We recall the geometry and specify the normalisations of Frobenius and the projectors. Let
\begin{equation}\label{eq:lift}
 \lift=\bigl((a_i,b_i)\bigr)_{1\le i\le4}=\bigl((1,2),\ (1,-9),\ (1,\tfrac79),\ (\tfrac17,-\tfrac12)\bigr),
 \qquad A_i=a_ib_i,\qquad \prod_{i=1}^4A_i=1 ,
\end{equation}
and $f_i(z)=(1-a_iz)(1-b_iz)$. Let $X$ be the smooth projective toric threefold of~\cite[Section~4]{SevenVIII}, a
small resolution of the closure in $(\mathbb P^1)^4$ of the torus $z_1z_2z_3z_4=1$, and let $Y\to X$ be the
smooth projective cover with group $\Delta_{\rm cov}=\{\pm1\}^4$ constructed there, given over the torus by the four
equations $y_i^2=f_i(z_i)$; it is defined over $\QQ$. Let $\chi\colon\Delta_{\rm cov}\to\{\pm1\}$ be the product of the
four coordinates and $e_\chi=\frac1{16}\sum_{\sigma\in\Delta_{\rm cov}}\chi(\sigma)\sigma^*$. The quotient of $Y$ by the
kernel of $\chi$ is the double cover $w^2=f_1(z_1)f_2(z_2)f_3(z_3)f_4(z_4)$ of $X$. In the coordinates
$z_i=x_{i+1}/x_i$ on $\mathbb P^3$, the indices being read modulo four, one has
$\prod_if_i(z_i)=(x_1x_2x_3x_4)^{-2}\prod_i(x_i-a_ix_{i+1})(x_i-b_ix_{i+1})$, so this double cover is birational
to the double octic
\[
 w^2=\prod_{i=1}^4(x_i-a_ix_{i+1})(x_i-b_ix_{i+1}),
\]
which is called \emph{reciprocal} because $\prod_iA_i=1$~\cite{SevenX}.
Our statements on powers of $Y$ concern the smooth cover obtained
by adjoining the four square roots separately. A statement about
all classes on a resolution of its double-cover quotient would
also require an analysis of the exceptional divisors of that resolution.
We use the following geometric facts.
\begin{enumerate}[label=\textup{(F\arabic*)},ref=\textup{(F\arabic*)},leftmargin=11mm]
\item\label{F1} \emph{The involution and the two factors}~\cite[Section~3 and Theorems~3.1, 5.1, 6.1]{SevenX}.
 Since $f_i(1/(A_iz))=f_i(z)/(A_iz^2)$, the map $z_i\mapsto1/(A_iz_i)$ preserves the torus and the branch
 locus. It extends to $X$ and lifts to an automorphism $J$ of $Y$ with $J^2=\id$, defined over
 $K=\QQ(\gamma_1,\gamma_2,\gamma_3)$ by $y_i\mapsto y_i/(\gamma_iz_i)$, where $\gamma_i^2=A_i$ and
 $\gamma_1\gamma_2\gamma_3\gamma_4=1$; it commutes with $\Delta_{\rm cov}$, and its conjugate by an element of
 $\Gal(K/\QQ)$ is $J\circ\sigma$ with $\sigma\in\Delta_{\rm cov}$, $\chi(\sigma)=1$. The operators
 $e_\pm=\frac12e_\chi(1\pm J^*)$ are therefore orthogonal idempotent correspondences of $Y$ defined over $\QQ$,
 with coefficients in $\ZZ[\frac12]$, and for every prime $\ell$
 \[
  W_\ell:=e_-H^3_{\et}(Y_{\Qbar},\Ql),\qquad U_\ell:=e_+H^3_{\et}(Y_{\Qbar},\Ql)\cong H^1_{\et}(E_{\Qbar},\Ql)(-1)
 \]
 have dimensions $10$ and $2$, where $E\colon y^2=\tfrac{10}{7}\,x(x-1)(x-\tfrac{35}{3})$.
\item\label{F2} \emph{Concentration and Hodge numbers}~\cite[Proposition~4.2]{SevenVIII},
 \cite[Theorem~3.1]{SevenX}. The projector $e_\chi$ is zero on $H^k(Y)$ for $k\ne3$. The Hodge structure
 $e_-H^3(Y(\CC),\QQ)$ has Hodge numbers $h^{3,0}=h^{0,3}=1$, $h^{2,1}=h^{1,2}=4$.
\item\label{F3} \emph{Pairing.} The cup product restricts to a perfect alternating pairing
 $W_\ell\times W_\ell\to\Ql(-3)$, equivariant for $\GQ=\Gal(\Qbar/\QQ)$, and $W_\ell$, $U_\ell$ are orthogonal;
 this follows from \ref{F1}, because automorphisms preserve the cup product.
\item\label{F4} \emph{Good reduction and traces}~\cite[Theorem~A and Proposition~7.1]{SevenIX},
 \cite[Section~4, Theorem~5.1 and Proposition~7.1]{SevenX}. For a prime $p\notin S_0=\{2,3,5,7\}$ the reductions of the rows
 satisfy $a_ib_i\not\equiv0$, $a_i\not\equiv b_i$ and $s_1s_2s_3s_4\not\equiv1$ for all choices
 $s_i\in\{a_i,b_i\}$; under these conditions the construction of $Y$, with the action of $\Delta_{\rm cov}$, gives a
 smooth projective scheme over $\ZZ_{(p)}$. Here $J$ itself is taken
 after adjoining the $\gamma_i$, a finite \'etale extension at these
 primes since $2$ and the $A_i$ are units. On the two charts of a row
 inversion exchanges $y_i$ and $y_i/z_i$ up to units. On the base
 it interchanges zero and infinity and preserves the resolving fan.
 The sign computation in \ref{F1} descends $e_\chi J^*$ and hence
 both rational projectors to the original base. For $p\notin S_0$, $r\ge1$, $q=p^r$ and $\ell\ne p$, put
 $a_q(E)=q+1-\# E(\FF_q)$. Then
 \begin{equation}\label{eq:traces}
  \Tr(F_p^r\mid W_\ell)=\tfrac12(D_q-C_q),\qquad \Tr(F_p^r\mid U_\ell)=-\tfrac12(C_q+D_q)=q\,a_q(E),
 \end{equation}
 where $F_p$ is a geometric Frobenius element, $C_q$ is the sum in~\cite[Proposition~7.1]{SevenIX} and
 $D_q$ its twisted analogue~\cite[Section~4]{SevenX}; both are recalled in \cref{ss:data}. The twisted trace identity is proved in \cref{lem:twisted}.
\end{enumerate}
The following consequences of these geometric facts are proved in \cref{ss:general}.
\begin{enumerate}[label=\textup{(P\arabic*)},ref=\textup{(P\arabic*)},leftmargin=11mm]
\item\label{P1} For $p\notin S_0$ and $\ell\ne p$, $W_\ell$ is unramified at $p$ and
 $P_p(X)=\det(X-F_p\mid W_\ell)\in\ZZ[X]$ does not depend on $\ell$; its roots have complex absolute value
 $p^{3/2}$. The same polynomial is the characteristic polynomial of the crystalline Frobenius on
 $D_{\cris}(W_p)$.
\item\label{P2} $\GQ$ acts on $W_\ell$ through $\GSp(W_\ell)$ with multiplier $\chi_\ell^{-3}$, where
 $\chi_\ell$ is the cyclotomic character; $F_p$ has multiplier $p^3$, and
 \begin{equation}\label{eq:Rp}
  P_p(X)=X^5\,R_p\bigl(X+p^3/X\bigr),\qquad R_p\in\ZZ[Y]\ \text{monic of degree }5 .
 \end{equation}
\item\label{P3} $W_\ell$ is de~Rham at $\ell$ with Hodge--Tate weights (giving $\Ql(1)$ weight $-1$) $0,1,1,1,1,2,2,2,2,3$; in particular
 $\dim_{\Ql}\operatorname{gr}^0D_{\dR}(W_\ell)=1$. For $\ell\notin S_0$ it is crystalline.
\end{enumerate}
The \emph{algebraic monodromy group} $G_\ell\subset\GSp(W_\ell)$ is the Zariski closure of the image of $\GQ$.
The Frobenius polynomials $P_p$ were computed for the ten primes $11\le p\le43$ (\cref{tab:frob}).

Write $\rho_\ell$ for the action on $W_\ell$ and $\mu$ for the multiplier
of a symplectic similitude. For a good prime $p\ne\ell$ abbreviate
$w_r(p)=\Tr(F_p^r\mid W_\ell)$ to $w_r$ when $p$ is fixed. The middle cohomology
and its rational summands are denoted by $H$, $W$, $U$ if a realisation is clear.
The primitive lattices $M_W,M_U$ are obtained by intersection with the
integral middle cohomology modulo torsion. If $V$ has an alternating
pairing, $P_V$ denotes its inverse pairing tensor, with the sign convention
fixed by duality. For a basis $(v_i)$ and the dual basis $(v^i)$
with $\langle v_i,v^j\rangle=\delta_{ij}$ we use
$\sum_i v_i\otimes v^i$ for the tensor, suppressing its Tate twist.
Reversing its two factors reverses its sign and does not change the
lattice generated by its placements.

\subsection{Main results on the reciprocal pencil}\label{ss:r5main}
Keep the first three rows of \eqref{eq:lift}. Replace the last by
$(u/7,-1/(2u))$. The base $C$ is $\Gm$ with $2u^2+7=0$ and
$u=7/s$ removed, where $s$ runs over the products of one entry
from each of the first three rows. Write $\eta$ for its generic
point and use the same symbols for the summands in the family.
The fibre at $u=1$ recovers \eqref{eq:lift}. Let $Y_\eta$ denote the cover
over $\QQ(u)$ and recall $K=\QQ(\sqrt2,i,\sqrt7)$.
For the cokernel over a field the target consists of classes fixed
by its absolute Galois group. In $\SL_2(\ZZ)$ write $\Gamma_0(4)$ for the subgroup with lower
left entry divisible by four.

\begin{maintheorem}[Joint monodromy and cycles on the pencil]\label{thm:pencilmain}
At every prime $\ell$, the geometric and arithmetic algebraic monodromy
groups on the generic $W_\ell\oplus U_\ell$ are respectively
\[
       \Sp_{10}\times\SL_2,\qquad
       \GSp_{10}\times_{\Gm}\GL_2 .
\]
In a basis of the primitive rank-two Betti lattice the topological
image is $\Gamma_0(4)$, of index six in $\SL_2(\ZZ)$. The joint
geometric adelic image is open in the product of the isometry
groups of the two primitive lattices. The arithmetic adelic image
is open in the group of integral similitude pairs whose common
multiplier is a cube in $\widehat{\ZZ}^{\,\times}$.
For every $m,c$, all classes in
$H^{2c}_{\et}(Y_{\bar\eta}^{m},\Zl(c))$ fixed over a finite extension of
$\QQ(u)$ are represented over $K(u)$ with $\Zl$-coefficients.
Over $\QQ(u)$ the cokernel for invariant classes is killed by eight
and is zero for odd $\ell$.
For all but countably many complex parameters, the integral Hodge
conjecture holds for all powers of the cover in all codimensions.
The latter conclusion also holds outside a countable union of proper
algebraic subvarieties in the full nondegenerate reciprocal parameter
space with ordered rows.
\end{maintheorem}

See \cref{thm:r5pencil,ss:r5both,cor:r5special,thm:jointadelic}. For a fixed finite list of primes
and a degree bound, \cref{cor:r5CT} gives only finitely many exceptional
closed points for full algebraic monodromy on $W$.
On the pencil let $\nabla$ denote the Gauss--Manin connection.
Its restrictions to the two projector images on middle de Rham
cohomology define the differential module
$M=W_{\mathrm{dR}}\oplus U_{\mathrm{dR}}$ over
$F=\QQ(u)$ and write $\mathfrak g$ for the direct sum of the
infinitesimal isometry algebras of its two alternating forms.
For $\partial=d/du$ let
$\psi_p=\nabla_\partial^p-\nabla_{\partial^p}$ denote the
$p$-curvature of $M$ at the generic point in characteristic $p$.
For a fixed subspace $\mathcal V$ of $\End_F(M)$, its reduction
$\mathcal V_p$ is the $\FF_p(u)$-span of the reductions of a basis
outside the finite set of primes of bad denominators or rank loss.
A change of basis and its inverse reduce for all large $p$, so
the assertion below is independent of these choices.

\begin{maintheorem}[Detection on the pencil]\label{thm:curvpencil}
For each fixed $F$-linear subspace $\mathcal V\subset\End_F(M)$,
\[
 \psi_p\in\mathcal V_p\ \text{for infinitely many }p
 \quad\Longleftrightarrow\quad
 \mathfrak g=\mathfrak{sp}_{10}\oplus\mathfrak{sl}_2\ \subset\mathcal V .
\]
In that case the containment modulo $p$ holds for all large $p$.
\end{maintheorem}

See \cref{ss:curvejet,cor:curvtensor} for the proof and the tensor
consequence.

Write $\omega=(d\log z_1\wedge d\log z_2\wedge d\log z_3)/
(y_1y_2y_3y_4)$. The connection differentiates along $u$.
Cyclicity through order $j$ means that the successive covariant
derivatives of orders $0,\ldots,j$ span the fibre in question.
The primitive exterior square of $W$ is the kernel of contraction
by the alternating form on $\bigwedge^2 W$.

\begin{maintheorem}[Central cyclicity]\label{thm:central6}
On the pencil \eqref{eq:r5pencil} the holomorphic form is cyclic
through derivative order nine except at the six conjugate zeros
of \eqref{eq:sextic6}, where order ten suffices. At the original
fibre the wedge of the form with its first derivative is cyclic
through order $43$ on the primitive exterior square.
\end{maintheorem}
See \cref{thm:pf6,prop:cyclic44} for the proofs. The local count in
\cref{cor:disc6} concerns possible exceptional lifts, including the
central lift. Cyclicity for the connection does not decide cyclicity
for the Frobenius operator of a single fibre.
\begin{maintheorem}[Differentiated periods]\label{thm:R7D}
On the reciprocal pencil, set $z_4=(z_1z_2z_3)^{-1}$ and put
\[
 H_s=\operatorname{CT}_{z_1,z_2,z_3}\prod_{i=1}^4 f_i(z_i)^{(p^s-1)/2}
 \quad(s\ge0),\qquad T_s=\mathcal D H_s .
\]
Here $\operatorname{CT}$ extracts the coefficient of the zero exponent
and $\mathcal D$ is the order-ten operator given by the minimal
relation among the derivatives of $\omega$, with denominators cleared
and all common factors in $\ZZ[u]$ removed as in \cref{cor:hasse6}. For every sufficiently large
$p$ and all $s\ge1$ one has, coefficient by coefficient,
\[
 T_{s+1}(u)H_{s-1}(u^p)
       \equiv p\,T_s(u)H_s(u^p)\pmod{p^{2s+1}},
 \qquad v_p(T_s)=s
\]
where the valuation is the minimum over coefficients.
\end{maintheorem}
The congruence extends to an arbitrary number $d\ge3$ of cyclic
rows and allows mixed orders of the covers. The support argument
in \cref{thm:R7geom} uses the boundary residues of a logarithmic
primitive. The exact valuation in \cref{thm:R7exactpf} uses the
particular reciprocal pencil. Neither assertion identifies a
crystalline Frobenius matrix from the scalar equation.

For the extension to several moving Cartier spaces see
\cref{thm:minors8,thm:orbit8,prop:hodge8}. The scalar estimate in
\cref{thm:hyper8} has an explicit equality criterion on each phase.

\section{Proof strategy and dependencies}\label{strategy}
\begin{center}
\begin{tikzpicture}[node distance=8mm, every node/.style={font=\footnotesize,align=center},
 pnode/.style={draw,rounded corners=2pt,text width=40mm,minimum height=13mm,inner sep=2pt},
 ext/.style={pnode,draw=citeblue,dashed},
 main/.style={pnode,thick,fill=black!6},
 flow/.style={-{Stealth[length=1.8mm]},thin}]
\node[ext] (n0) at (0.0,0) {Cover and projectors\\\cite{SevenVIII,SevenIX,SevenX}};
\node[ext] (n1) at (5.15,0) {Picard--Lefschetz\\\cite{R5SGA}};
\node[ext] (n2) at (10.3,0) {Digit expansions\\\cite{R7MV,R7VZ}};
\node[pnode] (n3) at (0.0,-2) {The section at $1$\\\cref{prop:three}};
\node[pnode] (n4) at (5.15,-2) {Vanishing cycle\\\cref{thm:r5pencil}};
\node[pnode] (n5) at (10.3,-2) {Variable minors\\\cref{thm:minors8}};
\node[pnode] (n6) at (0.0,-4) {Integral lattices\\\cref{thm:boundary,thm:allpairs}};
\node[main] (n7) at (5.15,-4) {Joint image and cycles\\\cref{thm:pencilmain}};
\node[main] (n8) at (10.3,-4) {Cyclicity\\\cref{thm:central6}};
\node[ext] (n9) at (0.0,-6) {Hodge loci and bounded degree\\\cite{R5CDK,R5CT}};
\node[main] (n10) at (5.15,-6) {$p$-curvature\\\cref{thm:curvpencil}};
\node[main] (n11) at (10.3,-6) {Differential precision\\\cref{thm:R7D,thm:hyper8}};
\draw[flow] (n0) -- (n3);
\draw[flow] (n1) -- (n4);
\draw[flow] (n2) -- (n5);
\draw[flow] (n3) -- (n4);
\draw[flow] (n4) -- (n7);
\draw[flow] (n4) -- (n8);
\draw[flow] (n6) -- (n7);
\draw[flow] (n9) -- (n7);
\draw[flow] (n7) -- (n10);
\draw[flow] (n8) -- (n11);
\draw[flow] (n5.east) -- ++(0.24,0) |- (n11.east);
\end{tikzpicture}

\small Dashed boxes indicate external inputs. Arrows point from an input
to its use. Shaded boxes identify the principal conclusions.
\end{center}

The lattice calculation uses only the cover and its involution.
In \cref{ss:r5both} we combine it with the joint group and the
Hodge locus theorem. The specialisation statement uses
\cite[Theorem~1.1]{R5CT}. The scalar order-ten equation requires
only the large monodromy in rank ten. The path argument and the
two-level comparison share the same telescoping identity, while
the exact single-level valuation uses a separate calculation
with the leading coefficients of the period operator.
\section{Frobenius polynomials and Frobenius tori}\label{sec:data}

The properties \ref{P1}, \ref{P2}, \ref{P3} are derived from the standing facts; the ten Frobenius
polynomials are listed with the checks they were subjected to; and their Galois groups are determined, which
gives Frobenius tori of maximal rank.

\subsection{General facts}\label{ss:general}
The three properties follow from standard theorems.

\emph{Proof of \ref{P1}.} Let $p\notin S_0$ and let $Y_p$ be the reduction modulo $p$ of the smooth projective
model of \ref{F4}. For $\ell\ne p$, smooth and proper base change shows that $H^k_{\et}(Y_{\Qbar},\Ql)$ is
unramified at $p$ and isomorphic, compatibly with $\Delta_{\rm cov}$, with $J$ and with Frobenius, to
$H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)$. The correspondence $e_-=e_-e_\chi$ is zero on $H^k$ for $k\ne3$ by
\ref{F2}, so by the Lefschetz trace formula for correspondences
\[
 \Tr(F_p^r\mid W_\ell)=-\sum_k(-1)^k\Tr\bigl(F_p^r\circ e_-\mid H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)\bigr)
\]
is, up to the factor $-\frac1{32}$, the intersection number on $Y_p\times Y_p$ of the graph of the $r$-th power
of the Frobenius endomorphism with the transpose of the integral graph combination $E_-=32e_-$: a rational number
independent of $\ell$. Hence $P_p\in\QQ[X]$ does not depend on $\ell$. Its roots are eigenvalues of $F_p$ on
$H^3$ of a smooth projective variety over $\FF_p$, so they are algebraic integers of absolute value $p^{3/2}$
by Deligne~\cite{DeligneWeilII}, and $P_p\in\ZZ[X]$.

For the crystalline statement, recall that the crystalline cohomology of $Y_p$ is a Weil cohomology with a
Lefschetz trace formula, and that the K\"unneth projectors $\pi_k$ of $Y_p$ are algebraic, by Katz and
Messing~\cite[Theorem~2]{KatzMessing}. The trace of the idempotent induced by $e_-\circ\pi_k$ on $H^k_{\cris}$ is
$(-1)^k$ times an intersection number, hence equal to the trace of $e_-$ on $H^k_{\et}$, which is zero for
$k\ne3$; an idempotent of trace zero is zero. So $e_-$ vanishes on $H^k_{\cris}$ for $k\ne3$, and the Lefschetz
formula expresses the traces of the powers of the Frobenius endomorphism on $e_-H^3_{\cris}$ by the same
intersection numbers as above. By the crystalline comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $D_{\cris}(W_p)=e_-H^3_{\cris}(Y_p)\otimes\QQ$, with its Frobenius. Hence $P_p$ is the
characteristic polynomial of the crystalline Frobenius on $D_{\cris}(W_p)$.

\emph{Proof of \ref{P2}.} The cup product is $\GQ$-equivariant with values in $\Ql(-3)$, on which $\GQ$ acts by
$\chi_\ell^{-3}$ and $F_p$ by $p^3$. For $A\in\GSp_{10}$ with multiplier $m$, the top exterior
power of the alternating form, taken as the fifth wedge power, gives
$\det A=m^5$. The defining matrix identity conjugates $A$ to
$m\,{}^t A^{-1}$. Hence the eigenvalues of $A$ are permuted
by $\alpha\mapsto m/\alpha$, so $\det(X-A)=\sum_{i=0}^{10}c_iX^{10-i}$ satisfies $c_{10-i}=m^{5-i}c_i$ and
\[
 X^{-5}\det(X-A)=c_5+\sum_{i=0}^4c_i\Bigl(X^{5-i}+\bigl(\tfrac mX\bigr)^{5-i}\Bigr).
\]
Since $X^k+(m/X)^k$ is a monic polynomial of degree $k$ in $Y=X+m/X$ with coefficients in $\ZZ[m]$, this
is $R(Y)$ for a monic quintic $R$ with coefficients in $\ZZ[m,c_1,\dots,c_5]$. With $A=\rho_\ell(F_p)$ and
$m=p^3$ this is~\eqref{eq:Rp}.

\emph{Proof of \ref{P3}.} By the de~Rham comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $W_\ell$ is de~Rham at $\ell$ and $D_{\dR}(W_\ell)=e_-H^3_{\dR}(Y/\QQ)\otimes\Ql$ with its Hodge
filtration, whose graded pieces have the dimensions $1,4,4,1$ given by \ref{F2}. For $\ell\notin S_0$ the
variety $Y$ has good reduction at $\ell$ by \ref{F4}, and $W_\ell$ is crystalline. \qed

\subsection{The ten polynomials}\label{ss:data}
For $q=p^r$ let $\eta_q$ be the quadratic character of $\FF_q^\times$ extended by zero, $f_i(z)=(1-a_iz)(1-b_iz)$,
$\varepsilon_i=\eta_q(A_i)$, $e_k$ the elementary symmetric functions of $\varepsilon_1,\dots,\varepsilon_4$, and
\[
 T_q=\sum_{\substack{z\in(\FF_q^\times)^4\\ z_1z_2z_3z_4=1}}\prod_{i=1}^4\eta_q\bigl(f_i(z_i)\bigr),\qquad
 C_q=T_q+e_1+(q+1)e_2+e_3 .
\]
The sum $D_q$ is the analogue of $T_q$ on the norm-one torus: the $z_i$ run through the elements of
$\FF_{q^2}^\times$ with $z_i^{q+1}=1/A_i$ and $z_1z_2z_3z_4=1$, and the character is $\eta_q$ of the values
$A_i\Tr_{\FF_{q^2}/\FF_q}(z_i)-a_i-b_i\in\FF_q$~\cite[Section~4]{SevenX}. Both sums are fourfold convolutions on
cyclic groups, of orders $q-1$ and $q+1$, and were evaluated for $r\le5$ and $11\le p\le43$
for the table below. The programs in \cref{sec:code} need only the split
sum. Indeed it suffices to compute
$T_q$ and $a_q(E)$ and use $w_r=-C_q-q a_q(E)$. The traces~\eqref{eq:traces} for $r\le5$ determine $P_p$ by Newton's
identities and the functional equation.

\begin{lemma}[Twisted trace by fixed points]\label{lem:twisted}
At every odd good reduction and for all extensions of size $q$,
$\Tr(F_q J^*\mid e_\chi H^3)=-D_q$. In $d$ reciprocal rows the alternating
trace on the product-character part is the analogous twisted sum. When that
part is concentrated in the middle its trace has sign $(-1)^{d-1}$.
\end{lemma}
\begin{proof}
On geometric points first apply the $q$-power endomorphism, then $J$,
then $\sigma\in\Delta_{\rm cov}$. The trace formula applies over the algebraic closure
even when $J$ is not rational over the base field. All fixed points are simple
because the differential of Frobenius is zero. There are none on the boundary,
since a zero in any row is sent to a pole and conversely. On the torus the
fixed base coordinates satisfy $z_i^{q+1}=1/A_i$ and $\prod z_i=1$.
In particular they are in $\FF_{q^2}$.
If some $y_i=0$, the two choices of $\sigma_i$ cancel in the signed sum.
Otherwise each of the $2^d$ lifts has exactly one choice of signs, since
\[
 \sigma_i=\gamma_i z_i y_i^{q-1},\qquad
 (\gamma_i z_i y_i^{q-1})^2=A_i z_i^2 f_i(z_i^q)/f_i(z_i)=1 .
\]
The product is $(\prod y_i)^{q-1}$, independent of the lift. Now
$f_i(z_i)/z_i=A_i(z_i+z_i^q)-a_i-b_i$ is rational over $\FF_q$ and
$\prod_i f_i(z_i)=\prod_i(f_i(z_i)/z_i)$. Hence the product of signs equals
the quadratic character in $D_q$. Dividing the weighted count by $2^d$ gives
the alternating trace, by cyclic invariance of trace and the definition of
$e_\chi$. Apply \ref{F2} in four rows. Together with the untwisted identity
of \cite[Proposition~7.1]{SevenIX} this proves the two projector formulas
in \eqref{eq:traces} independently of the identification with $E$.
The cited proposition is stated for $\ell\ne 2,p$. To include $\ell=2$,
apply the trace formula to the rational sum of graphs
$e_\chi=2^{-4}\sum_{\sigma\in\Delta_{\rm cov}}\chi(\sigma)\sigma^*$ composed
with Frobenius. Its alternating trace is independent of $\ell\ne p$,
as it is the same weighted sum of intersection numbers. By \ref{F2} and
smooth proper base change only degree three occurs. The denominator
$16$ is invertible in $\QQ_2$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrl@{}}
\toprule
$p$ & $w_1(p)$ & $a_p(E)$ & coefficients of $Y^4,Y^3,Y^2,Y,1$ in $R_p$\\
\midrule
$11$ & $-148$ & $4$ & $(148,\ 5\,280,\ -170\,368,\ -13\,970\,176,\ -224\,885\,760)$\\
$13$ & $-14$ & $2$ & $(14,\ -12\,792,\ -100\,048,\ 37\,436\,880,\ -114\,244\,000)$\\
$17$ & $-2$ & $6$ & $(2,\ -23\,256,\ 4\,624,\ 114\,846\,288,\ -1\,077\,086\,816)$\\
$19$ & $96$ & $0$ & $(-96,\ -20\,064,\ 1\,755\,904,\ 26\,338\,560,\ -2\,668\,974\,080)$\\
$23$ & $-168$ & $8$ & $(168,\ -41\,952,\ -7\,583\,744,\ -65\,409\,792,\ 10\,889\,172\,992)$\\
$29$ & $-150$ & $10$ & $(150,\ -66\,584,\ -9\,109\,712,\ 655\,966\,544,\ 61\,176\,977\,376)$\\
$31$ & $232$ & $-8$ & $(-232,\ -117\,056,\ 24\,109\,568,\ 1\,464\,287\,232,\ -121\,047\,744\,512)$\\
$37$ & $146$ & $2$ & $(-146,\ -222\,296,\ 30\,818\,928,\ 6\,231\,534\,672,\ 199\,290\,784\,096)$\\
$41$ & $6$ & $-2$ & $(-6,\ -279\,128,\ 779\,984,\ 14\,270\,506\,576,\ -281\,310\,159\,072)$\\
$43$ & $264$ & $-8$ & $(-264,\ -360\,512,\ 79\,048\,448,\ 31\,263\,424\,512,\ -5\,881\,431\,736\,320)$\\
\bottomrule
\end{tabular}
\caption{The Frobenius quintics $R_p$ of the fibre $\lift$, with $P_p(X)=X^5R_p(X+p^3/X)$,
$w_1(p)=\Tr(F_p\mid W_\ell)$, and the trace $a_p(E)$ of the elliptic factor.}\label{tab:frob}
\end{table}

\begin{computation}\label{comp:frob}
For the ten primes $11\le p\le43$ and $r\le5$: (a) the two direct sums were compared to an integer
convolution calculation through $p=31$. The direct floating-point calculations are
consistency checks. For the larger primes the integer route uses only $T_q$ and
the elliptic recurrence, avoiding any rounding assumption on $D_q$. (b) the second identity
of~\eqref{eq:traces} holds, with $a_q(E)$ obtained by counting points on $E$; (c) Newton's identities give
integers; (d) all ten roots of $P_p$ have absolute value $p^{3/2}$, verified exactly: the squarefree part of
$R_p$ has all its roots real and in the interval $|Y|\le2p^{3/2}$, by Sturm sequences; (e) the Newton polygon of
$P_p$ at $p$ is the Hodge polygon, with slopes $0,1^4,2^4,3$. Consequently the roots $\alpha+p^3/\alpha$ of
$R_p$ have $p$-adic valuations $0,1,1,1,1$; in particular $p\nmid w_1(p)$, and the coefficient of $Y^{5-i}$ in
$R_p$ is divisible by $p^{i-1}$ for $1\le i\le5$.
\end{computation}

\subsection{Galois groups}\label{ss:galois}
The Galois groups of the polynomials $P_p$ are certified by reductions modulo auxiliary primes.

\begin{lemma}\label{lem:WC5}
Let $m$ be a nonzero integer, $R\in\ZZ[Y]$ a monic quintic and $P(X)=X^5R(X+m/X)$. Assume that there are primes
$a,b,c_1,c_2$ such that
\begin{enumerate}
\item[\textup{(a)}] $R$ is irreducible modulo $a$;
\item[\textup{(b)}] $R$ modulo $b$ is the product of an irreducible quadratic and an irreducible cubic;
\item[\textup{(c)}] $P$ is irreducible modulo $c_1$;
\item[\textup{(d)}] $P$ modulo $c_2$ is squarefree with irreducible factors of degrees $3,3,4$ or $4,6$.
\end{enumerate}
Then the Galois group of $R$ over $\QQ$ is $S_5$, and the Galois group of $P$ is the group
$\mathcal W=(\ZZ/2)^5\rtimes S_5$, of order $3840$, of all permutations of the ten roots of $P$ that commute with
$\alpha\mapsto m/\alpha$.
\end{lemma}
\begin{proof}
By (c), $P$ is irreducible, hence separable. Its roots are $\alpha_i$ and $\alpha_i'=m/\alpha_i$, $1\le i\le5$,
where $x_i=\alpha_i+\alpha_i'$ are the roots of $R$. The Galois group $G$ of $P$ permutes the five pairs
$\{\alpha_i,\alpha_i'\}$, so $G\subset\mathcal W$; let $\pi\colon G\to S_5$ be the action on the pairs, which is
the action on the $x_i$, and $N=\ker\pi\subset(\ZZ/2)^5$, an element of $N$ being recorded by the set of pairs
whose two roots it exchanges.

By (a) and (b), $\pi(G)$ contains a $5$-cycle and an element of cycle type $(2,3)$, whose cube is a
transposition. A subgroup of $S_5$ containing a $5$-cycle and a transposition is $S_5$. Hence $\pi(G)=S_5$.

The subgroup $N$ is normalised by $G$, which acts on $(\ZZ/2)^5=\FF_2^5$ through $\pi(G)=S_5$ by permutation of
the coordinates; so $N$ is an $S_5$-stable subspace of $\FF_2^5$. Such a subspace is $0$, the line spanned by
$\mathbf 1=(1,1,1,1,1)$, the hyperplane $\{\sum v_i=0\}$, or $\FF_2^5$: if it contains a non-constant vector
$v$, say $v_i\ne v_j$, it contains $v+(ij)v=e_i+e_j$, hence all $e_k+e_l$, which span the hyperplane.

By (c) a Frobenius element $\varphi_1$ at $c_1$ acts on the roots as a $10$-cycle. Then $\pi(\varphi_1)$ is a
$5$-cycle, $\varphi_1^5\in N$, and $\varphi_1^5$ has no fixed point; so $\varphi_1^5$ exchanges the two roots of
every pair: $\mathbf 1\in N$. By (d) a Frobenius element $\varphi_2$ at $c_2$ has cycle type $(3,3,4)$ or $(4,6)$
on the roots. An orbit of length $k$ on the roots lies over an orbit of length $k$ or $k/2$ on the five pairs.
In the first case the two orbits of length $3$ lie over the same orbit of length $3$ on the pairs, and the orbit
of length $4$ over an orbit of length $2$, since the lengths on the pairs add up to $5$; in the second case the
orbit of length $6$ lies over one of length $3$ and the orbit of length $4$ over one of length $2$. In both
cases $\varphi_2^6$ is trivial on the pairs, fixes the six roots of the first kind, and acts on the four roots
of the orbit of length $4$ as $\varphi_2^2$, which exchanges the two roots of each of the two pairs. So $N$
contains a vector of weight $2$. A stable subspace containing $\mathbf 1$, of odd weight, and a vector of weight
two is $\FF_2^5$. Hence $N=(\ZZ/2)^5$ and $G=\mathcal W$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rcccclll@{}}
\toprule
$p$ & group & $a,\ b$ & $c_1,\ c_2$ & root$/p$ & $\widetilde R_p$ & over $\QQ_2$ & over $\QQ_3$\\
\midrule
$11$ & split & -- & -- & $4,-4,-4,-4$ & $(1,1,1,1)$ & $(1,1,1,1,1)$ & $(1,1,1,1,1)$\\
$13$ & $S_5$ & $3,\ 7$ & $3,\ 19$ & -- & $(4)$ & $(1,4)$ & $(5)$\\
$17$ & $S_5$ & $7,\ 5$ & $109,\ 107$ & -- & $(1,1,1,1)$ & $(2,3)$ & $(1,4)$\\
$19$ & $S_4$ & $3,\ 7$ & -- & $4$ & $(1,3)$ & $(1,1,1,2)$ & $(1,4)$\\
$23$ & $S_5$ & $5,\ 3$ & $31,\ 3$ & -- & $(4)$ & $(1,1,1,2)$ & $(2,3)$\\
$29$ & $S_4$ & $23,\ 3$ & -- & $-6$ & $(1,1,2)$ & $(1,1,3)$ & $(1,1,3)$\\
$31$ & $S_4$ & $3,\ 7$ & -- & $8$ & $(1,1,2)$ & $(1,2,2)$ & $(1,4)$\\
$37$ & $S_5$ & $7,\ 13$ & $7,\ 13$ & -- & $(1,3)$ & $(2,3)$ & $(1,4)$\\
$41$ & $S_4$ & $3,\ 7$ & -- & $6$ & $(1,1,1,1)$ & $(1,1,1,2)$ & $(1,4)$\\
$43$ & $S_5$ & $17,\ 29$ & $31,\ 47$ & -- & $(4)$ & $(2,3)$ & $(1,2,2)$\\
\bottomrule
\end{tabular}
\caption{For $p=11$: $R_{11}=(Y-44)(Y+44)^3(Y+60)$, and the column ``root$/p$'' lists the roots divisible by
$11$. For $p=13,17,23,37,43$: the Galois group of $R_p$ and the witnesses of \cref{lem:WC5}. For
$p=19,29,31,41$: $R_p=(Y-pc)\,g_p$ with $g_p$ a quartic of Galois group $S_4$, the witnesses being primes modulo
which $g_p$ is irreducible, resp.\ has factor degrees $(1,3)$, and the column ``root$/p$'' gives $c$. The last
three columns give the degrees of the irreducible factors of the slope-one quartic
$\widetilde R_p(X)=p^{-4}R_p(pX)\bmod p$ over $\FF_p$ and of $R_p$ over $\QQ_2$ and $\QQ_3$.}\label{tab:gal}
\end{table}

\begin{computation}\label{comp:galois}
\textup{(1)} For $p\in\{13,17,23,37,43\}$ the hypotheses of \cref{lem:WC5} hold with the primes of
\cref{tab:gal}; hence $R_p$ has Galois group $S_5$ and $P_p$ has Galois group $\mathcal W$.
\textup{(2)} For $p\in\{19,29,31,41\}$, $R_p=(Y-pc)g_p$ with $c=4,-6,8,6$, and $g_p$ has Galois group $S_4$: it
is irreducible modulo one prime and has factor degrees $(1,3)$ modulo another, and a subgroup of $S_4$
containing a $4$-cycle and a $3$-cycle is $S_4$.
\textup{(3)} The squarefree parts of the discriminants of the nine polynomials $R_p$ ($p=13,17,23,37,43$) and
$g_p$ ($p=19,29,31,41$) are multiplicatively independent modulo squares. Consequently the nine splitting
fields are linearly disjoint over $\QQ$: every nontrivial quotient of $S_5$ or $S_4$ has a quotient of order
two, so a nontrivial intersection of one splitting field with the compositum of the others would contain its
quadratic subfield $\QQ(\sqrt{\disc})$, and the quadratic subfields of the compositum of linearly disjoint
fields with groups $S_5$ or $S_4$ are generated by products of the square roots of their discriminants.
\textup{(4)} $P_{13}$ is irreducible modulo $3$, and
$P_{11}=(X^2+60X+11^3)(X^2-44X+11^3)(X^2+44X+11^3)^3$.
\end{computation}

\subsection{Frobenius tori}\label{ss:tori}
The Galois groups give the multiplicative independence of the Frobenius eigenvalues.

\begin{proposition}[Tori of rank six]\label{prop:torus}
Let $p\in\{13,17,23,37,43\}$ and let $\alpha_i$, $p^3/\alpha_i$ $(1\le i\le5)$ be the roots of $P_p$.
\begin{enumerate}
\item The numbers $\beta_i=\alpha_i^2/p^3$ $(1\le i\le5)$ and $p$ are multiplicatively independent.
\item For every $n\ge1$ the $n$-th powers of the ten roots of $P_p$ are distinct.
\item For every prime $\ell\ne p$ the identity component of the Zariski closure of
 $\{\rho_\ell(F_p)^n:n\in\ZZ\}$ is a maximal torus of $\GSp(W_\ell)$.
\end{enumerate}
Consequently, for every prime $\ell$, the group $G_\ell^\circ$ contains a maximal torus $T_\ell$ of
$\GSp(W_\ell)$; the ten weights of $T_\ell$ on $W_\ell\otimes\Qlbar$ are distinct.
\end{proposition}
\begin{proof}
(1) Let $\Lambda=\{m\in\ZZ^5:\prod_i\beta_i^{m_i}\text{ is a root of unity}\}$. An element of the Galois group
$\mathcal W$ of $P_p$ maps $\beta_i$ to $\beta_j^{\pm1}$, and all signed permutations occur
(\cref{comp:galois}); so $\Lambda$ is stable under signed permutations. If $m\in\Lambda$ and $m_1\ne0$,
changing the sign of the first coordinate and subtracting gives $2m_1e_1\in\Lambda$: $\beta_1$ is a root of
unity, so $|\alpha_1|_v^2=|p^3|_v$ for every absolute value $v$ of $\Qbar$. Applying this to a place above $p$
and to all conjugates of $\alpha_1$, which are all the roots of the irreducible polynomial $P_p$, every root of
$P_p$ has $p$-adic valuation $\frac32$, and $p$ divides $w_1(p)$. This contradicts \cref{comp:frob}(e). Hence
$\Lambda=0$. If $p^a\prod\beta_i^{m_i}$ is a root of unity, taking complex absolute values, where
$|\beta_i|=1$, gives $a=0$, and then $m=0$.

(2) An equality $\alpha_i^n=\alpha_j^n$ with $i\ne j$, $\alpha_i^n=(p^3/\alpha_j)^n$, or
$\alpha_i^n=(p^3/\alpha_i)^n$ gives $(\beta_i\beta_j^{-1})^n=1$, $(\beta_i\beta_j)^n=1$ or $\beta_i^n=1$,
against~(1).

(3) By~(2), $\rho_\ell(F_p)$ has ten distinct eigenvalues and is diagonalisable over $\Qlbar$. The Zariski
closure of the group it generates is a diagonalisable group whose character group is the subgroup of
$\Qbar^\times$ generated by the eigenvalues; this subgroup has rank six by~(1), since $\alpha_i^2=\beta_ip^3$.
Its identity component is a torus of dimension six, the rank of $\GSp_{10}$.

The consequence follows by taking $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$: a connected subgroup of the
Zariski closure of a subgroup of $\rho_\ell(\GQ)$ lies in $G_\ell^\circ$. The weights of a maximal torus of
$\GSp_{10}$ in the standard representation are distinct.
\end{proof}

\section{Semisimplicity and the shape of the monodromy groups}\label{sec:structure}

\begin{theorem}[Structure at every prime]\label{thm:A}
Let $\ell$ be a prime.
\begin{enumerate}
\item The representation $W_\ell$ of $\GQ$ is semisimple.
\item There are an integer $h_\ell\ge1$, integers $g_1,\dots,g_{h_\ell}\ge1$ with $g_1+\dots+g_{h_\ell}=5$, and
 an orthogonal decomposition into absolutely irreducible, pairwise non-isomorphic subrepresentations
 \begin{equation}\label{eq:thmA}
 \begin{gathered}
  W_\ell\otimes\Qlbar=\bigoplus_{i=1}^{h_\ell}D_i,\qquad\dim D_i=2g_i,\\
  \boxed{\;G_\ell=\Bigl\{(A_i)\in\prod_{i=1}^{h_\ell}\GSp(D_i)\ :\ \mu(A_1)=\dots=\mu(A_{h_\ell})\Bigr\}.\;}
 \end{gathered}
 \end{equation}
 In particular $G_\ell$ is connected, and $G_\ell=\GSp_{10}$ if and only if $h_\ell=1$, if and only if $W_\ell$
 is irreducible over $\Ql$.
\item If $\ell\ge5$ then every $g_i$ is at least two: either $h_\ell=1$, or $h_\ell=2$ and
 $W_\ell=D_4\oplus D_6$ with $D_4$, $D_6$ defined over $\Ql$.
 In this splitting the subscripts denote dimensions instead of
 positions in \eqref{eq:thmA}.
\end{enumerate}
\end{theorem}

Part~(3) uses the modularity theorem of Pan~\cite{Pan} for two-dimensional representations. The proof of
\cref{thm:A} uses only the Frobenius polynomials at $p=11,13,17$, so the theorem holds for every rational
fibre of the reciprocal family for which these three primes are good and whose reductions modulo them
coincide with those of $\lift$.
This section proves parts~(1) and~(2) of \cref{thm:A}. The order is: stable subspaces are nondegenerate
(\cref{ss:semisimple}); a connected group of maximal rank acting irreducibly is everything
(\cref{ss:lie}); the prime $3$ (\cref{ss:three}); the summands are stable under the whole Galois group
(\cref{ss:stable}).

\subsection{Stable subspaces are nondegenerate}\label{ss:semisimple}
The determinant of a stable subspace is a character of known shape, and the independence of the Frobenius
eigenvalues then forces the subspace to be a sum of hyperbolic planes.

\begin{lemma}\label{lem:det}
Let $\ell$ be a prime and $D\subset W_\ell\otimes\Qlbar$ a $\GQ$-stable subspace of dimension $d$. Then $d$ is
even, and for every prime $p\notin S_0\cup\{\ell\}$ there is a root of unity $\zeta_p$ with
\begin{equation}\label{eq:det}
 \det(F_p\mid D)=\zeta_p\,p^{3d/2}.
\end{equation}
\end{lemma}
\begin{proof}
The subspace $D$ is defined over a finite extension $E$ of $\Ql$, and $\psi=\det D\colon\GQ\to E^\times$ is a
continuous character, unramified outside $S_0\cup\{\ell\}$ and de~Rham at $\ell$, being a subquotient of a
tensor power of $W_\ell\otimes E$. A de~Rham character of $\Gal(\Qlbar/\Ql)$ coincides with an integral power
$\chi_\ell^{-k}$ of the cyclotomic character on an open subgroup of the inertia group~\cite[Chapter~III]{Serre68}.
So $\psi\chi_\ell^{k}$ has finite image on the inertia group at $\ell$. At a prime $s\ne\ell$ the image of the
inertia group under any continuous character with values in $E^\times$ is finite: the wild inertia group is a
pro-$s$ group, whose image in the group of units of $E$, which has an open pro-$\ell$ subgroup, is finite; and
on the tame quotient, on which a Frobenius element acts by raising to the power $s$, a
character $\theta$ of the abelianised decomposition group satisfies $\theta(\tau)=\theta(\tau^s)$, hence
$\theta(\tau)^{s-1}=1$. By the Kronecker--Weber theorem the abelianisation of $\GQ$ is the product of the
inertia groups $\ZZ_s^\times$; a continuous character which is trivial on almost all of them and of finite
image on the others has finite image. Hence
\[
 \psi=\chi_\ell^{-k}\cdot\epsilon,\qquad\epsilon\ \text{of finite order},\qquad
 \det(F_p\mid D)=p^{k}\,\epsilon(F_p).
\]
The left side is a product of $d$ roots of $P_p$, of absolute value $p^{3d/2}$ in every complex embedding
by \ref{P1}. Therefore $k=3d/2$ and $d$ is even.
\end{proof}

\begin{proposition}[Semisimplicity]\label{prop:semisimple}
Let $\ell$ be a prime. Every $\GQ$-stable subspace $D$ of $W_\ell\otimes\Qlbar$ is nondegenerate for the
pairing, and $W_\ell\otimes\Qlbar=D\oplus D^\perp$. In particular $W_\ell$ is a semisimple representation of
$\GQ$ and $G_\ell$ is a reductive group.
\end{proposition}
\begin{proof}
Let $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$, and $F=\rho_\ell(F_p)$. By \cref{prop:torus}(2), $F$ has ten
distinct eigenvalues $\alpha_i$, $\alpha_i'=p^3/\alpha_i$, with eigenlines $L_i$, $L_i'$. Since
$\langle Fx,Fy\rangle=p^3\langle x,y\rangle$, two eigenlines are orthogonal unless the product of their
eigenvalues is $p^3$; as the pairing is perfect, $\langle L_i,L_i'\rangle\ne0$ and $L_i\oplus L_i'$ is a
hyperbolic plane orthogonal to the other eigenlines. The subspace $D$ is stable under $F$, hence a sum of
eigenlines; let $u_i,v_i\in\{0,1\}$ record whether $L_i\subset D$, $L_i'\subset D$. Then $d=\sum_i(u_i+v_i)$ and,
by~\eqref{eq:det},
\[
 \prod_{i=1}^5\alpha_i^{u_i}\Bigl(\frac{p^3}{\alpha_i}\Bigr)^{v_i}=\zeta_p\,p^{3d/2}
 \quad\Longrightarrow\quad
 \prod_{i=1}^5\Bigl(\frac{\alpha_i^2}{p^3}\Bigr)^{u_i-v_i}
 =\zeta_p^2\ p^{3d-3\sum_i(u_i-v_i)-6\sum_iv_i}=\zeta_p^2 ,
\]
where the middle expression is obtained by squaring and the exponent of $p$ vanishes because
$d=\sum_i(u_i+v_i)$. By \cref{prop:torus}(1), $u_i=v_i$ for all $i$. So $D$ is the sum of the hyperbolic planes
$L_i\oplus L_i'$ with $u_i=1$: it is nondegenerate, and $D^\perp$, which is $\GQ$-stable because the pairing is
equivariant up to the character $\chi_\ell^{-3}$, is a complement. A representation whose extension of scalars
to $\Qlbar$ is semisimple is semisimple, and the Zariski closure of a group acting semisimply and faithfully is
reductive.
\end{proof}

\subsection{Connected subgroups of maximal rank}\label{ss:lie}
The following elementary lemma replaces the classification of subgroups of maximal rank.

\begin{lemma}\label{lem:maxrank}
Let $V$ be a symplectic space of dimension $2g$ over an algebraically closed field of characteristic zero and
$H\subset\GSp(V)$ a connected closed subgroup which contains a maximal torus $T$ of $\GSp(V)$ and acts
irreducibly on $V$. Then $H\supset\Sp(V)$.
\end{lemma}
\begin{proof}
Let $\Omega=\{\pm e_1,\dots,\pm e_g\}$ be the set of weights of $T\cap\Sp(V)$ on $V$ and $\Phi$ the root system
of $\Sp(V)$, of type $C_g$: its elements are the differences $\omega'-\omega$ of two distinct weights
$\omega,\omega'\in\Omega$, and each root space $\mathfrak g_\alpha$ is a line. For a root $\alpha$ and a weight
$\omega$ such that $\omega+\alpha$ is a weight, $\mathfrak g_\alpha$ maps the weight line $V_\omega$ onto
$V_{\omega+\alpha}$. The Lie algebra $\mathfrak h$ of $H$ is stable under $T$, so
$\mathfrak h\cap\mathfrak{sp}(V)=\mathfrak t\oplus\bigoplus_{\alpha\in\Phi'}\mathfrak g_\alpha$ for a subset
$\Phi'\subset\Phi$. Consider the directed graph on $\Omega$ with an edge $\omega\to\omega'$ whenever
$\omega'-\omega\in\Phi'$. The sum of the weight lines that can be reached from a given $\omega$ is stable under
$\mathfrak h$, hence under $H$; by irreducibility every weight can be reached from every other. Let
$\omega=\omega_0\to\omega_1\to\dots\to\omega_k=\omega'$ be a path without repeated vertices. By induction on
$k$, $\omega_{k-1}-\omega_0\in\Phi'$; also $\omega_k-\omega_{k-1}\in\Phi'$, and the sum $\omega_k-\omega_0$ of
these two roots is a root. In a semisimple Lie algebra
$[\mathfrak g_\alpha,\mathfrak g_\beta]=\mathfrak g_{\alpha+\beta}$ whenever $\alpha,\beta,\alpha+\beta$ are
roots; as $\mathfrak h$ is a Lie algebra, $\omega_k-\omega_0\in\Phi'$. Hence $\Phi'=\Phi$,
$\mathfrak h\supset\mathfrak{sp}(V)$ and $H\supset\Sp(V)$.
\end{proof}

\subsection{The prime 3}\label{ss:three}
At $\ell=3$ two Frobenius polynomials give irreducibility on every open subgroup.

\begin{proposition}\label{prop:three}
$G_3=\GSp_{10}$, and the image of $\GQ$ in $\GSp(W_3)$ is open. More generally, for every prime $\ell$ with
$G_\ell=\GSp_{10}$ the image $\Gamma_\ell=\rho_\ell(\GQ)$ is open in $\GSp(W_\ell)(\Ql)$.
\end{proposition}
\begin{proof}
Let $H\subset\GQ$ be an open subgroup and $n\ge1$ with $F_{13}^n,F_{11}^n\in H$ for suitable Frobenius
elements.

\emph{Irreducibility over $\QQ_3$.} Since $P_{13}$ is irreducible modulo $3$ (\cref{comp:galois}(4)), its roots
generate the unramified extension of degree ten of $\QQ_3$ and are permuted transitively by its Galois group.
The $n$-th powers of the roots are distinct (\cref{prop:torus}(2)) and permuted transitively by the same group,
so the characteristic polynomial of $\rho_3(F_{13})^n$ is irreducible over $\QQ_3$. Hence $W_3$ is an
irreducible representation of $H$ over $\QQ_3$, and $\Delta=\End_H(W_3)$ is a division algebra.

\emph{Absolute irreducibility.} The factor $X^2+60X+11^3$ of $P_{11}$ has discriminant $-4\cdot431$, and
$-431\equiv1$ modulo $3$ is a square in $\QQ_3$: the factor has two roots in $\QQ_3$. One of them, $\alpha$, is an
$11$-adic unit, because $11\nmid60$, and the other nine roots of $P_{11}$ have $11$-adic valuations $1$, $2$ or
$3$. So $\alpha^n$ is a simple eigenvalue of $\rho_3(F_{11})^n$, with an eigenline defined over $\QQ_3$. Every
element of $\Delta$ commutes with $\rho_3(F_{11})^n$ and preserves this line; this gives a homomorphism of
$\QQ_3$-algebras $\Delta\to\QQ_3$, injective because $\Delta$ is a division algebra. Hence $\Delta=\QQ_3$ and
$W_3$ is absolutely irreducible as a representation of $H$.

\emph{Conclusion.} Applying this to $H=\rho_3^{-1}(G_3^\circ)$ shows that $G_3^\circ$ acts irreducibly on
$W_3\otimes\overline{\QQ}_3$. It contains a maximal torus by \cref{prop:torus}. By \cref{lem:maxrank},
$G_3^\circ\supset\Sp_{10}$; the multiplier $\chi_3^{-3}$ has infinite image, so $G_3=\GSp_{10}$.

\emph{Openness.} Let $G_\ell=\GSp_{10}$. The Lie algebra $\mathfrak l$ of the compact $\ell$-adic Lie group
$\Gamma_\ell$ is stable under the adjoint action of $\Gamma_\ell$, hence of its Zariski closure: it is an ideal
of $\mathfrak{gsp}_{10}=\mathfrak{sp}_{10}\oplus\Ql$. If it did not contain $\mathfrak{sp}_{10}$, it would lie in
the centre, the image of $\Gamma_\ell$ in the adjoint group would be finite, and $\Gamma_\ell$ would not be
Zariski dense in $\GSp_{10}$. The multiplier $\chi_\ell^{-3}$ has open image in $\ZZ_\ell^\times$. Hence
$\mathfrak l=\mathfrak{gsp}_{10}$ and $\Gamma_\ell$ is open.
\end{proof}

\subsection{The summands are stable}\label{ss:stable}
It remains to show that $G_\ell$ does not permute the irreducible summands of $G_\ell^\circ$. This is the only
step of the proof of \cref{thm:A}(2) that transfers information from the prime $3$ to another prime.

\begin{lemma}\label{lem:measure}
Let $\ell'$ be a prime with $G_{\ell'}=\GSp_{10}$ and $Z\subsetneq\GSp_{10}$ a Zariski closed subset stable
under conjugation. Then the set of primes $p\notin S_0\cup\{\ell'\}$ with $\rho_{\ell'}(F_p)\in Z$ has natural
density zero.
\end{lemma}
\begin{proof}
The image $\Gamma_{\ell'}$ is open in $\GSp_{10}(\QQ_{\ell'})$ by \cref{prop:three}, and $Z\cap\Gamma_{\ell'}$
is a closed subset of Haar measure zero, since $Z$ has smaller dimension than the connected group $\GSp_{10}$.
The assertion is then the Chebotarev density theorem for infinite extensions unramified outside a finite set,
applied to the closed conjugation-stable set $Z\cap\Gamma_{\ell'}$, whose boundary has measure
zero~\cite[Chapter~I, Section~2.2, Corollary~2]{Serre68}; see also~\cite[Section~4.1]{SerreChebotarev}.
\end{proof}

\begin{proposition}\label{prop:stable}
Let $\ell$ be a prime and let $W_\ell\otimes\Qlbar=\bigoplus_{i=1}^hD_i$ be the decomposition into irreducible
representations of $G_\ell^\circ$. Then the $D_i$ are pairwise non-isomorphic, each $D_i$ is stable under
$\GQ$, the decomposition is orthogonal, and
$G_\ell=\{(A_i)\in\prod_i\GSp(D_i):\mu(A_1)=\dots=\mu(A_h)\}$.
\end{proposition}
\begin{proof}
The torus $T_\ell\subset G_\ell^\circ$ of \cref{prop:torus} has ten distinct weights on $W_\ell\otimes\Qlbar$, so
the decomposition is unique and its summands are pairwise non-isomorphic; the group $G_\ell$ permutes them.

\emph{No permutation.} Suppose that some element of $\rho_\ell(\GQ)$ induces a nontrivial permutation. The set
$\mathcal C\subset\GQ$ of elements inducing a nontrivial permutation is open, closed, stable under conjugation
and nonempty, so the set of primes $p$ with $F_p\in\mathcal C$ has positive density by Chebotarev's theorem. Let
$\tau\in\mathcal C$, $g=\rho_\ell(\tau)$, and let $D_1,gD_1,\dots,g^{m-1}D_1$ be a cycle of length $m\ge2$ of the
permutation. Then $g^m$ stabilises $D_1$ and $gD_1$, and its restriction to $gD_1$ is conjugate by $g$ to its
restriction to $D_1$; so $g^m$, and hence $g^N$ for $N=10!$, has a repeated eigenvalue. The discriminant of
the characteristic polynomial of $g^N$ is a polynomial in the coefficients of the characteristic polynomial of
$g$; it defines a conjugation-stable Zariski closed subset $Z$ of $\GSp_{10}$, proper because a generic element
of a maximal torus has distinct $N$-th powers of eigenvalues. For $p$ with $F_p\in\mathcal C$ the polynomial
$P_p$ satisfies this condition, hence $\rho_3(F_p)\in Z$. This contradicts \cref{lem:measure} with $\ell'=3$.

\emph{Orthogonality.} Each $D_i$ is therefore $\GQ$-stable, hence nondegenerate by \cref{prop:semisimple}; the
pairing induces a $G_\ell^\circ$-equivariant map from $D_i$ to the dual of $D_j$ twisted by the multiplier,
which is isomorphic to $D_j$; for $i\ne j$ this map is zero. So the decomposition is orthogonal and $G_\ell$ is
contained in the group $G(D)$ of the statement.

\emph{Equality.} The group $G(D)$ is connected, being an extension of $\Gm$ by $\prod_i\Sp(D_i)$, and $T_\ell$
is a maximal torus of it. The Lie algebra of $G_\ell^\circ$ is stable under $T_\ell$; the roots of
$\prod_i\Sp(D_i)$ with respect to $T_\ell$ are distinct characters; and $G_\ell^\circ$ acts irreducibly on each
$D_i$. The argument of \cref{lem:maxrank}, applied in each $D_i$ to the root spaces of $\Sp(D_i)$ contained in
the Lie algebra of $G_\ell^\circ$, shows that this Lie algebra contains $\bigoplus_i\mathfrak{sp}(D_i)$. Hence
$G_\ell^\circ\supset\prod_i\Sp(D_i)$, and since the multiplier is surjective, $G_\ell^\circ=G(D)=G_\ell$.
\end{proof}

\begin{lemma}\label{lem:descent}
Let $\ell$ be a prime.
\begin{enumerate}
\item If $W_\ell$ is irreducible over $\Ql$, then it is absolutely irreducible.
\item If $h_\ell\ge2$, there is a nonzero proper $\GQ$-stable subspace $D_0\subset W_\ell$, defined over
 $\Ql$, nondegenerate, of dimension $2$ or $4$; for every $p\notin S_0$ the polynomial $R_p$ has a monic factor
 of degree $\frac12\dim D_0$ with coefficients in $\Zl$.
\item If the dimensions of the summands $D_i$ of \cref{prop:stable} are pairwise distinct, every $D_i$ is
 defined over $\Ql$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The division algebra $\Delta=\End_{\GQ}(W_\ell)$ acts $\Ql$-linearly on $D_{\dR}(W_\ell)$, by functoriality,
and preserves its filtration; it acts on $\operatorname{gr}^0D_{\dR}(W_\ell)$, which has dimension one by
\ref{P3}. This gives an injective homomorphism of $\Ql$-algebras $\Delta\to\Ql$. So $\Delta=\Ql$, and a
semisimple representation with scalar commutant is absolutely irreducible.

(3) The group $\Gal(\Qlbar/\Ql)$ acts on $W_\ell\otimes\Qlbar$ through the second factor, commuting with $\GQ$;
it permutes the summands $D_i$, which are the isotypic components, preserving dimensions. If the dimensions are
distinct each $D_i$ is stable, hence defined over $\Ql$.

(2) By~(1), $W_\ell$ is reducible over $\Ql$; let $D_0$ be a proper nonzero stable subspace over $\Ql$. By
\cref{prop:semisimple} it is nondegenerate and $D_0^\perp$ is a stable complement; replacing $D_0$ by
$D_0^\perp$ if necessary, $\dim D_0\le5$, and the dimension is even by \cref{lem:det}. For $p\notin S_0$,
$p\ne\ell$, the restriction of $F_p$ to $D_0$ is a symplectic similitude of multiplier $p^3$, so its
characteristic polynomial is $X^{d/2}r(X+p^3/X)$ with $d=\dim D_0$ and $r\in\Ql[Y]$ monic of degree $d/2$, as in
the proof of \ref{P2}, and $r$ divides $R_p$; its roots are algebraic integers, so $r\in\Zl[Y]$. For $p=\ell$
the same argument applies to the crystalline Frobenius on $D_{\cris}(D_0)\subset D_{\cris}(W_\ell)$, which is a
symplectic similitude of multiplier $\ell^3$ with characteristic polynomial dividing $P_\ell$ by \ref{P1}.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\textup{(1), (2)}]
Part~(1) is \cref{prop:semisimple}. Part~(2) is \cref{prop:stable}, with $h_\ell=h$ and $2g_i=\dim D_i$; the
summands are absolutely irreducible representations of $\GQ$ because $G_\ell=G(D)$ acts irreducibly on each
$D_i$. The group $G(D)$ equals $\GSp_{10}$ exactly when $h_\ell=1$, and by \cref{lem:descent}(1) this holds
exactly when $W_\ell$ is irreducible over $\Ql$.
\end{proof}

\section{Exclusion of planes}\label{sec:full}

A proper subrepresentation at one prime cannot be transported to a prime
with full monodromy. Combined with modularity in dimension two, this
observation excludes planes.
\begin{proposition}[No companion]\label{prop:nocomp}
Let $\ell,\ell'$ be primes with $h_{\ell'}=1$, let $\iota\colon\Qlbar\to\overline{\QQ}_{\ell'}$ be an isomorphism
of fields, and let $D\subset W_\ell\otimes\Qlbar$ be a $\GQ$-stable subspace of dimension $d$ with $0<d<10$.
There is no continuous representation $D'\colon\GQ\to\GL_d(\overline{\QQ}_{\ell'})$, unramified outside a
finite set of primes, with
\begin{equation}\label{eq:companion}
 \det(X-D'(F_p))=\iota\det(X-F_p\mid D)\qquad\text{for all but finitely many }p .
\end{equation}
\end{proposition}
\begin{proof}
Suppose $D'$ exists. For almost all $p$ the polynomial $\det(X-F_p\mid D)$ divides $P_p$ in $\Qlbar[X]$; applying
$\iota$, which fixes $P_p\in\ZZ[X]$, the polynomial $\det(X-D'(F_p))$ divides
$P_p=\det(X-\rho_{\ell'}(F_p))$. Divisibility of one monic polynomial by another is the vanishing of the
remainder of the Euclidean division, a polynomial condition on the coefficients. The Frobenius elements $F_p$,
$p$ outside a finite set, are dense in the Galois group of the maximal extension unramified outside that set,
so by continuity
\[
 \det(X-D'(\tau))\ \text{divides}\ \det(X-\rho_{\ell'}(\tau))\qquad\text{for all }\tau\in\GQ,
\]
and the same holds for all elements $(A,B)$ of the Zariski closure $\mathbf H\subset\GSp_{10}\times\GL_d$ of the
image of $(\rho_{\ell'},D')$: $\det(X-B)$ divides $\det(X-A)$. The first projection maps $\mathbf H$ onto
$G_{\ell'}=\GSp_{10}$. Let $\mathfrak h$ be the Lie algebra of $\mathbf H$ and
$\mathfrak k=\mathfrak h\cap(\mathfrak{gsp}_{10}\times0)$, the kernel of the second projection. Its image in
$\mathfrak{gsp}_{10}$ is an ideal of $\mathrm{pr}_1(\mathfrak h)=\mathfrak{gsp}_{10}$. If this ideal did not
contain $\mathfrak{sp}_{10}$ it would be central, and the Lie algebra $\mathrm{pr}_2(\mathfrak h)\cong\mathfrak
h/\mathfrak k$, a subalgebra of $\mathfrak{gl}_d$, would have $\mathfrak{sp}_{10}$ as a quotient; a Levi
subalgebra of it would then contain a copy of $\mathfrak{sp}_{10}$, which has no nonzero representation of
dimension $d<10$. Hence $\mathfrak k\supset\mathfrak{sp}_{10}\times0$ and $\mathbf H\supset\Sp_{10}\times\{1\}$. For
$A\in\Sp_{10}$ the polynomial $\det(X-1)=(X-1)^d$ then divides $\det(X-A)$: every element of $\Sp_{10}$ has the
eigenvalue $1$, which is absurd.
\end{proof}

\begin{proposition}[No planes]\label{prop:planes}
Let $\ell\ge5$. There is no $\GQ$-stable subspace of dimension two in $W_\ell\otimes\Qlbar$.
\end{proposition}
\begin{proof}
Let $D$ be such a plane. It is irreducible, since a stable line would have odd dimension, against
\cref{lem:det}. It is nondegenerate (\cref{prop:semisimple}), so $\det D=\chi_\ell^{-3}$ and $D$ is odd. It is
de~Rham at $\ell$, and since $D\cong D^\vee\otimes\chi_\ell^{-3}$ its two Hodge--Tate weights are exchanged by
$w\mapsto3-w$, which has no integral fixed point: they are $\{0,3\}$ or $\{1,2\}$, in particular distinct. It is
unramified outside $S_0\cup\{\ell\}$. By the theorem of Pan~\cite{Pan} (Theorem~1.0.4 there together with the earlier results recalled in its
introduction), which for $\ell\ge5$ completes the proof of the Fontaine--Mazur conjecture for odd irreducible
two-dimensional representations of $\GQ$ with distinct Hodge--Tate weights, there are a cuspidal eigenform $f$
and a character $\psi$ with
$D\cong\rho_{f,\lambda}\otimes\psi$, where $\rho_{f,\lambda}$ is the $\lambda$-adic representation attached to $f$ by
Deligne. The character $\psi$ occurs in $\rho_{f,\lambda}^\vee\otimes D$; it is de~Rham and unramified outside a
finite set, hence of the form $\chi_\ell^{j}\epsilon$ with $\epsilon$ of finite order, as in the proof of
\cref{lem:det}. Let $\lambda'$ be a place above $3$ of the number field generated by the coefficients of $f$ and the values of
$\epsilon$. The representation $\rho_{f,\lambda'}\otimes\chi_3^{j}\epsilon$ is continuous, unramified outside a
finite set, and has the same characteristic polynomials of Frobenius as $D$ under an isomorphism $\iota$
compatible with the embeddings of that number field. This contradicts \cref{prop:nocomp} with $\ell'=3$
(\cref{prop:three}).
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\textup{(3)}]
By \cref{prop:planes} every $g_i$ is at least two. The partitions of $5$ into parts $\ge2$ are $5$ and $2+3$.
In the second case the two summands have different dimensions and are defined over $\Ql$ by
\cref{lem:descent}(3).
\end{proof}

\begin{corollary}\label{cor:rows}
Every nondegenerate reciprocal tuple over $\QQ$ with unit slopes
and the same ordered reductions as \eqref{eq:lift} at $11,13,17$
satisfies \cref{thm:A}, with its own finite bad set, and has full
algebraic monodromy at $3$.
\end{corollary}
\begin{proof}
The ranks and filtrations are constant on the connected open
reciprocal family by smooth proper base change and Hodge theory.
The two projectors descend by the same sign computation in \ref{F1}.
At the three specified primes the reductions, including the descended projectors,
coincide. The arguments of \cref{prop:torus,prop:three,prop:stable,prop:planes}
use only those local data, compatibility away from the finite bad set,
and the de Rham property at the coefficient prime.
\end{proof}

\section{The middle lattice and algebraic classes on the boundary}
\label{sec:lattice}
For $V=W,U$ let $2^{k_i^V}$ be the elementary divisors of the form on
$M_V\otimes\ZZ_2$, listing just one divisor for each alternating block
in divisibility order. Write $k^U=k_1^U$.
\subsection{Computing the two elementary divisor lists}\label{ss:boundary}
We now use the actual cover, beyond the two abstract rational blocks.
Let $C_i$ be the smooth completion of $y_i^2=f_i(z_i)$, a projective line, and
$C_i^\circ$ its complement of the four points over zero and infinity. The argument
works for all nondegenerate reciprocal four-row covers with the staircase resolution
of \cref{ss:setting} and $\prod\gamma_i=1$. Nondegeneracy means distinct nonzero
slopes in each row and no transversal product equal to one.

\begin{theorem}\label{thm:boundary}
The integral homology of $Y(\CC)$ is torsion free.
Its Betti numbers are $(1,0,37,12,37,0,1)$. On middle cohomology $e_\chi$ is the identity and the
plus and minus ranks for $J$ are two and ten. For the unimodular middle
$\ZZ_2$-lattice $H$ we have
\[
 (k^W_1,k^W_2,k^W_3,k^W_4,k^W_5)=(0,0,0,0,1),\quad k^U=1,\quad
 H/(M_W\oplus M_U)\simeq(\ZZ/2)^2 .
\]
\end{theorem}
\begin{proof}
\emph{The open fibre.} Put $B=\prod_i C_i^\circ$, $f=\prod_i z_i:B\to\CC^\times$
and $Y^\circ=f^{-1}(1)$. In degrees $j\le2$ the inclusion of $Y^\circ$ in the
pullback $\widetilde B$ of the universal cover of $\CC^\times$ induces an
isomorphism on integral homology. We justify this for the nonproper map $f$.

Compactify the graph over $t\in\CC^\times$ by resolving $\prod z_i=t$ torically
(scale one coordinate by $t$), then pulling back the four double covers. This is
proper over the base. At the boundary the vanishing and polar coordinates are
unbranched. The remaining finite nonzero coordinates are independent torus
coordinates on the stratum, possibly with an extra torus coordinate over a
two-zero, two-pole point. Indeed their characters form a primitive direct summand
in the character lattice of the orbit, as one can omit a boundary index in the
relation $\prod z_i=t$. In a smooth fan chart the boundary equations are coordinate
hyperplanes. The free coordinates are units with independent differentials along
the orbit, and together with $t$ can be included among the local coordinates.
At each branch replace the corresponding free local parameter by its square root.
Thus the boundary is relatively normal crossing. In the interior the only critical
points occur when all four rows ramify. There are sixteen, all nondegenerate since
$\log f$ is a sum of one-variable functions with simple critical points. None lies
over $1$.

On the universal cover write $t=\exp w$ and exhaust by closed discs centred at
zero with regular radii. On each compactified inverse image $|w|^2$ has, away from
its minimum fibre, only the interior critical points described above. The real
quadratic term there is the real part of a nondegenerate complex quadratic form,
of real index four. Near the boundary lift the radial field in the relative
coordinates above, tangent to every boundary face. Patch the lifts by a partition
of unity with a gradient-like field in the interior. The Morse deformations
preserve the complement, since the flows exist on compact strips and preserve
each face in both directions. A small disc retracts to the minimum fibre by
the same lifting argument. At a critical radius one attaches disjoint real
four-handles in the interior, even for coincident critical values. Passing to
the union proves the assertion. Compare \cite[Section~5]{DPScover}.

Each punctured line retracts to a bouquet of three circles. Choose a free basis
mapping by $z_i$ to $1,0,0$ in $\ZZ$, multiplying the other generators by powers
of a meridian over zero. Over $A=\ZZ[t,t^{-1}]$ the cellular complex of
$\widetilde B$ is the tensor product of four two-term complexes $A^3\to A$ with
row $(t-1,0,0)$. Selecting a zero edge in each of $k$ rows gives a shifted Koszul
complex on $4-k$ copies of $t-1$. Subtracting the first generator from the others
leaves one nonzero differential. For $j\le2$ the homology over all choices is free
over $\ZZ$ of rank
$\sum_{k=0}^j \binom4k 2^k \binom{3-k}{j-k}$.
It injects into $H_j(B,\ZZ)$ by $t=1$, since the surviving wedges specialise to part
of an integral basis. The ranks in degrees one and two are $11$ and $43$.

\emph{Filling the boundary.}
Write $V_i=\ZZ^4/\langle(1,1,1,1)\rangle$ with meridians $e_{ia}$ labelled
$a=0,1$ over zero and $a=2,3$ over infinity. Put $V=\bigoplus V_i$.
The image of $H_1(Y^\circ,\ZZ)$ is the kernel in $V$ of the map taking the
first two meridians in each row to $1$ and the other two to $-1$, by the
description of the cyclic cover. The group $H_2(Y^\circ,\ZZ)$ embeds in
$\bigoplus_{i<j}V_i\otimes V_j$. The rays of the small resolution give $48$
boundary components indexed by edges $e=((i,a),(j,b))$ with $i\ne j$,
$a<2\le b$. Each open stratum has the other two rows free, so it is connected.
Its meridian maps to $m_e=e_{ia}+e_{jb}$ since both local orders are one.
Two edges with one shared labelled endpoint and three distinct row indices meet
along a curve. The local linking torus maps to the projection of $m_e\wedge m_{e'}$
onto the distinct-row summands by the cross product on the product of bouquets.
It bounds in $Y$ by filling one meridian disc.

Here are the finite integer calculations used below. A unit entry means an invariant
factor equal to one. The complete matrices are generated by \file{boundary.py}.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Rows of the matrix & size & rank & unit entries\\
\midrule
$m_e$ & $48\times12$ & 11 & 11\\
Projected wedges for the indicated pairs & $192\times54$ & 43 & 43\\
Signed squares on four distinct rows & $96\times48$ & 33 & 33\\
\bottomrule
\end{tabular}
\end{center}
Explicitly replace $e_{i3}$ by $-e_{i0}-e_{i1}-e_{i2}$. In the second matrix
use all two by two minors of the two rows with columns in distinct blocks. In the
last use the alternating coefficients $1,-1,-1,1$ on a rectangle of two zeros
and two poles on four different rows with either label at every vertex.
Integral Smith reduction gives the displayed numbers. The first two spans
are primitive of full required rank in their ambient free groups, hence
generate the two open homology groups.

By excision and Thom isomorphism, $H_j(Y,Y^\circ;\ZZ)=0$ for $j<2$ and
$H_2(Y,Y^\circ;\ZZ)=\ZZ^{48}$. Intersections of boundary components have real
codimension at least four, so chains through dimension three can avoid them
by transversality. The boundary map sends a normal disc to its meridian.
The linking tori kill the image of $H_2(Y^\circ,\ZZ)$. Thus
\[
 H_1(Y,\ZZ)=0,\qquad H_2(Y,\ZZ)=\ker(\ZZ^{48}\longrightarrow V),\quad e\mapsto m_e .
\]
The coordinates of a curve in the last description are intersections with the
boundary divisors. Duality and the universal coefficient theorem give torsion
freeness in all degrees.

\emph{Ranks and the involution.}
The open Euler characteristic is $-64$. Expand the product of the four counts
$2-\mathbf1_{\rm branch}$ on the torus by Euler integration. Fewer than three
fixed branch coordinates leave a positive-dimensional torus, exactly three give
$-4\cdot2^3\cdot2$, and four do not occur. For unordered types of the numbers
of zero and polar coordinates $(1,1),(2,1),(3,1),(2,2)$ the boundary contributions,
including both orders, are $192,-384,128,192$ respectively. Each fixed position
has two labels, each free punctured line has Euler characteristic $-2$, and each
two-by-two node is replaced by a line. Thus $\chi(Y)=64$ and $b_3=12$.
The quotient by any one deck involution has no odd rational cohomology.
Over each toric orbit the free coordinates split off as torus factors as above.
Pulling back the other three covers replaces some factors by punctured lines and
some boundary labels by finite sets. These pieces have compactly supported
cohomology of diagonal Hodge type. The filtration by orbits gives this property
for the quotient. Its cohomology is pure, being the invariant part of the
smooth projective cover with rational coefficients. Thus odd degrees vanish
and every deck involution acts by $-1$ on $H^3$.

Choose the pole labels so that $J$ exchanges $a$ and $a+2$ for $a<2$.
It reverses every edge, exchanging the two types of labels. On $V$ its trace is
$-4$, and on the cyclic quotient of $V$ it acts by $-1$. Its trace on $H^2(Y,\QQ)$
is therefore $0-(-4+1)=3$. Fixed points must lie in the torus. There
$z_i=\pm1/\gamma_i$ and neither value is a branch point. The condition on $y_i$
forces the plus sign in every row. The sixteen independent choices of the four
$y_i$ give isolated fixed points with derivative $-1$ on the tangent space.
Lefschetz gives $\Tr(J\mid H^3)=2+2\cdot3-16=-8$.

\emph{Integral gluing.}
Use $\FF_2$ coefficients and put $s=\operatorname{rank}(1+J\mid H^3)$.
Then $s\le2$ from the rational rank. By the dual presentation, $H^2$ is the
edge space modulo the column span of the meridian matrix $M$. If $P$ is the
edge permutation above, binary elimination gives
$\operatorname{rank}[M\mid I+P]-\operatorname{rank}M=27-11=16$.
Consider the Borel cohomology spectral sequence for $\langle J\rangle$, inverting
the degree-one generator $u$ of $H^*(B\langle J\rangle,\FF_2)$ and extending
scalars to $\FF_2(u)$. Equivalently work in sufficiently high total degree, since
there are only seven rows. The periodic resolution gives
$\ker(1+J)/\operatorname{im}(1+J)$ in each stable row. By duality the dimensions
from row zero to row six are
\[
                 1,\quad0,\quad5,\quad12-2s,\quad5,\quad0,\quad1 .
\]
The limiting dimension is sixteen. Indeed remove small invariant balls around
the fixed points. The complement and boundary spheres are free, so their
equivariant cohomology is that of finite-dimensional quotients. After inverting
$u$ in Mayer--Vietoris only the fixed-point contributions survive.

Row zero survives by a fixed section, and row six by the equivariant Gysin class
of a fixed point, restricting on the fibre to a point class. At least four
dimensions survive in row two. On each $C_i\simeq\PP^1$ the involution is diagonal
in suitable coordinates with eigenvalues $1,-1$. Pull back a linearised
$\mathcal O(1)$ from each row. Its equivariant first Chern class restricts at
the fixed points to $u^2$ times the corresponding Boolean coordinate, since the
complex sign line has mod-two first Chern class $u^2$. These four functions are
independent modulo constants on the full Boolean cube. After multiplication by
any sufficiently high power of $u$, a relation dropping into rows below two would
be impossible, as only the constant row survives there.

The only differentials left are $d_2$ from row four to three and from three to
two, and $d_3$ from four to two. The two $d_2$ maps have equal rank by the product
rule on rows four and three, whose product vanishes in degree seven. Indeed the
pairings of complementary stable rows are perfect since $1+J$ is self-adjoint
and its image is the annihilator of its kernel. Total incoming rank at row two
is at most one. Hence all differentials together have rank at most two, whence
$16\ge24-2s-4$. Thus $s=2$.

Finally the two intersections are primitive in $H$ and are each other's
orthogonal complements. Projection onto $U$ maps $H$ onto $M_U^\vee$ by
extension of linear forms from a primitive summand. Therefore
$(1+J)H=2M_U^\vee\subset M_U$. Its reduction has dimension two and
$M_U/2M_U$ injects into $H/2H$. Nakayama gives equality with $M_U$, so $k^U=1$.
Projection onto either summand identifies $H/(M_W\oplus M_U)$ with its discriminant
group. This proves the list for $W$. At odd primes the two
eigenspaces are integrally orthogonal direct summands by the projectors
$(1\pm J)/2$, hence both are unimodular there.
\end{proof}

\begin{corollary}[Cycles over a multiquadratic field]\label{cor:descent-eight}
For rational rows as above and $K=\QQ(\gamma_1,\gamma_2,\gamma_3)$
the even cohomology has integral bases represented by cycles over $K$,
and the pure middle tensors $P_H$ and $2P_U$ are classes of cycles
over $K$ with integral coefficients, after the appropriate twists.
\end{corollary}
\begin{proof}
The boundary divisors, defined over $K$, span integral $H^2$ by the dual
meridian presentation. We verify the corresponding assertion for curves.
For a vector in the kernel of the meridian map the sums of its edge coefficients
at the four vertices in row $i$ all equal an integer $c_i$, by the defining
relation of $V_i$. For a curve this is its degree under projection to $C_i$,
since the pullback of a puncture is the sum of the incident divisors with
multiplicity one. To realise the $i$-th coordinate vector fix a zero and a pole
in two other rows and a nonpunctured $K$-point in the fourth. Vary the $i$-th
point freely. There is no two-by-two node on this curve. Each $C_j$ is rational
over $K$ since it has a point over zero.

The subgroup with all $c_i=0$ has rank $37-4=33$. Above a two-by-two node
the exceptional line has intersection vector the corresponding signed square
up to overall sign. Indeed the local equation is $xy=uv$ after multiplying a
coordinate by a unit. In the small resolution the four toric rays satisfy the
rectangle relation with coefficients $1,-1,-1,1$. The two divisors off the
chosen diagonal each meet the line transversely at one end, and the other two
degrees follow from the principal coordinate divisors. The row covers are
unramified at the node. All $96$ lines are defined over $K$ and the third
Smith calculation proves that their span is primitive of rank $33$. They
therefore generate this subgroup integrally.

Choose integral dual bases of divisors and curves over $K$. Subtract from the
diagonal the exterior products for these bases in both orders and the two end
terms from a $K$-point (for example a rational point on a split exceptional line). What remains represents the pure middle projector,
equivalently the tensor $P_H=P_W+P_U$ up to sign. Composing with $1+J$ gives
$2P_U$. Both are integral algebraic classes over $K$.

\end{proof}
\subsection{Pairing tensors}
\begin{proposition}[Symplectic first fundamental theorem]\label{prop:lat-fft}
Over an infinite field $k$ let $V$ be a finite-dimensional space with
a nondegenerate alternating form. The invariants in $V^{\otimes 2r}$
are spanned by all placements of $r$ copies of $P_V$ on disjoint
pairs of positions. In characteristic zero the odd invariant spaces vanish.
\end{proposition}
\begin{proof}
Identify the last $r$ factors with duals by the form. The result of
Dipper, Doty and Hu \cite[Theorem~1.4]{DipperDotyHu} says that the
commuting endomorphisms of $V^{\otimes r}$ are the image of the Brauer
algebra over an arbitrary infinite field. Each basis diagram is a
matching on $2r$ vertices. Under the identification an edge between
the two rows is an identity, and an edge inside a row is an evaluation
or a coevaluation. Raising all the indices by the form turns each
into the inverse pairing, up to sign. The odd assertion follows
by applying $-1\in\Sp(V)$.
\end{proof}
\subsection{An integral generation theorem in every tensor degree}\label{ss:allpairs}

We work in arbitrary tensor degree. The argument uses two
auxiliary vector variables. Their pairing is nonzero in characteristic zero
and can vanish in the residue field. The specialization to this last fibre
is the point of the proof.

\begin{theorem}[A primitive alternating plane]\label{thm:allpairs}
Let $R$ be a discrete valuation ring with fraction field $F$ of characteristic
zero, and $H$ a free unimodular alternating lattice of rank $2n\ge4$ over $R$.
Let $s,t$ span a primitive plane, meaning that $Rs+Rt$ has rank two
and $H/(Rs+Rt)$ is torsion-free. Assume $d=\langle s,t\rangle\ne0$.
Put $U=Fs+Ft$, $W=U^\perp$. For every $r\ge0$ the lattice
\[
 H^{\otimes 2r}\cap
 \left((H\otimes F)^{\otimes 2r}\right)^{\Sp(W)\times\SL(U)}
\]
is generated by products on disjoint pairs of the two tensors
$P_H$ and $dP_U$. In particular the assertion holds when the residue
characteristic is two and $d$ has arbitrary positive valuation.
\end{theorem}

We supply the invariant-theoretic details to control reduction at small primes.
In the proof, tensor invariants are identified with multilinear forms using
the perfect form on $H$. Up to harmless signs the two generators then become
\[
 h_{ij}=\langle v_i,v_j\rangle,\qquad
 b_{ij}=\langle v_i,s\rangle\langle v_j,t\rangle
       -\langle v_i,t\rangle\langle v_j,s\rangle .
\]
Indeed projecting to $U$ uses the inverse of its two-by-two form matrix.
The minor $b_{ij}$ equals $d$ times the pairing of the projections.

\begin{lemma}[Two auxiliary letters]\label{lem:twoaux}
Over any algebraically closed field $k$, use independent vector variables
$v_1,\ldots,v_m,s,t$ in a standard symplectic space of dimension $2n$.
Let $B$ be the subalgebra of the polynomial ring generated by all pairings
of these variables. Let $D_j$ be the $\SL_2$-invariants in $B$ of degree
one in each $v_i$ and total degree $2j$ in $s,t$, with $\SL_2$ acting by
linear combinations on the two auxiliary letters. Write $d=\langle s,t\rangle$
for the variable pairing. In this lemma $m,j\ge0$, $n\ge2$ and
$a_{-1}=0$. Evaluation leaves the $v_i$ as variables.
\begin{enumerate}
\item $a_j=\dim D_j$ is independent of the characteristic. The space $D_j$
is spanned by products of $h_{il},b_{il}$ on pairs partitioning the $m$ slots,
with a power of $d$ supplying the remaining degree.
\item Evaluation at a fixed ordered independent isotropic pair $(s_0,t_0)$
has kernel $dD_{j-1}$ on $D_j$, with $D_{-1}=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{An integral combinatorial basis.}
Take the polynomial ring $A$ of entries above the diagonal of the formal
alternating matrix indexed by the ordered letters $v_1<\cdots<v_m<s<t$.
There is an equivariant surjection $A\to B$. For each semistandard tableau
(weak rows and strict columns) with even column lengths take the product
of the principal Pfaffians on its columns. These form a basis in $A$.
For the count, monomials in a fixed multidegree are symmetric nonnegative
integer matrices of the given row sums with zero diagonal. Under ordinary
matrix Robinson--Schensted--Knuth insertion each symmetric matrix
corresponds to a single semistandard tableau of that content.
Knuth's trace formula \cite[Theorem~4]{Knuth} identifies the sum of the
diagonal entries with the number of columns of odd length. Thus a zero
diagonal is equivalent to even column lengths. See also \cite{StanleyEC2}.

For independence evaluate first on a symplectic space large enough for every
column and order its coordinates in successive symplectic pairs. Filter by
the lexicographic multidegree counting total occurrences of coordinates
$1,2,\ldots$ in all vectors, taking the lexicographically largest part.
For a column of length $l$ this part is the flag minor using the first $l$
coordinates and the indicated letters. Indeed the Pfaffian of the Gram
matrix expands as the sum of the minors using $l/2$ complete symplectic pairs.
This identity follows by expanding the exterior power over characteristic
zero and then using its integer coefficients. In each flag minor the leading
monomial for the coordinate-first order, earlier letters first within a
coordinate, is the diagonal. The product records exactly the multiset in
each tableau row, which recovers the tableau. Thus the products are independent
in every characteristic. On evaluating in dimension $2n$, those with a column
longer than $2n$ vanish and all the others remain independent by the same
leading terms. This describes bases of $B$ and of the kernel of $A\to B$.

\emph{A filtration stable under the auxiliary group.}
Fix the total auxiliary degree and the ordinary multidegree. We show that
the pieces of $A$, its kernel and $B$ have filtrations with quotients tensor
products of symmetric powers of the standard two-dimensional module, with a
list independent of the field. For $A$ and the kernel use the large-space
evaluation, and for $B$ the dimension-$2n$ evaluation. The preceding coordinate
multidegree filtration is stable under mixing $s,t$. Its leading multidegree
specifies the row lengths of the tableau, hence its shape. The leading products
of flag minors for a shape are independent, so they identify the corresponding
graded piece.

Filter each such piece a second time by the lexicographic counts of the
\emph{ordinary} letters in coordinates $1,2,\ldots$. This is again stable.
The largest part of a flag minor places the ordinary letters in the initial
coordinates of that column, leaving its last zero, one or two positions for
auxiliary letters. The resulting count gives the ordinary subshape. Fix an
ordinary subtableau. Its contribution is the product of its flag minors.
A column with two remaining places, in rows $i,i+1$, contributes the fixed
determinant $s_i t_{i+1}-s_{i+1} t_i$. A single remaining place in row $i$
contributes $s_i$ or $t_i$. In any row the forced $s$ entries lie to the
left of the single places and the forced $t$ entries to their right. This
follows from the decreasing column lengths of both shapes. Thus if there
are $u_i$ single places in row $i$, their monomials run once through all
$s_i^b t_i^{u_i-b}$, $0\le b\le u_i$, independently in every row. The
ordinary flag products are independent by their diagonal monomials. The
fixed determinant factors are nonzero and common for the two shapes.
This proves independence in the second grading and gives, for each ordinary
subtableau, precisely $\bigotimes_i\operatorname{Sym}^{u_i}(k^2)$, up to
the self-duality of the standard module. The description also applies to
the kernel since the excluded column condition depends only on the shape.

\emph{Exactness on these filtrations.}
The tensor product of symmetric powers of degrees $a,b>0$ maps onto the
symmetric power of degree $a+b$ by multiplication. Its kernel is the
product in degrees $a-1,b-1$ multiplied by the two-vector determinant:
the determinant kills the diagonal restriction and dimensions agree.
Induction therefore refines all the filtrations to individual symmetric
powers, with the same multiplicities in all characteristics.

For clarity, a fixed vector in a quotient lifts to a fixed vector whenever
the kernel has such a filtration. It suffices to prove this for one symmetric
power, realised as forms of degree $b\ge0$ on $k^2$ with
$(gP)(v)=P(g^{-1}v)$. For a lift $w$ put $c(g)=gw-w$.
Choose $w$ fixed by the diagonal torus using its weight decomposition.
Write $e=(1,0)$ and $u(x)$ for the upper unipotent matrix. The polynomial
$f(x)=c(u(x))(e)$ satisfies $f(z^2x)=z^{-b}f(x)$ by conjugation, and $f(0)=0$.
It is zero. Consequently $L(g^{-1}e)=c(g)(e)$ is well defined on the punctured
plane: the stabiliser of $e$ is the upper unipotent subgroup and
$c(gh)=c(g)+g c(h)$. This is a regular function, as one can complete a nonzero
vector to a determinant-one matrix regularly on either coordinate chart. It
extends across zero since the intersection of the two coordinate localisations
in the rational function field is the polynomial ring. Left multiplication of
$g$ by diagonal matrices shows that $L$ is homogeneous of degree $b$. The
cocycle identity gives $L(h^{-1}v)-L(v)=c(h)(v)$, so $w-L$ is fixed.
Iteration proves the lifting assertion. In particular the dimension of the
invariants counts the degree-zero symmetric powers because a positive-degree
form fixed by $\SL_2$ is constant on the punctured plane and hence zero.

It follows that $\dim D_j$ is independent of the field, and every element
lifts to an invariant in $A$. In the abstract variables, first fix the pairs
of ordinary letters already matched to one another and the exponent of $d$.
The other letters each supply one copy of the two-dimensional representation,
from their two pairings with $s,t$. Its multilinear invariants are spanned
by matchings of determinants by the symplectic first fundamental theorem
in rank two, \cref{prop:lat-fft}. This proves (1).

\emph{The isotropic fibre.}
If a polynomial in $D_j$ evaluates to zero at the chosen pair for all ordinary
vectors, it vanishes at every independent pair of pairing zero by symplectic
change of basis. These pairs are dense in $d=0$: the bilinear polynomial $d$
is irreducible since its coefficient matrix has rank greater than one, and the
independent locus is nonempty for $2n\ge4$. Thus the polynomial is divisible by
$d$ in the ambient polynomial ring. We verify divisibility inside $B$ itself.
In the tableau basis, those products with a column consisting just of $s,t$
are precisely the multiples by $d$ of basis products of the lower degree.
Appending this column on the right preserves the row order, since every first
row entry has a strictly larger entry below it. Subtract these products. If
any remainder were nonzero, its leading monomial in the order above would
lack $s_1$, since a first row entry $s$ forces the column $s,t$. But the
leading monomial of $d$ is $s_1t_2$, a contradiction. The quotient in $B$ is
invariant since $d$ is invariant and the ring is a domain. This proves (2).
\end{proof}

\begin{proof}[Proof of \cref{thm:allpairs}]
If $d$ is a unit the integral lattice splits orthogonally. In symplectic
coordinates the dimension of the span of the pairing tensors is constant
in all characteristics. Indeed the products are the squarefree multidegree
part of the coordinate ring of the variety of alternating matrices of
rank at most the dimension of the space: any such matrix is a Gram
matrix by the normal form of an alternating pairing. The standard
Pfaffian basis used in \cref{lem:twoaux} gives the same number of
basis elements over the fraction and residue fields. Thus a full rank
minor is a unit and the pairing products span the integral intersection.
Apply this to each summand and expand the direct sum of tensor slots.
Otherwise put $m=2r$.
Primitivity makes the reductions of $s,t$ an independent isotropic pair.
Work over an algebraic closure of the residue field, which preserves matrix
ranks. By \cref{lem:twoaux} the span of products with exactly $j$ minor
factors $b$ and $r-j$ factors $h$ has dimension $a_j-a_{j-1}$ at the
reduced pair, since positive powers of the variable pairing vanish there.
These spans are independent as $j$ varies. Indeed a symplectic torus can
scale the isotropic plane by $z$ and its partner plane by $z^{-1}$, acting
trivially on the remaining coordinates. The corresponding weights on the
products are $2j$ up to a common sign convention. Characters of an algebraic
torus remain distinct in positive characteristic. The rank after reduction
of the whole list is therefore $\sum_{j=0}^r(a_j-a_{j-1})=a_r$.

In characteristic zero the rational invariants are generated by products
of the two summand pairings by the symplectic first fundamental theorem.
Equivalently they are generated by $h$ and $b$, since $d$ is nonzero in $F$.
Each such product with $j$ minor factors is, up to a nonzero scalar, an
evaluation of a member of $D_r$: multiply it by the variable pairing to the
power $r-j$. The rational rank is thus at most $a_r$ by characteristic
independence. It cannot be smaller than the reduced rank. We have equality,
so a maximal minor is a unit. Select the columns of this minor. Projection
to its rows is an isomorphism from their span onto $R^{a_r}$, with
inverse given by the inverse minor. Every integral vector in the
rational span therefore has integral coordinates in the selected
columns, proving saturation. The empty product gives the claim at
$r=0$.
\end{proof}
\section{The Hodge line and a one-parameter variation}\label{sec:r5family}
We pass from a local test at a single point to the monodromy of
the entire curve. The specialisation statements specify the order of
the quantifiers.

\subsection{A crystalline relative position and the depth bound}
\label{ss:r5position}

There is a way to pose the mixed calculation using only the decomposition
group at the coefficient prime. We use the Hodge line in place of the
direction of an inertia transvection. Throughout this subsection $\ell\ge11$
is good, $D=D_{\cris}(W_\ell)$, $F$ is its linear crystalline Frobenius,
and $v$ generates $\mathrm{Fil}^3D$. The pairing is written with values
in the coefficient field by choosing a basis of the Tate line. Set
\[
 F^\dagger=\ell^3 F^{-1},\qquad Q_F=F+F^\dagger,
 \qquad \mathcal B(v)=[v,Q_Fv,Q_F^2v,Q_F^3v].
\]
Here the dagger denotes the adjoint for the alternating form. No hypothesis
on the slopes or on semisimplicity of crystalline Frobenius is imposed.

\begin{lemma}[A polynomial identity over a local ring]\label{lem:r5pfaffian}
Let $B$ be self-adjoint on a free symplectic module of rank $2s$ over
a commutative local ring in which two is invertible. Then $B$ is
annihilated by a monic polynomial of degree $s$.
\end{lemma}
\begin{proof}
Choose a symplectic basis with form matrix $J$. The polynomial is
$\operatorname{Pf}(J(X-B))/\operatorname{Pf}(J)$. Indeed $JB$ is
alternating. Work first over the rational function field in the independent
entries above the diagonal of a universal alternating matrix $JB$ over
$\QQ$. The square of the indicated polynomial is the characteristic
polynomial. The former has distinct roots over a splitting field, as
seen by specialising $B$ to distinct scalars on the successive symplectic
planes. The generalised eigenspaces are mutually orthogonal by
self-adjointness and each has dimension two. A self-adjoint map on a
symplectic plane is scalar. Hence the polynomial annihilates $B$.
This is an identity in the universal integral polynomial ring since
$\det J=1$ and $\operatorname{Pf}(J)=\pm1$. Specialisation proves the claim.
\end{proof}

Use the Fontaine--Laffaille lattice $\mathcal D$ of the geometric lattice
$M_W$, in the convention of \ref{P3}. Choose $v$ primitive therein.
For an integral matrix $C$ write $\delta_j(C)$ for the minimum valuation
of its $j$-rowed minors, with value infinity if all vanish. The minimum
is independent of the ambient integral basis.

Define $d_\ell$ as the supremum of $n\ge1$ for which $M_W/\ell^n M_W$
has a Galois-stable orthogonal splitting of ranks four and six. Use
zero for the empty supremum. Reduction carries any such splitting to
one at every lower level.

\begin{theorem}[Testing the Hodge line]\label{thm:r5line}
For \eqref{eq:lift}, rank four of $\mathcal B(v)$ over $\Ql$ implies
$G_\ell=\GSp_{10}$. For all sufficiently large $\ell$ one has
\[
                 d_\ell\le \delta_4(\mathcal B(v)).
\]
More generally, for an orthogonal decomposition of a crystalline
representation of $\Gal(\overline{\QQ}_\ell/\Ql)$ with perfect
alternating pairing into $\Ql(-3)$ and Hodge range $[0,3]$
with one-dimensional $\mathrm{Fil}^3$, the rank of the sequence
$(Q_F^jv)_{j\ge0}$ is at most half the dimension of the summand
carrying the Hodge line. The same bound applies to the size of a
nonvanishing minor for a splitting modulo $\ell^n$ of a perfectly paired
lattice in this range, when the entries and minors are taken modulo
$\ell^n$.
\end{theorem}
\begin{proof}
Crystalline comparison respects direct sums, filtrations and duality.
Thus a rational splitting in \cref{thm:A} places $v$ in one summand of
dimension at most six and preserves this summand under $Q_F$. Apply
\cref{lem:r5pfaffian} to its restriction. This argument proves the general
rational bound as well.

For precision about the integral argument, use the covariant
Fontaine--Laffaille functor for which a line of filtration jump $i$
and Frobenius $\ell^i$ corresponds to $\Zl(-i)$, over the unramified
base $\Ql$. We use the lattice, reduction and full faithfulness
properties in \cite[\S2.3]{P1GHLS} and the tensor and twisted duality
properties of \cite[\S4, in particular Lemmas 4.18 and 4.23]{R5Booher}.
The range $[0,3]$ satisfies $2\cdot3\le\ell-2$. These functorial
properties do not require distinct jumps. In particular the perfect
form with values in $\Zl(-3)$ transfers to the lattice, as is also
seen by transferring the isomorphism with its twisted dual at each
finite level and taking the inverse limit. We have
$\mathrm{Fil}^1\mathcal D=v^\perp$ by compatibility, ranks and saturation.
Both $F$ and its adjoint preserve the lattice. The adjoint is reduced
as an integral map, without inverting $\ell$ after reduction.

An orthogonal splitting modulo $\ell^n$ gives a self-adjoint idempotent.
Full faithfulness and duality give a self-adjoint idempotent on the reduced
filtered module commuting with the divided Frobenius maps. Its two images
are free of the prescribed ranks, by reducing modulo $\ell$ and using
dimension preservation. Their restrictions of the form are perfect.
On the free rank-one top filtration the idempotent is zero or one.
The same polynomial identity therefore annihilates the columns in the
corresponding summand, over $\Zl/\ell^n$. In particular all four-rowed
minors vanish modulo $\ell^n$ for a splitting of sizes four and six.
Apply the definition of $d_\ell$ for every $n\le d_\ell$.
\end{proof}

\subsection{Reduction to three columns at a unit Hodge pairing}
\label{ss:r5three}

The preceding integral estimate can lose precision because some entries
include powers of $\ell$ forced by filtration. Write $w=\ell^{-3}Fv$
and suppose that $\langle v,w\rangle$ is a unit. This condition is on
the relative position. The divided image $w$ is integral by strong
divisibility. Define
\[
 H=(\Zl v+\Zl w)^\perp,\quad \pi_H:\mathcal D\longrightarrow H,\quad
 z=\pi_H Fw,\quad L=\pi_H\ell^{-1}F|_H,\qquad B=L+L^\dagger .
\]
All projections are along the displayed orthogonal complement.
As $H\subset\mathrm{Fil}^1\mathcal D$, the map $L$ is integral.
For $h\in H$, $Fh$ is orthogonal to $Fv$, hence to $w$.
Consequently $Fh/\ell$ differs from $Lh$ by a multiple of $w$.
It follows that $L$ is a similitude of multiplier $\ell$ over $\Ql$
and $L^\dagger L=\ell$ integrally.

\begin{proposition}[Three-column criterion]\label{prop:r5three}
Put $\mathcal C=[z,Bz,B^2z]$. If $\mathcal C$ has rank three over
$\Ql$, then $G_\ell=\GSp_{10}$. For $\ell\ge11$
one has
\[
                   d_\ell\le\delta_3(\mathcal C).
\]
If the four-dimensional summand carries the Hodge line then already
$z,Bz$ are dependent over $\Ql$.
\end{proposition}
\begin{proof}
The block carrying $v$ contains $w$. Removing their symplectic plane
leaves a symplectic summand of $H$ of rank at most four that contains
$z$ and is preserved by $L$ and its adjoint. Indeed both original
summands are preserved by Frobenius and orthogonal projection onto
$H$. Apply \cref{lem:r5pfaffian} in rank at most four, or rank two
if $v$ lies in the smaller block.

At a finite level the idempotent commutes with the map
$\varphi_3:\mathrm{Fil}^3\mathcal D\to\mathcal D$ sending $v$ to $w$,
and with $\varphi_1:\mathrm{Fil}^1\mathcal D\to\mathcal D$ restricting
to $F/\ell$ on $H$. Hence the whole calculation descends modulo
$\ell^n$ at the original precision. The three-rowed minors vanish there.
Now take the supremum over $n$.
\end{proof}

\begin{remark}[Information needed for the test]\label{rem:r5information}
The Hodge pairing above is not inferred from the Newton polygon.
There is a direct scalar expression for some of the mixed data. Let
$P(T)=\det(T-F)$, and use the orthogonal splitting into the ordered
plane $(v,w)$ and $H$. The column of $Fv$ is $\ell^3w$ and the image
of $H$ has no $v$-component. The $(2,1)$ entry of $(T-F)^{-1}$, by
its cofactor, gives
\[
 \frac{\langle v,(T-F)^{-1}v\rangle}{\langle v,w\rangle}
              =\frac{\ell^3\det(T-\ell L)}{P(T)} .
\]
A splitting forces $P(T)$ and $\det(T-\ell L)$ to have a common
factor of degree at least four, since the block complementary to the
one carrying $v$ is entirely in $H$ and $\ell L$ equals $F$ there.
The determinant on the right can be recovered from $P$ and the
moments $\langle v,F^jv\rangle$ for $1\le j\le9$ by expanding at
infinity, since the numerator has degree eight. Reciprocity in
dimension eight even permits stopping at $j=5$. Computing these moments
requires the Hodge line and the comparison isomorphism. Individual
Frobenius polynomials alone do not provide this evaluation.
\end{remark}
\begin{example}[All finite local depths with the same polynomial]\label{ex:r5depth}
The bound by three columns is sharp for filtered modules. Fix
$\ell\ge11$ and a symplectic basis of pairs $(v,w)$ and $(e_i,f_i)$,
$1\le i\le4$, with each ordered pairing one. Take
$\mathrm{Fil}^3=\Zl v$, $\mathrm{Fil}^2=\langle v,f_1,\ldots,f_4\rangle$
and $\mathrm{Fil}^1=v^\perp$, with the two extreme steps understood.
For any integer $a\ge0$ put $z=e_1+e_2+\ell^a e_3$. On the last
four planes set $Le_i=i e_i$, $Lf_i=(\ell/i)f_i$. Define
\[
 Fv=\ell^3w,\qquad Fw=-v+w+z,\qquad
 Fh=\ell\bigl(Lh+\langle z,Lh\rangle w\bigr)\quad(h\in H).
\]
The pairing of $Fw$ with $Fh$ vanishes by cancellation and the other
pairings give multiplier $\ell^3$. The filtered columns are divisible
by their required powers, including those of $f_i$ since $Lf_i$
is divisible by $\ell$. Their divided determinant is a unit as
$v_\ell(\det F)=15=3+4+8$. These data give a strongly divisible
filtered module. The subspace spanned by the $e_i$ is invariant,
as is its orthogonal complement. The resulting three diagonal
blocks give
\[
 \det(T-F)=(T^2-T+\ell^3)
             \prod_{i=1}^4 (T-\ell i)(T-\ell^2/i),
\]
independent of $a$.

The rows of $\mathcal C$ for $e_1,e_2,e_3$ form a Vandermonde
matrix on $i+\ell/i$ with respective row factors $1,1,\ell^a$.
All other rows vanish, so $\delta_3(\mathcal C)=a$ exactly.
For $1\le n\le a$ the planes indexed by $3,4$ split off modulo
$\ell^n$, including for the divided maps. In fact the only couplings
to those planes in the divided columns are multiples of $\ell^a$.
At $n=a+1$ the determinant forbids any such orthogonal splitting.
Replacing $\ell^a$ by zero gives a splitting at every level.
These are local filtered examples and do not claim to be fibres of
the reciprocal family.
\end{example}

\subsection{A reciprocal pencil and a geometric transvection}
\label{ss:r5pencil}

The distinction between the Galois group of one rational point and the
geometric fundamental group of a family can be made explicit. Vary
only the last row of \eqref{eq:lift}, taking
\begin{equation}\label{eq:r5pencil}
 (a_4,b_4)=(u/7,-1/(2u)),\qquad
 S=\{1,2,-9,-18,7/9,14/9,-7,-14\}.
\end{equation}
Recall that $C\subset\Gm$ is the complement of $2u^2+7=0$ and the eight
points $u=7/s$, $s\in S$. These are the row coincidence and the
transversal coincidences, respectively. Indeed $S$ consists of all
products of the first three choices, and $s\mapsto -14/s$ exchanges
complementary choices. The point $u=1$ is the original fibre.
Use the same resolution over $C$. The $A_i$ are constant, so the
projector defining the rank-ten local system descends over this base.
Let $\mathcal M$ be its Betti lattice, intersecting the rational image
with integral cohomology modulo torsion.

\begin{theorem}[Monodromy of the pencil]\label{thm:r5pencil}
For \eqref{eq:r5pencil}, the geometric algebraic monodromy group
on the rank-ten part is $\Sp_{10}$ at every coefficient prime.
The arithmetic algebraic monodromy group over $\QQ(u)$ is $\GSp_{10}$
at every coefficient prime. The geometric image is open in
\[
              \prod_\ell\Sp(\mathcal M\otimes\Zl),
\]
where each factor denotes the integral isometries of the lattice
with its induced pairing. In particular it contains the entire
product outside a finite set of primes, supported there.
\end{theorem}
\begin{proof}
\emph{The singular fibre.}
At $u=7$ exactly two transversal choices collide, those selecting
all first or all second entries. All rows have distinct nonzero
entries there. At the boundary the zero and pole coordinates are
unbranched, and the remaining nonzero finite coordinates can be
included in relative local coordinates as in the open-fibre argument
of \cref{thm:boundary}. Thus there are no boundary singularities.
In the product of the four double covers near a critical point,
$\log(\prod z_i)$, with the branch of the logarithm zero at the
point, is a sum of functions of the four local ramification
parameters and $u$. The Hessian in the four parameters is diagonal
and nonsingular, since each cover is simply ramified. At the two
critical sections the products of the $z_i$ are $7/u$ and $u/7$.
Both have nonzero derivative. The total space is smooth near the
nodes, and each node has smoothing parameter a local parameter at
$u=7$. The involution $J$ exchanges the two points.

\emph{Nonvanishing of the projected vanishing cycle.}
On a nearby smooth fibre consider
\[
 \omega=\frac{d\log z_1\wedge d\log z_2\wedge d\log z_3}
                   {y_1y_2y_3y_4}.
\]
At ramification the differential of the corresponding coordinate
cancels its square root, using any three independent logarithmic
coordinates. At a boundary divisor the logarithmic volume form has
a simple pole and exactly one polar coordinate has a simple pole
in its $y_i$, cancelling it. These are all boundary divisors since
the resolution is small. Regularity in codimension one on the smooth
fibre gives a global holomorphic form. It transforms by $\chi$ and
has $J$-eigenvalue $-1$, using $\prod\gamma_i=\prod z_i=1$.

Near a node the form is, up to sign, the residue of
$\bigwedge_i(d\log z_i/y_i)$ divided by $\prod z_i-1$.
The numerator is nonzero in the four ramification parameters at the
node. By the analytic Morse lemma with parameter, in coordinates
$\sum x_i^2=t$ the residue is a holomorphic unit times the standard
residue of $dx_1\wedge\cdots\wedge dx_4/(\sum x_i^2-t)$.
On the real sphere for $t>0$ its integral is a nonzero constant
times $t$ plus $O(t^{3/2})$, by $x_i=\sqrt{t}\,s_i$ and the
nonzero area integral on the unit sphere. Thus for the class $\delta$
of the vanishing sphere, identified with its Poincar\'e dual,
$d=e_-\delta$ is nonzero. Here the projector is self-adjoint.

\emph{A transvection.}
The two vanishing spheres are disjoint. Their classes are $\delta$
and $\pm J\delta$ with compatible paths to the same nearby fibre.
Picard--Lefschetz theory \cite[Expos\'es XIV--XV]{R5SGA} gives the
product of their two transformations with the same sign $\epsilon$,
since both smoothing parameters have local degree one. There is
no cross term by disjointness. Projecting to $W$ gives
\[
                    x\longmapsto x+2\epsilon\langle x,d\rangle d.
\]
Indeed $e_-J\delta=-d$ and the two terms agree after projection.
This is a genuine transvection.

\emph{From one coefficient prime to all.}
At $3$ the arithmetic image contains the image of the section
$u=1$, which is Zariski dense in $\GSp_{10}$ by \cref{prop:three}.
The geometric Zariski closure is normal therein and contained in
$\Sp_{10}$ by the pairing. It contains the transvection by comparison
with singular cohomology. Its conjugates under $\Sp_{10}$ have all
nonzero directions over the algebraic closure. They generate
$\Sp_{10}$. Equivalently their logarithms span the symplectic Lie
algebra, identified with the symmetric square. The Betti monodromy
is rational and its closure after extension to $\QQ_3$ is this
geometric algebraic group, by the comparison of fundamental groups
and cohomology over $\CC$. Zariski closure of a rational set commutes
with field extension, by expanding the coefficients of a polynomial
in a basis of their rational span. Thus the same assertion holds at
every $\ell$. The arithmetic multiplier has infinite image at each
$\ell$, proving the arithmetic assertion.

\emph{Separating the integral factors.}
Write $T=1+N$ for the Betti transvection. Since $N^2=0$, the
adelic closure contains $1+aN$ for every $a\in\widehat{\ZZ}$,
by density of the integers. Taking $a$ supported at one prime
and conjugating by Betti monodromy shows that the subgroup
supported at that prime contains all integral parameters on the
corresponding conjugate lines. Its Lie algebra contains the
conjugates of $N$ and is the full symplectic Lie algebra by Zariski
density. Thus the closed subgroup supported at each prime is open
in its factor.

\emph{Uniform surjectivity away from finitely many primes.}
Choose $28$ directions from the orbit of $d$ such that any ten are
independent. This is possible successively by Zariski density of
the orbit in the vector space, avoiding finitely many proper spans.
Remove $2$, primes of degeneracy of the lattice pairing, denominators
of the chosen vectors and primes dividing a nonzero ten-column
determinant of the list after clearing denominators. In the resulting
residue space the subgroup supported at $\ell$ has all transvections
in each of these directions with arbitrary parameters. Call a
nonzero vector available if this holds for its line. For two available
vectors $x,y$ with $\langle x,y\rangle\ne0$, conjugation by a
transvection gives the direction of $x+y$. If the pairing is zero
and $x+y\ne0$, choose a listed vector $a$ outside the three orthogonal
hyperplanes to $x,y,x+y$. Each contains at most nine listed vectors.
The successive additions giving $x+a$, $x+a+y$ and $x+a+y-a$
have nonzero pairings. Thus every nonzero vector is available.

For completeness, transvections generate the finite symplectic group.
They carry any nonzero vector $x$ to any other $y$ using direction
$y-x$ when the pairing is nonzero, and an intermediate vector outside
two hyperplanes otherwise. After fixing one vector $e$ of a symplectic
pair, two candidate partners $f,f'$ with $\langle e,f\rangle=
\langle e,f'\rangle=1$ can be joined in the same way, since the
difference lies in $e^\perp$. When necessary use $f+ce$ as intermediate
partner, avoiding the at most two forbidden values of $c$. Induction
on the orthogonal complement proves generation.

Finally at every layer $j\ge1$, modulo $\ell^{j+1}$ the kernel of
reduction modulo $\ell^j$ embeds by $1+\ell^j X\mapsto X\bmod\ell$
in the additive symplectic Lie algebra. The supported subgroup
contains the $\ell^j$-parameter transvections and their conjugates,
which span that algebra in the layer by reduction surjectivity and
polarisation of squares. Successive lifting and closedness give the
entire factor. Finite supported products are dense in the product
of the supported subgroups, proving adelic openness.
\end{proof}

\begin{corollary}[Specialisation with bounded residue degree]\label{cor:r5CT}
Fix a positive integer $d_0$ and a finite set of coefficient primes.
For all but finitely many closed points of $C$ of degree at most
$d_0$, the arithmetic groups on the rank-ten factor are $\GSp_{10}$
at all these primes. For each of them the indices in the corresponding
arithmetic image of the family are uniformly bounded off this finite
set.
\end{corollary}
\begin{proof}
The lattice representation of $\pi_1(C)$ is geometrically Lie perfect
because the geometric Lie algebra is $\mathfrak{sp}_{10}$.
Apply \cite[Theorem~1.1]{R5CT} to this smooth geometrically connected
curve over $\QQ$, one coefficient prime at a time. An open subgroup
of the arithmetic image is Zariski dense by connectedness. Take the
finite union of exceptional sets.
\end{proof}

\begin{corollary}[Change of the fixed rows]\label{cor:r5vary}
Start with any rational nondegenerate reciprocal tuple of rank ten
whose algebraic monodromy is full at one coefficient prime. In
particular the reductions at $11,13,17$ of \cref{cor:rows} suffice.
Vary a row by $(a,b)\mapsto(ua,b/u)$ and let $S'$ be the multiset
of products formed by choosing one slope in each of the other rows.
If some $s\in S'$ occurs once and $ab s^2\ne1$, the conclusions of
\cref{thm:r5pencil,cor:r5CT} hold on the nondegenerate open set of
this pencil.
\end{corollary}
\begin{proof}
At $u=1/(as)$ the two moving slopes are $1/s$ and $abs$, distinct
by hypothesis. The complementary fixed product $1/(abs)$ has the
same multiplicity as $s$ by reciprocity. Hence there are exactly
two transverse nodes and the same residue computation gives the
transvection. Use the stipulated full group at $u=1$ in place of
the group at three. The subsequent arguments depend only on the
symplectic representation and the transvection.
\end{proof}

The geometric loop around $7$ belongs to the family. Its membership
in the image of the section at $1$ does not follow. Nor can one take
the union of the finite exceptional sets of \cref{cor:r5CT} over all
coefficient primes and infer finiteness.
\subsection{The local test on a residue disc}\label{ss:r5disc}
The rank defect of the four-column test is confined to a finite set of lifts in a
regular disc. This statement concerns the local criterion itself and
allows points with arbitrary $\ell$-adic coordinates.

\begin{theorem}[Finite failure set in a disc]\label{thm:r5disc}
Let $\ell\ge11$ and consider a good residue disc
$\mathcal U=u_0+\ell\Zl$ in the pencil \eqref{eq:r5pencil} with
smooth proper model over the disc, unit row parameters and good
reciprocal reduction. Suppose that the minimal polynomial of $Q_F$
on the special-fibre isocrystal has degree at least four.
Then $\mathcal B(v_u)$ has rank four outside a finite subset of
$\mathcal U$, where $v_u$ generates the Hodge line of the lift at $u$.
In particular any rational lift outside that finite subset matching
the rows of \eqref{eq:lift} at $11,13,17$ has $G_\ell=\GSp_{10}$.
The hypothesis on the polynomial holds for the discs through $1$
at a set of primes of natural density one.
\end{theorem}
\begin{proof}
The space of lines $[v]$ with $\rk\mathcal B(v)<4$ is closed in
$\PP(D)$. It is proper since the largest invariant factor of $Q_F$
has degree at least four, so a cyclic vector for that factor gives
four independent columns. By smooth proper comparison, transport
using the Gauss--Manin connection in a residue disc identifies the
crystalline Frobenius with the fixed linear map on the special-fibre
isocrystal. See \cite[(3.9) and \S3.4]{R5LV}. The same holds on the
rank-ten projection by functoriality, passing to the constant unramified
extension defining $J$ if needed and descending the projector.

The transported Hodge line is Zariski dense in $\PP(D)$ on every
sufficiently small open subdisc. Here are details of the argument
of \cite[Lemma~3.2]{R5LV} in this situation. Take a rational centre
in such a subdisc and a local algebraic generator of the line over
$\QQ$. In a rational de Rham basis at the centre its coordinates
after horizontal transport are the same formal series over $\QQ$
for the complex and $\ell$-adic germs. Indeed the rational connection
matrix and initial value determine the horizontal identification
recursively. A homogeneous polynomial relation of fixed degree over
$\Ql$ gives a nonzero rational relation in that degree by row reduction
of the coefficient equations, which have only finitely many columns.
Convergence on the complex side gives the same relation on the complex
germ. The projective relation continues analytically to the universal
cover. In particular it holds on the orbit of the starting line under
Betti monodromy. This orbit is Zariski dense by \cref{thm:r5pencil}
and transitivity of the symplectic group on lines, a contradiction.
Changing the horizontal identification only changes coordinates by a
constant invertible matrix.

An infinite failure set in the compact disc would have an accumulation
point there. The minors in an analytic local trivialisation would then
vanish on an open subdisc by the one-variable identity principle.
Density excludes this. The assertion about rational points follows
from \cref{cor:rows,thm:r5line}, since only the block alternatives of
\cref{thm:A} enter the rational criterion. Finally, the discriminant locus for the characteristic polynomial is
a proper conjugacy-stable Zariski closed subset of $\GSp_{10}$.
By \cref{lem:measure} at $3$, the polynomial $P_\ell$ at the original
point is separable for a set of primes of density one. Its roots are distinct, hence its five pair sums
are distinct. The operator $Q_F$ then has minimal polynomial of degree
five, as required.
\end{proof}

The finite set in a residue disc has not been determined. The result
does not decide whether its centre passes the test. In particular a bound on the failure set does not test the centre $u=1$.

\subsection{Uniform bounds on the number of exceptional lifts}
\label{ss:uniformdisc}

Write $k$ for the number of slopes strictly below one, with
multiplicity, taking $k=0$ if there are none. This number is constant
on the residue disc because its special fibre is fixed.
All counts below are of distinct lifts in a single residue disc.

\begin{proposition}[Compulsory factors of the line polynomial]
\label{prop:lineheight}
In the setting of \cref{thm:r5disc}, let $m$ be the minimal polynomial
of $Q_F$, and $m_v$ the monic generator of the ideal of polynomials
$g\in\Ql[X]$ satisfying $g(Q_F)v=0$. For every lift with $k>0$,
$m_v$ is divisible by the same irreducible polynomial of degree $k$,
namely the characteristic polynomial of $Q_F$ on the part of slope
less than one for $F$. In particular, if $k\ge4$ the four-column
criterion succeeds at every lift, without any assumption on $m$.
\end{proposition}
\begin{proof}
Let $E$ be the slope subspace in question. By
the Hodge bound and the
integrality of the break points of the Newton polygon, the $k$ slopes
are all $1-1/k$. Indeed each distinct slope below one contributes
a positive integer to the sum of the defects from one, whereas this
sum is at most one. Each eigenvalue $\alpha+\ell^3/\alpha$ of $Q_F$
on $E$ then has valuation $1-1/k$, since the second term has strictly
larger valuation. Every rational factor over $\Ql$ of the characteristic
polynomial on $E$ has degree divisible by $k$ by taking the valuation
of its constant term. Thus this polynomial is irreducible.

The functional $x\mapsto\langle x,v\rangle$ on $E$ is nonzero.
Otherwise $E\subset\mathrm{Fil}^1D$ and its Hodge number would be
at least $k$, exceeding its Newton number $k-1$ in violation of weak
admissibility. By self-adjointness the functional kills $m_v(Q_F)E$.
Since $Q_F|_E$ has irreducible characteristic polynomial, $m_v(Q_F)|_E$
must vanish. This proves the divisibility, and the rank assertion
follows from $\deg m_v\ge k$.
\end{proof}

\begin{theorem}[Uniform local bound]\label{thm:uniformdisc}
There exist an integer $N\ge9$ and a finite set of primes, depending
only on the pencil \eqref{eq:r5pencil}, with the following property.
At all other primes and on every good disc as in \cref{thm:r5disc}
with $s=\deg m\ge4$, the number of lifts failing the four-column
criterion is at most
\begin{equation}\label{eq:uniformlifts}
          \binom{s-k}{3-k}\bigl(N+1-2(s-3)\bigr)
                   \quad(0\le k\le3),
\end{equation}
and is zero for $k\ge4$. There is a fixed nonempty Zariski open subset
of $C$ on which one can take $N=9$, in the sense that the reduction of
the disc belongs to this open subset. The uniform bounds there are
\[
\begin{array}{c|rrrrr}
 &k=0& k=1& k=2& k=3& k\ge4\\ \hline
 s=5&60&36&18&6&0\\
 s=4&32&24&16&8&0
\end{array}
\]
The finite set of excluded primes and a choice of $N$ can be specified
from a model of the Gauss--Manin connection and the Hodge line.
\end{theorem}
\begin{proof}
\emph{Linear spaces containing the failure set.}
By \cref{lem:r5pfaffian} we have $s\le5$. Rank less than four is
equivalent to $\deg m_v\le3$. Since $m_v$ divides $m$, over a
splitting field we can then extend $m_v$ to a monic cubic divisor
$g$ of $m$. For $k>0$ the $k$ compulsory factors from
\cref{prop:lineheight} have already been selected. Thus there are at
most $\binom{s-k}{3-k}$ candidate spaces $\ker g(Q_F)$, counting roots
with multiplicity in this upper bound.

Each such space has codimension at least $2(s-3)$. Indeed choose $x$
with cyclic polynomial $m$, using the largest invariant factor.
The alternating form $(a,b)\mapsto\langle g(Q_F)a,b\rangle$ has
radical $\ker g(Q_F)$. The vectors $Q_F^j x$ for $0\le j<s-3$
are independent modulo the radical by the degree of $m$, and are
totally isotropic for this form by self-adjointness of every polynomial
in $Q_F$. This gives the codimension bound even for repeated roots.

\emph{A uniform bound on jets.}
On the affine curve $C$ choose an algebraic generator $\omega$ of
the top Hodge line and a frame of the rank-ten de Rham bundle, both
over $\QQ$. This is possible since the coordinate ring is a localisation
of $\QQ[u]$. Write $\partial=\nabla_{d/du}$ for the connection operator.
At each complex point the vectors $\partial^j\omega$, $j\ge0$, span
the fibre. Otherwise a nonzero functional would kill the germ of the
horizontally transported line by Taylor expansion. Continuation would
make it vanish on the orbit of the line under Betti monodromy,
contradicting \cref{thm:r5pencil}. By quasi-compactness finitely many
initial derivatives through some order $N$ suffice everywhere.
Equivalently, the maximal minors of this list generate the unit ideal.
After inverting finitely many rational primes the frame, generator,
connection matrix and a unit-ideal identity for the minors are integral
on the corresponding model of $C$. Thus the same list spans modulo
each remaining prime at every good residue point.

The determinant for $j=0,\ldots,9$ is nonzero as a rational function.
In a complex horizontal frame it is the Wronskian of ten linearly
independent analytic functions. For instance, constant row operations
give distinct orders of vanishing of the functions at a point, and the
leading Wronskian coefficient is a nonzero Vandermonde in those orders.
The nonvanishing of the algebraic determinant defines the stated open
set, where the first ten vectors suffice.

\emph{Counting zeros.}
Exclude also the primes $\ell\le N+1$. Centre a disc at $u_0$ and
write $u=u_0+\ell t$, $t\in\Zl$. The horizontal identification in
\cref{thm:r5disc} gives the Taylor expansion
\[
                  \sum_{j\ge0}\frac{\ell^j}{j!}
                                 (\partial^j\omega)(u_0)t^j .
\]
All the vectors before multiplication by $\ell^j/j!$ are integral
in the chosen frame since the connection and ordinary differentiation
preserve the localised integral ring. These series converge on the
whole closed disc, as do the Taylor series for the frame itself.
One may therefore use a single horizontal identification throughout
the disc.

Take a nonzero linear functional over any finite extension containing
the splitting field, expressed in the de Rham frame at the centre,
and scale it to have integral coefficients of which at least one is a
unit. Some vector of order at most $N$ pairs to a unit. Hence at least
one coefficient of the resulting scalar series has valuation at most
$N$, with $v_\ell(\ell)=1$. For $j>N$ we have
\[
       j-v_\ell(j!)\ge j-\frac{j-1}{\ell-1}>N .
\]
Strassmann's theorem gives at most $N$ zeros. For a subspace of
codimension $r$ choose $r-1$ additional distinct points of the disc
whose lines lie outside that space. These exist by the scalar bound.
A nonzero functional annihilating the space and the additional
lines exists by dimension. Its zero bound leaves at most $N+1-r$
points in the subspace. Applying this to the preceding list of
kernels proves \eqref{eq:uniformlifts}.
\end{proof}

For fixed $N$ the bound is at most $10(N-3)$ in all cases. It counts
failures of a sufficient criterion. In particular the estimate alone
does not establish whether a specified centre lies in the failure set.

\section{The scalar equation and its apparent singularities}
\label{ss:periods6}
We now determine the open set in \cref{thm:uniformdisc}. Put
\[
 T=\prod_{s\in S}(u-7/s),\qquad D=u(2u^2+7)T,\qquad \partial=\nabla_{d/du}.
\]
The following sextic will occur in the numerator.
\begin{equation}\label{eq:sextic6}
\begin{split}
 A={}&1196730648u^6+268843008u^5+77005972u^4\\
 &+6589614080u^3-269520902u^2+3293326848u-51309826533 .
\end{split}
\end{equation}

\begin{theorem}[Exact cyclic locus]\label{thm:pf6}
Take the three-form $\omega$ in the proof of \cref{thm:r5pencil}.
In any horizontal volume frame on the rank-ten system the determinant
of $\omega,\partial\omega,\ldots,\partial^9\omega$ is a nonzero
constant times
\begin{equation}\label{eq:wronsk6}
                \frac{A}{u^{11}(2u^2+7)^5T^8}.
\end{equation}
The scalar equation for its periods has minimal order ten.
The six zeros in $C$ are simple and form one Galois orbit.
The first ten vectors span at every point of degree less than six.
The first eleven span everywhere on $C$.
\end{theorem}

\begin{proof}
\emph{Periods on an open set.}
Remove the branch and boundary from the smooth cover and denote the
result by $Y^\circ_u$. First work over a smaller nonempty open set
on which the pair is topologically locally trivial, by stratification.
The restriction of $\omega$ is nonzero in cohomology. Indeed resolve
the complement to a normal crossings divisor on a smooth
compactification. The pullback is a nonzero global logarithmic
three-form, which injects into open cohomology by degeneration of
the logarithmic Hodge spectral sequence \cite[Section~3]{DeligneLog6}.
The kernel of restriction on $W$ is a subsystem, hence zero by
\cref{thm:r5pencil}. Removing finitely many additional points from
the base does not decrease the monodromy image. Dually the projected
open cycles surject onto the ten-dimensional space of projective
cycles in the indicated factor. Use complex coefficients and
project to $\chi$ and the minus sign for $J$.

Write $h_{ic}=cz_i/(1-cz_i)$ for $c=a_i,b_i$ and set
$e_i=h_{ia_i}+h_{ib_i}$ and $d_i=h_{ia_i}-h_{ib_i}$.
The symbol $[f]$ means integration of $f\omega$ on a flat cycle.
One can differentiate at fixed torus coordinates. The projection of
a compact cycle avoids the moving branch for a sufficiently small
variation, and its lift deforms uniquely. Put $\theta_i=z_i\,d/dz_i$
before imposing the product constraint. The field $\theta_i-\theta_j$
has zero divergence for logarithmic volume. Integrating the exterior
derivative of the contraction of $f\omega$ with its lift gives
\[
             [(\theta_i-\theta_j)f+(e_i-e_j)f/2]=0 .
\]
The correction comes from the four inverse square roots.

\emph{A list of 32 integrals.}
Use at most one $h$ per row. When all four occur, put $m=\prod_i c_i$.
The product relation on the torus gives
\[
 \prod_i h_{ic_i}=\frac{m}{1-m}
               \sum_{I\subsetneq\{1,2,3,4\}}\prod_{i\in I}h_{ic_i}.
\]
Indeed $h_{ic_i}=c_i z_i(1+h_{ic_i})$. Now write each $h$ as
$(e_i\pm d_i)/2$. The integration identity moves an $e$ to any vacant
row by using the product on the other rows for $f$. Keep the $d$'s
in place and put the $e$'s in the earliest available positions.
Index the column $I$ of periods by words in $0,1,2$ for
vacant, $e,d$, respectively, in lexicographic order starting at zero.
There is at least one vacancy and no $1$ after a $0$. This gives
$\sum_{j=0}^3\binom4j(4-j)=32$ entries. No independence is assumed.

\emph{Connection.}
The equation $u I'=M I$ follows from the next rules. Expand in
the $h$'s. If row four is absent multiply by $d_4/2$. If the factor
there is $h_{4c}$, let $j$ be the first vacant row and replace that
factor by
\[
 \epsilon_c\left(\frac12 h_{4c} e_j-
       \frac{b_4h_{4a_4}-a_4h_{4b_4}}{a_4-b_4}\right),
 \qquad \epsilon_{a_4}=1,\quad\epsilon_{b_4}=-1 .
\]
Indeed for $c=a_4$ the logarithmic parameter derivative of the
integrand is its row-four logarithmic derivative minus the term
$h_{4a_4}h_{4b_4}$ times the factors in the other rows and $\omega$.
For $c=b_4$ reverse the sign. Move the row derivative onto the
vacant row by the integration identity and use partial fractions.
Apply the list reduction again. Each entry of $M$ is bounded at
zero and infinity and has at most simple poles at the roots of
$(2u^2+7)T$, by the two reduction rules. Consequently
$B=DM/u$ is polynomial of degree at most ten.

\emph{Nineteen relations.}
Take the differences between each list element and its transform
by $e_i\mapsto-2-e_i$, $d_i\mapsto d_i$, reducing as before.
Their periods vanish since both the cycle and the form change sign
under $J$. Append the following relations, left minus right, multiplied
by $u$. For $i\ne j$ choose one $c_k$ on each of the other two rows:
\[
 \left[\left(\frac{h_{ia_i}}{a_i}+\frac{h_{ib_i}}{b_i}\right)
                 \prod_{k\ne i,j}h_{kc_k}\right]
 =\left[\bigl(a_j(1+h_{ja_j})+b_j(1+h_{jb_j})\bigr)
                 \prod_{k\ne i,j}c_k(1+h_{kc_k})\right].
\]
Use $f=z_i\prod_{k\ne i,j}h_{kc_k}$ in the integration identity,
then replace $z_i$ on the right by $1/\prod_{k\ne i}z_k$.
These last 48 rows are polynomial of degree at most two after
multiplication by $u$. Order by $(i,j)$ and then by the choices
in increasing row order, $a$ before $b$. From the combined list
take the rows with zero-based indices
\[
     8,9,10,11,14,16,17,19,24,25,27,30,32,33,34,35,36,37,40 .
\]
Denote their matrix by $R$. Thus $RI=0$.

\emph{Removing three constant periods.}
In the table row $i$ gives the coefficient of $I_i$ in the three
rows of a matrix $L$. Unlisted entries are zero. Write $h=2u^2+7$
and $b=2u^2-7$.
\[
\begin{array}{c|rrr}
 i&L_1&L_2&L_3\\\hline
 1&0&h/2&0\\
 2&(b-6u)/20&b/16&3b/16+16u/9\\
 3&h/20&h/16&3h/16\\
 4&(2b+21u)/4&105u/16&275u/144\\
 5&h/2&0&0\\
 6&0&0&-20u/9\\
 12&-33u/5&(2b-21u)/4&-55u/36\\
 20&11u/5&7u/4&(2b+21u)/4\\
 21&0&0&h/2\\
 22&u/10&0&0\\
 28&-7u/4&-35u/16&-105u/16
\end{array}
\]
For each row $\lambda$ of $L$ the polynomial row
$H_\lambda=u(D\lambda'+\lambda B)-D\lambda$
belongs to the span of $R$ over $\QQ(u)$. The sum of the row degrees
of $R$ is $11$ and $H_\lambda$ has degree at most $13$. At the integers
$1$ through $25$ the rank of the stacked matrix of $R$ and the three
$H_\lambda$ is at most $19$. Evaluate $B$ by interpolation at
$1,\ldots,13$ omitting $7,9$ before this check, so that only
polynomials are evaluated even at singular points. Each minor of
order twenty using $R$ and one additional row vanishes identically
by its degree bound $24$. The rank of $R$ is $19$ by the determinant
below. This proves that $\lambda I/u$ is constant. For the search
one can solve for a quadratic row with this property by imposing
the span condition at the same eleven regular points.

Take differences between continuations of projected open cycles
around loops and the original cycles. The three constants cancel
since the rows are single valued. The differences still surject
in span onto the projective factor. Indeed their images span
$\sum_g(g-1)W^\vee$ for the monodromy elements $g$, which is all
of $W^\vee$ by irreducibility and nontriviality. Hence we may use
$LI=0$ on enough cycles to generate all projective periods.
This avoids imposing a vanishing condition on arbitrary open cycles.

\emph{Elimination.}
Starting with $w_0=(1,0,\ldots,0)$, compute
\[
 w_{j+1}=Dw_j'-jD'w_j+w_jB,\qquad
 U=\begin{pmatrix}R\\L\\w_0\\\vdots\\w_9\end{pmatrix}.
\]
Then $w_jI=D^j(d/du)^j[1]$, where $[1]$ is the period of
$\omega$. The determinant of $U(1)$ is $98$ modulo $101$. Let
$F=\det U$ and $F_j$ be the determinant replacing row $w_j$ by
$w_{10}$. Cramer's rule yields
\[
       \partial^{10}\omega=\sum_{j=0}^9 c_j\partial^j\omega,
              \qquad c_j=\frac{F_j}{F D^{10-j}} .
\]
The relation on periods gives the equality of classes by the
surjectivity just proved. The order cannot be smaller, since
continuation of the nonzero line spans the irreducible system.
Thus ten independent projective cycles give independent analytic
period functions and their Wronskian is not identically zero.

With $A$ as in \eqref{eq:sextic6} one obtains
\[
 \begin{split}
 F &\ \doteq\ u^{31} A\, T^{39}(2u^2+7)^{45},\\
 \frac{F_9}{DF}&=\frac{A'}A-\frac{11}u
                 -5\,\frac{4u}{2u^2+7}-8\,\frac{T'}T ,
 \end{split}
\]
where $\doteq$ denotes equality up to a nonzero rational constant.
The calculations in \file{code/jets} use rational coefficients.
The script \file{exact.py} eliminates with exact divisions and checks
the resulting polynomial vector identity against all 32 columns.
For an alternative verification the row bounds $10j$
for $w_j$ give determinant degrees at most
$11+6+10(1+\cdots+10)=567$. Evaluate at $0,\ldots,567$, replace
rows directly at any singular matrix, and interpolate by forward
differences as in \file{operator10.py}. Both calculations give the
same ten reduced fractions with monic denominators. Their coefficients
in increasing order are in \file{operator.json}.

Differentiating the determinant in a horizontal frame gives its
logarithmic derivative $c_9$. This proves \eqref{eq:wronsk6},
including the order at apparent singularities by analytic continuation.
The reduction of $A$ modulo $11$ is irreducible of degree six
(check the gcd with $X^{11^j}-X$ for $j=1,2,3$). Thus its zeros
are simple and lie in $C$. At such a zero the derivative of the
determinant is nonzero. Only differentiation of the last column
contributes, proving the claim with eleven vectors.
\end{proof}

\begin{corollary}\label{cor:disc6}
In \cref{thm:uniformdisc} one may take $N=10$ on the whole curve
and $N=9$ off $A=0$, after excluding finitely many primes. In
particular $N=9$ applies on the disc centred at $1$ for all sufficiently
large primes. The global upper bound on failures per good disc for
$s\ge4$ is $70$, and it is $60$ on this central disc.
\end{corollary}
\begin{proof}
The determinants with the first ten columns and with the last one
replaced by $\partial^{10}\omega$ have no common zero on $C$.
Spread the resulting unit-ideal identity and the first determinant
on the smaller open set as in \cref{thm:uniformdisc}. At the centre
$A(1)=-40153826879$. Substitute into \eqref{eq:uniformlifts}.
\end{proof}

\subsection{The primitive exterior square at the centre}
The scalar equation also tests the exterior square without constructing a second connection matrix.
\begin{proposition}\label{prop:cyclic44}
In the primitive exterior square of the rank-ten connection, let
$\eta=\omega\wedge\partial\omega$. Then
$\eta,\partial\eta,\ldots,\partial^{43}\eta$ are a basis at $u=1$.
The same holds on a nonempty open neighbourhood and after reduction
there outside a finite set of primes.
\end{proposition}
\begin{proof}
By Griffiths transversality the two factors are in $\mathrm{Fil}^3$
and $\mathrm{Fil}^2$. They pair to zero, so $\eta$ and all its
derivatives lie in the kernel of contraction. This kernel has
dimension $45-1=44$. Put $v_j=(\partial^j\omega)(1)$ in coordinates
in the basis $v_0,\ldots,v_9$ of \cref{thm:pf6}. Differentiate the
scalar relation to compute
\[
       v_{10+n}=\sum_{j=0}^9\sum_{k=0}^n
                     \binom nk c_j^{(k)}(1)v_{j+n-k},
                     \qquad 0\le n\le34 .
\]
All denominators here are units at $101$. Form the rows
$\sum_{k=0}^n\binom nk v_k\wedge v_{n+1-k}$ for $0\le n\le43$.
In lexicographic order of the pairs, omission of $(0,3)$ gives
determinant $24$ modulo $101$. For comparison, in the scaled basis
$D(1)^j v_j$ the same determinant is $1$, since
$D(1)=28000$ and $28000^{402}\equiv24\bmod101$.
The exponent is $9\sum_{j=0}^9j-3$. The two computations
\file{check_ode.py} and \file{primitive.py} use respectively the
scalar recurrence and the original connection on the list of periods.
This proves independence over $\QQ$. Localisation and spreading out
give the remaining assertions.
\end{proof}

The two cyclicity results concern differentiation in a family.
For a fixed coefficient prime the operator $Q_F$ on the central
crystalline fibre is different. The computation does not give the
degree of $m_v$ for that operator, nor a comparison of a splitting
projector at that point with a horizontal projector on the curve.

\section{Differential equations for the moving coefficient matrices}
\label{ss:cartier6}
The scalar equation gives a test on coefficient extraction with
a moving parameter.
The variable of the differential equation is independent of the
torus variables and of the variable in the determinant.

\begin{proposition}[Transfer to shifted coefficients]\label{prop:cartier6}
Let $f_i\ne0$ be Laurent polynomials in $x_1,\ldots,x_n$ with
coefficients in $\QQ(u)$. Fix rational numbers $\theta_i$ and
$\beta\in\QQ^n$. Use logarithmic differentiation to interpret
$\Phi=x^\beta\prod_i f_i^{-\theta_i}$. Put
$\delta_j=x_j\,d/dx_j$. Suppose $a$ is a Laurent polynomial over
$\QQ(u)$ and a differential operator $\mathcal D\in\QQ(u)[d/du]$
satisfies
\begin{equation}\label{eq:exact6}
    \Phi^{-1}\mathcal D(a\Phi)=
         \sum_{j=1}^n\Phi^{-1}\delta_j(g_j\Phi),\qquad
    g_j\in\QQ(u)[x^{\pm1},1/\textstyle\prod_i f_i].
\end{equation}
There are an integer $M$ and a finite set of primes such that
for every other $p$, every $s\ge1$ and every integral choice
\[
      m_i\ge M,\qquad m_i\equiv-\theta_i,\qquad
      v\equiv\beta,\qquad t\equiv0\pmod{p^s}
\]
(the three congruences are modulo $p^s$), one has
\begin{equation}\label{eq:transfer6}
  \mathcal D\,[x^t]\left(x^v a\prod_i f_i^{m_i}\right)
                       \equiv0\pmod{p^s}.
\end{equation}
The congruence uses the Gauss valuation on $\QQ(u)$. The same
conclusion holds after specialisation at a unit denominator for
the resulting congruence.
\end{proposition}
\begin{proof}
Let $\Psi=x^v\prod_i f_i^{m_i}$. Each logarithmic derivative of
$\Phi$ in \eqref{eq:exact6} is linear in the exponents. Iterating
the product rule, the conjugated operators on the two sides
depend polynomially on those exponents, with coefficients in
the displayed localisation. This uses ordinary derivatives and
introduces no factorial denominators. On replacing $\Phi$ by $\Psi$
the difference therefore lies in $p^s$ times that localisation
over the Gauss valuation ring, excluding only primes occurring in
the fixed data. More explicitly, expand the two conjugated expressions
as polynomials in the exponents, subtract their specialisations at
$(\beta,-\theta)$, and factor each difference of powers. Choose
$M$ clearing all powers of the $f_i$ in these fixed coefficients
and in the $g_j$. Multiplying by $\Psi$ then gives an identity
modulo $p^s$ in Laurent polynomials. On the right the coefficient
of $x^t$ is a sum of $t_j[x^t](g_j\Psi)$, hence vanishes. The left
coefficient commutes with $\mathcal D$. This proves the claim.
\end{proof}

For rational character shifts $\theta_{i,c}$ and $\beta_c$ with
$p\theta_{i,c+1}\equiv\theta_{i,c}$ and $p\beta_{c+1}\equiv\beta_c$
modulo integral entries, take
$m_i=p^s\theta_{i,c+s}-\theta_{i,c}$ and extract the entry from
$\beta_c+b$ to $\beta_{c+s}+b'$ by taking
$v=\beta_c-p^s\beta_{c+s}$, $t=p^sb'$ and $a=x^b$.
Here $b,b'$ are integral and the input exponents $-\theta_i,\beta$
are $-\theta_{i,c},\beta_c$. One needs a certificate
\eqref{eq:exact6} for the chosen input column. If a finite collection
of columns has one common operator the conclusion holds simultaneously
for the entire collection, with no dependence on the output row.
These are direct coefficient matrices before taking cyclic determinants
or applying the corrections for high poles.

\begin{corollary}[The reciprocal pencil]\label{cor:hasse6}
In the period equation of \cref{thm:pf6} clear all denominators
and remove the common polynomial and integer content to obtain
$\mathcal D$ over $\ZZ[u]$. For all sufficiently large primes $p$
and every $s\ge1$ one has, coefficient by coefficient,
\[
 \mathcal D H_{p,s}(u)\equiv0\pmod{p^s},
 \quad
 H_{p,s}(u)=\operatorname{CT}_{z_1,z_2,z_3}
        \prod_{i=1}^4 f_i(z_i)^{(p^s-1)/2},
 \quad z_4=(z_1z_2z_3)^{-1}.
\]
\end{corollary}
\begin{proof}
Restrict the equality of de Rham classes in \cref{thm:pf6} to
the affine unramified open cover over $\QQ(u)$. There the lift
of $d/du$ fixing the $z_i$ computes the connection. The resulting
form is exact in the complex of global algebraic forms, by affineness.
Average a primitive with the character $\chi$. On this finite
\'etale cover the $\chi$-functions are precisely base functions
times $1/\prod y_i$, as is seen from the squarefree basis in the
$y_i$ and the invertibility of all $f_i$. The same description
holds for coefficients of forms in the logarithmic frame.
Writing the primitive in the basis obtained by contracting the
volume form with the three $\delta_j$ gives exactly
\eqref{eq:exact6} with $\theta_i=1/2$, $\beta=0$, $a=1$.
Apply \cref{prop:cartier6} with $v=t=0$ and $m_i=(p^s-1)/2$.
Here the output is Laurent in $u$, so its Gauss bound holds
coefficient by coefficient.
\end{proof}

For a separate finite check, write $f_i(z)^m=\sum_k a_{ik}z^k$.
Then $H_{p,s}=\sum_{k=0}^{2m}\prod_i a_{ik}$. In row four use the
two binomial expansions with exponents $i,j$ so that $k=i+j$ and
the exponent of $u$ is $i-j$. In \file{hasse.py} we multiply by
$u^{p^s}$ to work with polynomials. This commutes with differentiation
modulo $p^s$. All 164 primes from $11$ to $997$ pass the full
polynomial test for $s=1$, with $H_{p,1}(1)\equiv-[X^9]P_p(X)$
modulo $p$. All 18 pairs with $p\ge11$, $s\ge2$, $p^s\le5000$
pass as well. At $13$ the values at the centre are $12,157,1065$
modulo $13,169,2197$, respectively. The checks do not give an
effective exceptional set in the general transfer statement.
Nor do these scalar values compute the action on a putative
arithmetic summand.

\subsection{From a period equation to a two-level supercongruence}
\label{ss:R7pf}
We apply the scalar equation before comparing levels. Write $\sigma$
for substitution $u\mapsto u^p$ on the Gauss valuation ring of
$\QQ_p(u)$, fixing $\QQ_p$. It induces Frobenius on the residue
field. Write $[B]$ for the torus constant term. The indecomposable
products below come from Mellit--Vlasenko \cite{R7MV} and the
tuple variant of Varchenko--Zudilin \cite{R7VZ}. An extra boundary in
the first factor matters for the geometric application.

\begin{lemma}[A distinguished first factor]\label{lem:R7digit}
Let $\Delta$ be a full dimensional lattice polytope with zero in its
interior and every nonzero lattice point a vertex. Let $F$ have
support in $(p-1)\Delta$ and $E$ in $p\Delta$, with zero coefficient
at every $pv$ for a vertex $v$. Both are Laurent polynomials over
the Gauss valuation ring. Set
\[
 H_s=\left[\prod_{i=0}^{s-1}F^{p^i}\right],\qquad
 A_s(E)=\left[E\prod_{i=1}^{s-1}F^{p^i}\right]\quad(s\ge1),
 \qquad H_0=1.
\]
For every $s\ge1$,
$A_{s+1}(E)H_{s-1}^\sigma-A_s(E)H_s^\sigma\equiv0\bmod p^s$.
\end{lemma}
\begin{proof}
A prefix of length $r$ has support in $p^r\Delta$ and misses all
its vertices. Indeed the first contribution is in $p\Delta$ and
the remaining ones in $(p^r-p)\Delta$. Equality at a vertex would
require the missing first vertex, by a supporting functional with
a unique maximum. Thus the only possible exponent divisible by $p^r$
is zero. This applies also with $E=F$.

For a digit $B$ set $R_0(B)=B$ and
$R_j(B)=B^{p^j}-(B^\sigma(x^p))^{p^{j-1}}$ for $j\ge1$.
The first difference is divisible by $p$, and each further powering
raises the precision by at least one by the binomial theorem.
Thus $R_j(B)$ is divisible by $p^j$. Telescoping gives
\[
 B^{p^i}=\sum_{j=0}^i R_j(B^{\sigma^{i-j}})(x^{p^{i-j}}).
\]
Each summand has support in $p^i$ times the Newton polytope of $B$.
A choice $j_i$ covers the cuts between consecutive positions in
$[i-j_i,i]$. At the first uncovered cut after $r$ positions, all
later exponents are divisible by $p^r$. Thus the constant term
splits into two constant terms. The suffix has the same expansion
with $\sigma^r$ applied and variables replaced by $x^{p^r}$.
If there is no uncovered cut take the full length. The first block
covers $r-1$ cuts, hence $\sum j_i\ge r-1$ there. Grouping gives
\[
 A_n(E)=\sum_{r=1}^n b_r(E) H_{n-r}^{\sigma^r},\qquad
 b_r(E)\equiv0\pmod{p^{r-1}},
\]
with coefficients independent of $n$. Taking $E=F$ gives $H_n$.

To handle nonunits replace the repeated digit by $F+Y$ with
$\sigma(Y)=Y^p$ in the Gauss ring with the extra indeterminate.
Now each $H_n$ is a unit by its leading coefficient in $Y$. Write
$U_n=H_n/H_{n-1}^\sigma$. In $A_n(E)/H_{n-1}^\sigma$ the summand is
\[
 b_r(E)\left(\prod_{j=1}^{r-1} U_{n-j}^{\sigma^j}\right)^{-1}.
\]
With first digit also $F+Y$, induction gives
$U_{s+1}-U_s\equiv0\bmod p^s$. Indeed the new last term has
valuation at least $s$, the first term is unchanged, and for
$2\le r\le s$ the product changes by a multiple of $p^{s-r+1}$,
to which the prefactor adds $r-1$ in valuation. This includes
the initial step $s=1$. Now compare with the original first digit
$E$ fixed in both lengths. Clear the two denominators. The result
is polynomial in $Y$, hence each coefficient satisfies the bound.
Setting $Y=0$ proves the assertion.
\end{proof}

More generally suppose $T_s=p^{bs} A_s(\sum_{k=0}^m p^{ks}E_k)$
where $b\ge1$ and the $E_k$ are independent of $s$ and obey the
first-factor condition. Then
\begin{equation}\label{eq:R7gain}
 T_{s+1}H_{s-1}^\sigma-p^b T_s H_s^\sigma
                      \equiv0\pmod{p^{b(s+1)+s}}.
\end{equation}
Indeed after division by $p^{b(s+1)}$ all $k>0$ terms disappear
modulo $p^s$, and the lemma handles $k=0$. The extra precision
uses both the order of vanishing in the exponent and the support.

\subsection{A boundary criterion for cyclic covers}\label{ss:R7geom}
The first-factor condition follows from geometry in any number
of rows at least three. The orders of the covers may differ.
Use the rational function field $F_0=\QQ(u)$ with $d\ge3$, $n=d-1$
and $z_1\cdots z_d=1$. In this subsection $m_i$ denotes the order
of the $i$-th cover.
Let $f_i(z_i)$ have degree $m_i\ge2$, nonzero constant term and
simple roots. Let $y_i^{m_i}=f_i(z_i)$, $\Phi=1/\prod_i y_i$ and
$\Omega=\bigwedge_{j=1}^n d\log z_j$. Use the finite \'etale
cover of the torus with all $f_i=0$ removed. Differentiate at
fixed $z$. Let
\[
 \mathcal D\in F_0[d/du],\qquad
 \mathcal D(\Phi)\Omega=0\quad\text{in open de Rham cohomology}.
\]
For example this holds after restriction of a Picard--Fuchs
relation for the class on a smooth proper model, provided the
restricted form and connection are the indicated ones.

\begin{theorem}[Cyclic rows]\label{thm:R7geom}
For every sufficiently large prime $p\equiv1\bmod\operatorname{lcm}_i m_i$
put $H_0=1$ and
\[
 H_s=\left[\prod_i f_i^{(p^s-1)/m_i}\right],\qquad T_s=\mathcal DH_s .
\]
For all $s\ge1$, one has $T_s\equiv0\bmod p^s$ and
\begin{equation}\label{eq:R7super}
 T_{s+1}(u)H_{s-1}(u^p)
       \equiv p\,T_s(u)H_s(u^p)\pmod {p^{2s+1}} .
\end{equation}
No unit condition on $H_1$ is required. The finite exceptional
set is independent of $s$. The congruences hold for the Gauss
valuation, hence coefficientwise for Laurent polynomial outputs.
\end{theorem}
\begin{proof}
\emph{A logarithmic primitive.}
The character lattice of the torus is
$M=\ZZ^d/\ZZ(1,\ldots,1)$ and its dual is the sum-zero lattice.
Let $\Delta$ be the projection of $[0,1]^d$. A lattice vector is
represented uniquely with minimum coordinate zero. It lies in
$\Delta$ exactly when its maximum is at most one. Each nonconstant
binary vector is exposed by a sum-zero functional strictly positive
on its ones and negative on its zeros. The origin is interior.
The normal fan is the restriction of the orthant fan to the
sum-zero space. Its rays are $e_i-e_j$ for $i\ne j$, as follows
by decomposing a vector into flows from positive to negative
coordinates.

Take a smooth subdivision without new rays. Indeed each maximal
cone, on slicing where the sum of positive coordinates is one,
has section a product of two simplices. Triangulate all these
products by monotone paths, using the inherited order of indices.
This restricts to the same triangulation on every common face.
The edges $(i,j)$ of a path form a spanning tree of the bipartite
graph on the indices, so the rays form a lattice basis by successive
leaf deletion. Write $X$ for the resulting smooth toric variety.
The unsubdivided variety $X_0$ is the closure of the product-one
torus in $(\PP^1)^d$. Indeed its local equation at a boundary
point equates products of vanishing and reciprocal coordinates up
to a unit. It is normal by the hypersurface criterion, since
singularity requires at least two zero and two infinite coordinates.
The fan of the normalised closure is the restricted fan, also seen
by taking the duals of the coordinate monoids in the torus charts.

Remove from $X_0$ the coordinate root divisors. The result is
affine, being closed in a product of affine curves. Pull back
the product of the cyclic covers of the coordinate lines there,
including the unramified points at zero and infinity. This is finite
\'etale, since at infinity one uses $y_i/z_i$. Denote by $V$ its
pullback to the corresponding open of $X$, and by $B$ the toric
boundary upstairs. Then $H^j(V,\mathcal O_V)=0$ for $j>0$.
Indeed $X\to X_0$ has vanishing higher direct images of the
structure sheaf by rationality of toric singularities
\cite[Theorem~11.4.2]{R7CLS}. Restriction and flat base change give
the assertion over the affine cover. The logarithmic differentials
on $V$ are free with the torus frame, by \'etaleness and the
smooth fan charts. Thus their complex computes its
hypercohomology by global sections.

The form $\mathcal D(\Phi)\Omega$ is logarithmic there, with zero
residue on every boundary divisor. Along $e_i-e_j$ the factor
$1/y_j$ vanishes to order one, and logarithmic parameter derivatives
of all $f_k$ are regular there. The other torus coordinates have
order zero except the vanishing coordinate $z_i$. By logarithmic
comparison \cite[Section~3]{DeligneLog6}, the complex with log
poles computes the cohomology of $V\setminus B$. Equivalently one
can remove the higher pole orders successively in local normal
crossing coordinates, where differentiation in the normal
logarithmic direction acts on each negative graded piece by a
nonzero integer. More explicitly, filter log forms by additional
pole orders in each component $x_i=0$. Upon increasing one order
from $a_i-1$ to $a_i>0$, the normal part of the quotient
differential is $-a_i\,d\log x_i\wedge$ after removing the polar
monomial. Contraction by the dual log vector times $-1/a_i$ is
a homotopy since the tangential part anticommutes with it. The
union computes the complement locally by localisation. Hence the assumed equality gives a global
logarithmic $(n-1)$-form $\eta$ with
$d\eta=\mathcal D(\Phi)\Omega$. Project to the inverse character in
each row. These projections can be taken after adjoining roots of
unity and descended by averaging over the ground field extension.
On the torus write
\[
 \eta=\Phi\sum_{j=1}^n g_j\,\iota_{\delta_j}\Omega,\qquad
 \delta_j=z_j\,d/dz_j,\qquad
 g_j\in F_0[M,1/\textstyle\prod_i f_i].
\]
Here $\delta_j$ differentiates on the product-one torus, also
varying $z_d$. The assertion on the coefficients follows from the
character decomposition of the \'etale algebra.

\emph{The missing vertices.}
At every point over a toric fixed point all the log-frame
coefficients $\Phi g_j$ vanish. To see this, take the residue
of $\eta$ along a ray $e_i-e_j$. It is closed since $d\eta$
has zero residue. Over the open orbit, the remaining $d-2$
coordinates are independent. Indeed they
give a basis of the character lattice of the orbit, since a character orthogonal to
the ray has equal $i,j$ entries and these can be set to zero.
Thus, over an algebraic closure and apart from finite choices in
the two fixed rows, this orbit upstairs is a product of $d-2$
punctured curves. Each is connected since the defining polynomial
has a simple root, giving Eisenstein irreducibility there.
In the character nontrivial in every free row the cohomology in
degree $d-3$ is zero by K\"unneth, because $H^0$ in each row is
trivial as a representation. Hence the residue is exact on that
open orbit, or zero when $d=3$.

At a fixed point use the $n$ local boundary coordinates from a
maximal smooth cone. Each coefficient of an $(n-1)$-fold logarithmic
wedge at the point is, up to sign, an iterated residue. Start with
any one of its $n-1$ divisors. The remaining residue of the exact
form is zero. Explicitly the open orbit upstairs is affine, so a
primitive there is algebraic with finite poles along the remaining
boundary. In its Laurent expansion the constant coefficient of a
logarithmic derivative is zero. This proves the claim in the local
frame and hence in the original frame by unimodularity.

\emph{Variation of the exponent.}
Formally put $\Psi_t=\prod_i f_i^{(t-1)/m_i}$ and expand
\[
 \Psi_t^{-1}\mathcal D(\Psi_t)-
 \sum_j\Psi_t^{-1}\delta_j(g_j\Psi_t)
                         =\sum_{k\ge1} t^k C_k .
\]
Only finitely many terms occur by the product rule. The constant
coefficient vanishes by the primitive identity. In each positive
degree $\Phi C_k$ is regular at the toric boundary away from the
root divisors and vanishes at all fixed points. Indeed the first
term after conjugation is polynomial in parameter logarithmic
derivatives and their derivatives, regular in the indicated charts.
Its product with $\Phi$ vanishes there at fixed points. In the
second term only the first power of $t$ occurs in positive degree,
multiplying $g_j$ by a sum of torus logarithmic derivatives of the
$f_i$. These are regular at the boundary after factoring out the
coordinate monomials. Use the vanishing just proved.

For all sufficiently large allowed $p$ the functions
$F=\Psi_p$, $E_{k-1}=\Psi_p C_k$ and $\Psi_p g_j$ are Laurent
polynomials with Gauss-integral coefficients. Indeed there are only
finitely many fixed powers of the $f_i$ to clear and finitely many
coefficient denominators. The support of $F$ lies in $(p-1)\Delta$.
Since $E_{k-1}=(\prod_i y_i^p)\Phi C_k$, its orders along all the
rays are at least $-p$. On a Laurent polynomial the ray order is
the minimum of the character pairings, as distinct lowest terms
remain distinct characters after a monomial is removed. These
inequalities bound all pairwise coordinate differences by $p$,
giving support in $p\Delta$. At a vertex $pv$ take a fixed chart
in its normal cone, with the convention of minima. The product
$\prod_i y_i^p$ divided by $z^{pv}$ is a unit there, because the
ones in $v$ are precisely the infinite rows. Only the coefficient
at $pv$ can survive after dividing $E_{k-1}$ by $z^{pv}$ and
evaluating at that point. It vanishes by the previous paragraph.

Finally multiply the formal identity at $t=p^s$ by $\Psi_{p^s}$
and take constant terms. The derivatives on the right of the
primitive identity have zero constant term since the products are
Laurent polynomials. This yields
$T_s=p^s A_s(\sum_{k\ge1}p^{(k-1)s}E_{k-1})$ with digit $F$.
Apply \eqref{eq:R7gain} with $b=1$.
\end{proof}

The same proof allows several parameters and a finite list of
operators, including mixed partial derivatives. Substitute $p$-th
powers in all parameters for $\sigma$. The proof uses regularity
of the parameter derivatives after removal of fixed boundary
monomials, which is unchanged. At a specialisation the second
factor must use the specified Frobenius substitution. One cannot
replace it by an arbitrary lift of the same residue class.

Specialisation of a rational Gauss congruence requires unit
denominators after normalisation. For integral Laurent polynomials
a unit parameter suffices. Two examples illustrate why the
products in \eqref{eq:R7super} have been retained.

\begin{example}\label{ex:R7nonunit}
Take three quadratic rows
$u^2(1+z_1-z_1^2),1+z_2-z_2^2,1+2z_3^2$
and $\mathcal D=u\,d/du+1$. Here $\mathcal D\Phi=0$ and
$T_s=p^sH_s$. The primitive is zero and the first digit is $F$
itself, so the proof applies at $3$. Diagonal multiplication gives
$H_1=3u^2$ and $H_2=777u^8$. Indeed the even coefficients of the
fourth powers of the unscaled first and last rows are
$(1,2,-5,2,1)$ and $(1,8,24,32,16)$, respectively. The difference
in \eqref{eq:R7super} is $27\cdot256u^8$ at $s=1$. Dividing by
$H_1^\sigma H_0^\sigma$ lowers its valuation to two.
With rows $u^2(1-z_1^2),1+z_2^2,1+z_3^2$ and the same operator,
$H_1=u^{p-1}\sum_{k=0}^m(-1)^k\binom mk^3$ with $m=(p-1)/2$.
It vanishes identically for $p\equiv3\bmod4$ by $k\mapsto m-k$.
\end{example}

\subsection{Exact precision in the reciprocal pencil}\label{ss:R7exactpf}
Write $H_s=H_{p,s}$ as in \cref{cor:hasse6}, with $H_0=1$.
The primitive integral operator there is used without any
$p$-dependent rescaling. The open relation needed in
\cref{thm:R7geom} was proved in \cref{cor:hasse6}. Its four
degrees are two. Thus \eqref{eq:R7super} holds coefficient by
coefficient for all sufficiently large primes.

\begin{theorem}\label{thm:R7exactpf}
For every sufficiently large prime $p$ and every $s\ge1$,
the Gauss valuations satisfy
\[
             v_p(H_s)=0,\qquad v_p(\mathcal D H_s)=s.
\]
In particular the gain in \eqref{eq:R7super} comes from comparing
levels. Each of its two terms separately has valuation $s+1$.
\end{theorem}
\begin{proof}
Write $\theta=u\,d/du$ and $\mathcal D=\sum_{i=0}^{32}u^i P_i(\theta)$.
If $a_j(u)$ multiplies $(d/du)^j$, then
$P_i(X)=\sum_{j=0}^{10}([u^{i+j}]a_j)\prod_{h=0}^{j-1}(X-h)$.
The following identities are verified by integer substitution
in the primitive operator from \cref{thm:pf6}, with an independent
test in \file{verify.py} in \file{r7pf}:
\begin{align*}
 P_{32}(X)&=794093014941696 (X+1)^2\prod_{j=0}^7(2X+2j+1),\\
 P_{32-i}(-1/2-t)&=0\qquad (i,t\ge0,\ i+t\le3).
\end{align*}
In the second line there are only ten evaluations. For
$m=(p-1)/2$ the numbers $P_{32-i}(m-t)$ in this triangle are
therefore divisible by $p$, and $P_{32}(m-t)$ for $0\le t\le3$
has valuation precisely one for sufficiently large $p$.

We show that among the first four coefficients from the top of
$H_1$ one is a unit. For a fixed one of the three constant rows
write $f=1-Sz+Pz^2$, $A_k=[z^k]f^m$ and $b_t=A_{m-t}$.
The identity $f(f^m)'=mf'f^m$ gives
\[
      (m+t+1)P b_{t+1}=tS b_t+(m-t+1)b_{t-1}.
\]
Adjacent terms cannot vanish together modulo $p$ in the range
considered, since continuation toward $b_m=1$ uses unit divisors.
Among $b_0,b_1,b_2,b_3$ at most one vanishes. Indeed a gap of two
between zeros would force $S=0$ modulo $p$. If $b_0=0$ then
$b_1$ is a unit, and the numerator for $b_3$ is
$(2S^2/((m+2)P)+m-1)b_1$. Modulo $p$ the parenthesis is
$(8S^2-9P)/(6P)$. Both $S$ and $8S^2-9P$ are nonzero rationals
for each of $(a,b)=(1,2),(1,-9),(1,7/9)$.

Put $B_k=\prod_{i=1}^3[z^k]f_i^m$. Choose the least $t$ in
$0,\ldots,3$ with $B_{m-t}$ a unit, which exists by the preceding
count. Reciprocity gives $B_{m+j}=(-14)^jB_{m-j}$.
The coefficient of $u^{m-h}$ in $H_1$ is
\[
 \sum_{j=0}^h
  \binom m{m-h+j}\binom mj
  (-1/7)^{m-h+j}2^{-j}B_{m-h+2j}.
\]
It vanishes modulo $p$ for $h<t$. At $h=t>0$ only the two end
terms survive, each equal to
$\binom mt(-1/7)^{m-t}B_{m-t}$ by reciprocity. For $t=0$
there is just one term. Hence the first unit is at $m-t$.
In $[u^{m+32-t}]\mathcal D H_1$ all terms from higher coefficients
are divisible by $p^2$ by the triangular identities. The term at
$m-t$ has valuation one.

Finally $H_s\equiv H_1 H_{s-1}^\sigma\bmod p$ by the prefix
argument of \cref{lem:R7digit} and Frobenius, so all are Gauss
units. Divide \eqref{eq:R7super} by $p^{s+1}$ and reduce modulo
$p$. The nonvanishing of $p^{-s}\mathcal D H_s$ propagates from
level one to every level in the residue field.
\end{proof}

The argument concerns a moving parameter. Specialisation can erase
a leading coefficient. For a separate finite verification we used
the following ranges.
\begin{computation}\label{comp:R7gpu}
For $11\le p\le3000$ and $s=1$, and for $p\ge11$, $s\ge2$,
$p^s\le32000$, the valuation of $\mathcal D H_s$ is exactly $s$
in all $426,36,7,2$ cases at the successive levels. All $45$
consecutive comparisons in range satisfy \eqref{eq:R7super}
as Laurent polynomials. The first comparison has valuation
precisely three for $p=11,13,17,19$.
\end{computation}
The device calculation uses convolution in the first three rows
and diagonal summation in the last, followed by falling factorials
at signed exponents, all modulo $p^{2s}$. The independent host
calculation powers the quadratics directly, adds each last-row
contribution to an interval, and applies $\theta-(p^s-1)/2$
to the polynomial shifted to start at zero. This latter correction
is essential beyond the first precision. In the comparison with
$s+1$ the shift agrees on both sides because
$m_{s+1}+p m_{s-1}=(p+1)m_s$, where $m_s=(p^s-1)/2$.
The full comparison recomputes the lower levels at the higher
precision. The finite data do not locate every possible bad prime
in the logarithmic primitive.

\subsection{Differential precision under specialisation}
The finite calculations below check the indexing and the loss
of precision on specialisation. They are separate from the proofs.

\begin{computation}\label{comp:gpu8}
For the order-ten pencil and $11\le p\le233$, $t\ge2$,
$p^t\le55000$, every difference in \eqref{eq:R7super} with
$s=t-1$ has Gauss valuation $2t-1$. Of $57$ differences, $55$
have the same valuation at $u=1$. The exceptions are
$(p,t)=(29,2),(37,3)$, where it is at least $2t$.
\end{computation}
All levels at a given prime were computed at the square of its
largest power in range. We formed the two shifted convolutions
on the device and reduced the difference modulo $p^{2t}$.
Of $1\,008\,257$ coefficient positions, $984\,533$ have a nonzero
digit at $2t-1$. The host calculation used a separate polynomial
implementation as in \cref{comp:R7gpu}. It checked divisibility,
counts, boundary positions, evaluation and modular checksums. The
checksums alone are not injective.

\section{Cycles on fibre powers and the integral small factor}
\subsection{Both factors and all powers of the generic cover}\label{ss:r5both}
We now use the small factor as well. The following calculation is on
the pencil of \eqref{eq:r5pencil}. For algebraic monodromy we use
two traces to detect variation of the small factor. The integral
monodromy assertions are proved separately in \cref{thm:jointadelic}.

\begin{proof}[Algebraic monodromy and cycles in \cref{thm:pencilmain}]
\emph{Step 1. A second normal subgroup.}
The arithmetic projection to $\GL(U_\ell)$ is full in the algebraic
sense at every $\ell$. Indeed the section at $u=1$ already has dense
image there, by Serre's theorem \cite{SerreOpen}. Indeed the ordinary
reductions at $11$ and $13$ have endomorphism algebras
$\QQ(\sqrt{-7})$ and $\QQ(\sqrt{-3})$ respectively, from
\cref{tab:frob}. A CM field would embed into both by specialisation.
The geometric projection has algebraic closure normal in $\GL_2$
and contained in $\SL_2$. By simplicity of $\mathfrak{sl}_2$ it
is either all of $\SL_2$ or finite. A finite normal subgroup of a
connected group is central, by conjugation on its finite set of
elements, and here would be contained in $\{\pm1\}$.

We exclude the latter possibility at $\ell=3$. The fibres at $1,3$
are both good at $11$. On a common arithmetic Frobenius lift
(inverted for our convention), the images under their two sections
differ by a geometric element, up to choices of paths. A central
geometric image would give equal squared traces. Instead we have
the following exact integer values.
\[
\begin{array}{c|rrrr}
 u&T_{11}& C_{11}& D_{11}&\Tr(F_{11}\mid U_3)\\ \hline
 1&40&104&-192&44\\
 3&0&64&-64&0
\end{array}
\]
Here is a short way to reproduce every entry, using \cref{lem:twisted}.
Use $\FF_{121}=\FF_{11}[t]/(t^2-2)$ and the four rows at the indicated
$u$. For the split calculation take the weights
$\eta_{11}(f_i(x))$ on the ten nonzero elements $x$ of the prime
field. For the twisted calculation take
$\eta_{11}(2A_i x-a_i-b_i)$ on the twelve elements $x+ty$ with
$A_i(x^2-2y^2)=1$. In either case start with the function supported
at $1$ with value one and replace it for each row by
$g(z)\mapsto\sum_w g(z/w)\,\mathrm{weight}_i(w)$.
Read its final value at $1$. Since each $A_i$ is nonsquare at $11$
the correction to the split sum is $-4+12\cdot6-4=64$.
The last column is $-(C_{11}+D_{11})/2$. The full enumeration is in
\file{pencil.py}. Smooth proper base change applies at both sections
by the row conditions, and concentration for the projectors is
constant in this smooth family.

\emph{Step 2. Joint monodromy.}
Thus the geometric algebraic image on $U_3$ is $\SL_2$. Together with
\cref{thm:r5pencil} this gives the full product on $W_3\oplus U_3$.
Indeed the Lie algebra projects onto both nonisomorphic simple factors.
The kernels of these projections map to ideals in the opposite factors.
If both vanished the two simple algebras would be isomorphic, and if
one is nonzero the subalgebra contains a whole factor and then both.
The product is connected. The rational Betti comparison in the proof
of \cref{thm:r5pencil}, applied now to the two projectors together,
gives this product at every $\ell$. The infinite common multiplier
then gives the asserted arithmetic group. Passing to any finite
extension of the function field preserves these connected algebraic
groups for the respective arithmetic or geometric actions.

\emph{Step 3. Integral Tate classes.}
Let $K=\QQ(\sqrt2,i,\sqrt7)$ and $L=K(u)$. The row products
$2,-9,7/9,-1/14$ admit roots
$\sqrt2,3i,\sqrt7/3,1/(i\sqrt{14})$ with product one.
The first three square classes are independent by valuations at two
and seven and the real sign, so $[L:\QQ(u)]=8$. Smooth proper comparison
and the description of the boundary in \cref{thm:boundary} give
torsion-free integral cohomology, the same middle lattice and the same
two primitive sublattices on the geometric generic fibre. One may use
an embedding of the function field in $\CC$ for this assertion.
The constructions of \cref{cor:descent-eight} work over $L$: the poles
are split, the four curves are rational with split points over zero,
and the boundary rulings, exceptional curves, diagonal and graph of
$J$ are defined over $L$. In particular we have integral bases of the
even cohomology by cycles and pure middle classes $P_H,2P_U$ represented
over $L$. These identities can also be checked after the chosen
embedding, using the same incidence matrices.

By integral K\"unneth, after separating the even slots it suffices
to consider the middle tensor powers. Over a finite extension splitting
the even classes the connected group from Step~2 remains unchanged.
The rational invariant tensors after the appropriate Tate twist are
exactly the invariants of $\Sp(W)\times\SL(U)$: the scalar action is
cancelled by the twist. Odd numbers of middle slots cannot occur in
even degree. At $2$ apply \cref{thm:allpairs} with $d$ twice a unit.
At odd primes $H$ splits integrally and both forms are perfect, so
the same generators suffice. Thus every class fixed over a finite
extension comes from a cycle over $L$ with $\Zl$-coefficients. For
classes invariant over $\QQ(u)$ corestriction multiplies by eight,
a unit at odd primes. This proves the cycle assertions.

\emph{Step 4. Integral Hodge classes.}
Work on the universal cover of $C(\CC)$ and trivialise the integral
cohomology of each fibre power. For each integral class in degree $2c$
the condition of belonging to $F^c$ is analytic. Since the class is
real, it is equivalent to being of type $(c,c)$. Unless identically
satisfied, the condition holds on a discrete, hence countable set.
Remove the projections of all these countable sets, for all classes,
powers and codimensions. A Hodge class at any remaining point stays
Hodge on every branch.

Its monodromy orbit is finite. Indeed a relative ample class gives
a flat polarisation on the cohomology by primitive decomposition
and the Hodge--Riemann relations, with the signs chosen on the
primitive summands. At the base point it restricts, after Tate twist,
to a positive definite form on the real classes of type $(0,0)$.
The orbit lies in the integral lattice in this real space with fixed
norm. Consequently the connected algebraic monodromy fixes the class,
since a finite-index stabiliser has the same connected closure.
The even local systems have finite monodromy, since their integral
bases are given by the labelled boundary constructions after a finite
cover. Thus the connected group acts trivially in all even slots.
By Step~2 this implies invariance under the full product on the
middle slots. Even slots have type $(j,j)$ in degree $2j$ and have
integral algebraic bases as above.

Finally the integral middle invariant lattice is generated over
$\ZZ$ by products of $P_H$ and $2P_U$. Both are integral cycles
in cohomology by the same diagonal construction over $\CC$.
Their products span the lattice after tensoring with every $\Zl$,
by the local argument in Step~3. The quotient is finitely generated
and its completion at every prime vanishes, so it is zero.
This proves the integral Hodge assertion, simultaneously for all powers.
\end{proof}

The same geometric and very general Hodge assertions hold for the
full nondegenerate reciprocal parameter space with ordered rows.
Indeed this is a connected open subset of a torus obtained by solving
for the eighth slope. Along the
pencil just considered, the same projectors are obtained. Over the
larger space the individual square roots can be chosen on a finite
\'etale cover with product one, and the correspondences descend since
changing their signs with product one acts trivially after $e_\chi$.
Hence the projection of monodromy is contained in the same product,
and it contains the pencil image by restriction. In Step~4 discard a
countable union of proper analytic loci in local polydiscs instead of
a countable set. In particular the assertion here is outside those
analytic loci. The integral argument over $\CC$ is unchanged.

In fact the exceptional set in the full parameter space can be taken
to be a countable union of proper algebraic subvarieties. Apply
\cite[Corollary~1.3]{R5CDK} to the polarised integral variations of
weight zero obtained by twisting the even cohomology of each fibre power.
For each integral flat section on the universal cover, the locus on the
base where some branch has type $(0,0)$ is algebraic. Discard every
such locus that is proper. If the locus is the entire base, the closed
analytic loci of the countably many branches cover a small trivialising
ball. One has interior by the Baire theorem. Analytic continuation on
the connected universal cover then makes the section Hodge everywhere.
Step~4 applies as before.

There is a simultaneous arithmetic version on this curve for
specialisations of bounded degree. The exceptional set is independent
of both the power and the codimension.

\begin{corollary}[Integral Tate classes in bounded degree]\label{cor:r5special}
Fix a positive integer $d_0$ and a finite set $S_\ell$ of coefficient
primes. Outside a finite set of closed points $x$ of $C$ of degree
at most $d_0$, the following holds for every such point and every
$\ell\in S_\ell$. The arithmetic algebraic group of the two middle
factors over $k=\kappa(x)$ is $\GSp_{10}\times_{\Gm}\GL_2$.
On every power of $Y_x$, in every codimension, every integral
$\ell$-adic Tate class fixed over a finite extension of $k$ is the
class of a cycle with $\Zl$-coefficients over $kK$. For classes
fixed over $k$ the cokernel over $k$ is killed by $[kK:k]$.
\end{corollary}
\begin{proof}
Use the integral middle cohomology for the representation of
$\pi_1(C)$, keeping the two summands rational at two. For each
$\ell$ the geometric Lie algebra is an ideal of
$\mathfrak{sp}_{10}\oplus\mathfrak{sl}_2$: its stabiliser under
conjugation is Zariski closed and contains the geometric image.
Both projections are nonzero, since a zero Lie algebra projection
of a compact $\ell$-adic analytic group would give a finite image
on that factor. Thus the ideal is the entire direct sum and is
perfect. Apply \cite[Theorem~1.1]{R5CT} as in \cref{cor:r5CT}.
The arithmetic algebraic group is connected, hence unchanged on an
open subgroup and under any further finite extension. Take the finite
union over $S_\ell$. The geometric lattices on the fibres are the
same by transport. The cycles in Step~3 of the proof of
\cref{thm:pencilmain} are defined over $kK$ by the same construction
on the specialised rows. That step, followed by corestriction, now
proves all assertions without taking any further union of exceptional
sets.
\end{proof}

\subsection{The integral small factor and joint adelic openness}
\label{ss:jointadelic}

The integral structure of the rank-two factor can be determined on
the same pencil. There is a distinction between the lattice supplied
by the elliptic equation and the primitive lattice on the threefold.
Write $\mathcal N=H^3(Y(\CC),\ZZ)\cap U_B$ for the latter, at the
base point $u=1$, and put
\[
 G_W=\prod_\ell\Sp(\mathcal M\otimes\Zl),\qquad
 G_U=\prod_\ell\SL(\mathcal N\otimes\Zl).
\]
The forms are the ones induced by cup product. The groups refer to
the two primitive lattices even at two.

\begin{theorem}[Integral monodromy of the two factors]\label{thm:jointadelic}
For the pencil \eqref{eq:r5pencil} and for the full ordered
nondegenerate reciprocal family, the following assertions hold.
\begin{enumerate}
\item In an integral basis of $\mathcal N$ the topological monodromy is
\[
 \Gamma_0(4)=
 \left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\SL_2(\ZZ):
                              c\equiv0\pmod4\right\}.
\]
Its adelic closure has index six in $G_U$.
\item The geometric adelic image on the two primitive lattices
is open in $G_W\times G_U$.
\item Over the rational function field of the parameter space, the
arithmetic adelic image is open in the group of pairs of integral
similitudes with equal multiplier in $(\widehat{\ZZ}^{\,\times})^3$.
In the basis of (1) its projection to the small factor is exactly
\[
 \left\{ g\in\GL_2(\widehat{\ZZ}):
     g_{21}\equiv0\pmod4,\quad
     \det g\in(\widehat{\ZZ}^{\,\times})^3\right\}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The elliptic lattice.}
We use the rational local system comparison of
\cite[Theorem~6.1]{SevenX}. In particular no integral identification
is assumed. On the pencil the elliptic equation of
\cite[(4)]{SevenX} is
\[
 y^2=-D\,x(x-1)(x-\lambda),\qquad
 D=-\frac{10(2u^2+7)}{63u},\quad
 \lambda=\frac{(u-7)(u+1)(2u-9)(18u+7)}{20u(2u^2+7)}.
\]
Indeed the four scaled branch coordinates in that formula are
$-17,-7,-18u/7+7/u,-2u+9/u$. Moreover
\[
 \lambda-1=\frac{(u-9)(2u-7)(2u+1)(9u+7)}{20u(2u^2+7)}.
\]
Thus $\lambda$ has degree four, with four simple preimages of
each of $0,1,\infty$. These twelve points are exactly the complement
of $C$ in $\PP^1$. Write $B=\PP^1\setminus\{0,1,\infty\}$.

The induced homomorphism
$\pi_1(C(\CC))\to\pi_1(B(\CC))$ is onto. To see this, remove the
other branch values from $B$ and their preimages from $C$.
The resulting connected covering defines a transitive permutation
action on four letters with point stabiliser the image of the
upstairs group. The normal subgroup generated by the loops around
the extra branch values already acts transitively. Indeed the loops
around $0,1,\infty$ act trivially, and together these puncture loops
generate the fundamental group of the punctured sphere.
The product of this normal subgroup with the point stabiliser is
therefore the full group. Filling in the extra punctures kills the
normal subgroup and proves the assertion.

The sign of the square root of $-D$ does not factor through this
surjection. On simple positive loops over $0,1,\infty$ its values
are respectively $+1,+1,-1$, whose product is negative, whereas
the three standard puncture loops on $B$ multiply to one. It follows
that the twisted pullback on the elliptic lattice has image generated
by $-I$ and the untwisted Legendre monodromy.

Recall the latter calculation. For $0<\lambda<1$ the lifts of the
segments $[0,\lambda]$ and $[\lambda,1]$ to the double cover are
vanishing circles meeting transversally once at the common branch
point. They give an integral symplectic basis after orienting them.
At $\lambda=0$ the local equation, after absorbing the unit $x-1$,
is $y'^2=(x-\lambda/2)^2-\lambda^2/4$, so the smoothing parameter
has order two. The same calculation applies at $1$. The two local
monodromies are squares of the two elementary transvections,
up to inversion, by Picard--Lefschetz. Thus on the elliptic lattice
the image of the twisted family is
\[
 \left\langle -I,\begin{pmatrix}1&2\\0&1\end{pmatrix},
                 \begin{pmatrix}1&0\\2&1\end{pmatrix}\right\rangle
 =\Gamma(2)=\ker\bigl(\SL_2(\ZZ)\to\SL_2(\FF_2)\bigr).
\]
For the last equality use even multiples of one row to reduce
the larger absolute entry in the first column. Rounding to the
nearest even multiple gives strict decrease, since the two entries
have opposite parity. This leaves the first column $\pm(1,0)^t$,
and the assertion follows. Dualising the representation leaves
this group unchanged.

\emph{The primitive lattice.}
Transport $\mathcal N$ to $\QQ^2$ by the rational isomorphism and
scale so that its image $L$ lies in $\ZZ^2$ and has content one.
It is stable under $\Gamma(2)$. For $(a,b)\in L$, subtraction of
its two elementary translates gives $(2b,0),(0,2a)\in L$.
In fact $2\ZZ^2\subset L$. At odd primes reduction of $\Gamma(2)$
contains all elementary matrices, so the nonzero reduction of $L$
spans the plane and the local lattices agree. At two take a vector
with a unit coordinate, say $a$. Then $(0,2)$ and twice the vector
generate $2\ZZ_2^2$ over $\ZZ_2$. The case of a unit $b$ is symmetric.
Thus $L$ is either the elliptic lattice or the inverse image of a line
modulo two.

To exclude the first case, consider the two nodes at $u=7$ in
\cref{thm:r5pencil}. Set $z=\delta+J\delta$, an integral vector
in $\mathcal N$ by \cref{thm:boundary}. On the plus space the
nilpotent part of the local monodromy is
\[
                  x\longmapsto
                \frac{\epsilon}{2}\langle x,z\rangle z .
\]
This follows by adding the two Picard--Lefschetz terms. Here $z\ne0$,
since $\lambda$ has a simple zero and $D$ is a unit at $7$.
On $\mathcal N\otimes\ZZ_2$ the form is twice a perfect alternating
form by \cref{thm:boundary}. Writing $z=2^e z_0$ with $z_0$ primitive
over $\ZZ_2$, the ideal generated by the matrix entries of this
nilpotent part is consequently $(2^{2e})$. On the elliptic lattice
the same ideal is $(2)$, by the smoothing calculation above. These
ideals are invariant under integral basis changes and homotheties.
Hence $[\ZZ^2:L]=2$.

After an integral change of the elliptic basis, $L$ has basis
$(1,0),(0,2)$. Conjugating $\Gamma(2)$ into this basis gives exactly
the subgroup with upper right entry divisible by four. Interchanging
the two directions gives the stated $\Gamma_0(4)$. Its closure is
the inverse image of the stabiliser of the first coordinate line
modulo four. Indeed $\SL_2(\ZZ)$ is dense in
$\SL_2(\widehat{\ZZ})$, by elementary row operations over each
$\ZZ/\ell^n$ and the Chinese remainder theorem. There are
$(16-4)/2=6$ primitive lines modulo four and the action is transitive.
On the full ordered family the elliptic equation still has all
two-torsion sections, so its image lies in $\Gamma(2)$ and contains
the pencil image. This proves (1) in both cases.

\emph{Separating the large factor.}
Let $H_{\rm geom}\subset G_W\times G_U$ denote the adelic closure
for the pencil, equal to the geometric image by comparison.
The simultaneous transformation at $u=7$ is $1+N$ with $N^2=0$ on
both factors. At each prime $\ell$ take the closed subgroup $S_\ell$
generated by all conjugates under $H_{\rm geom}$ of the elements
$1+aN$ for $a\in\widehat{\ZZ}$ supported at $\ell$. These elements
belong to $H_{\rm geom}$ by taking limits of integer powers.
Thus $S_\ell$ is supported at $\ell$, and its Lie algebra is an
ideal of $\mathfrak{sp}_{10}\oplus\mathfrak{sl}_2$ by the geometric
Zariski density of \cref{thm:pencilmain}. The ideal contains the
first summand since the projection of $N$ there is nonzero. The
kernel of the projection of $S_\ell$ onto the second factor therefore
has full Lie algebra in the first factor. It has the form
$K_\ell\times1$ with $K_\ell$ open in $\Sp(\mathcal M\otimes\Zl)$.

For all sufficiently large $\ell$ the first projection of $S_\ell$
modulo $\ell$ contains all of $\Sp_{10}(\Fl)$. Indeed the proof of
\cref{thm:r5pencil} uses only these supported conjugates in producing
the transvections on the twenty-eight lines.

Here is the finite group argument needed to separate the two factors.
Put $G=\Sp_{10}(\Fl)$, $\ell>3$. It is perfect. In fact conjugation
by a symplectic map scaling a given direction by $a$ scales the
parameter of its transvections by $a^2$. Choosing $a^2\ne1$ realises
every transvection as a commutator, and they generate $G$ by the
proof of \cref{thm:r5pencil}. Every noncentral normal subgroup $N_0$
acts transitively on lines. Indeed a map preserving every line is
scalar, so some orbit contains distinct lines. By extension to a
symplectic basis, ordered pairs of distinct lines have just two
orbits under $G$, according to orthogonality. Since normality makes
the orbit equivalence relation $G$-invariant, this relation contains
all pairs of one of the two kinds. Either kind connects any two
lines in at most two steps. For orthogonality use a third line in
the common perpendicular, and for nonorthogonality a vector outside
two hyperplanes. Transitivity implies that the transvection groups
for all directions have the same image in $G/N_0$. That image is
abelian, so perfectness gives $N_0=G$. This also proves simplicity
of the nonabelian quotient $\mathrm{PSp}_{10}(\Fl)=G/\{\pm1\}$.

If the reduction of $K_\ell$ were proper, normality in $G$ would
therefore make it central. Thus $S_\ell/(K_\ell\times1)$ would
surject continuously onto $\mathrm{PSp}_{10}(\Fl)$. Yet this
compact group embeds as a closed subgroup of $\SL_2(\Zl)$. Its
reduction kernel is pro-$\ell$ and has trivial image in a
nonabelian finite simple quotient. Such a quotient would have
order at most $\ell(\ell^2-1)$. This is impossible since the
projective symplectic group acts transitively on
$(\ell^{10}-1)/(\ell-1)$ lines.
Consequently $K_\ell$ is onto modulo $\ell$ and is the full integral
group by the following lifting argument. Write
$M=\mathcal M\otimes\Zl$ and $V=M/\ell M$.
For any residual symplectic transvection choose an integral transvection
$T=1+N$ lifting it, $N^2=0$, and choose $g=T+\ell A\in K_\ell$. Modulo
$\ell^2$ one gets
\[
 g^\ell\equiv T^\ell+
 \ell\sum_{i=0}^{\ell-1}(1+iN)A(1+(\ell-1-i)N)
 \equiv1+\ell N .
\]
The sum vanishes modulo $\ell$ by the sums of powers of degrees zero,
one and two for $\ell>3$. The reductions of the $N$ span
$\mathfrak{sp}(V)$, since the form identifies them with rank-one squares
in the symmetric square, and two is invertible. Thus elements in the
first congruence subgroup of $K_\ell$ realise every tangent direction.
Raising to the $\ell$-th power sends
$1+\ell^j A$ to $1+\ell^{j+1}A$ modulo $\ell^{j+2}$ for $j\ge1$.
Inductively all successive congruence quotients are attained. Correcting
an arbitrary symplectic matrix one digit at a time and using closedness
gives $K_\ell=\Sp(M)$.

By closedness $H_{\rm geom}$ contains
$(\prod_\ell K_\ell)\times1$. This gives an open subgroup of
$G_W$ in the kernel of the projection to $G_U$, and that projection
itself has index six by (1). Hence $H_{\rm geom}$ has finite index
and is open. The full family contains the pencil image, proving (2).

\emph{Arithmetic multipliers.}
The multiplier on both lattices is the inverse cube of the cyclotomic
character. The constant field is $\QQ$ and the parameter space is
geometrically integral, so its image is all of
$(\widehat{\ZZ}^{\,\times})^3$. The geometric subgroup is open
in the kernel of the multiplier on the target of (3), proving
openness.

For the precise arithmetic projection, at every $\ell$ the rational
Betti identification, extended to $\Ql$ by comparison, is an arithmetic
intertwiner. Indeed it is a geometric intertwiner, and an arithmetic
one exists by \cite[Theorem~6.1]{SevenX}. They are proportional by
absolute irreducibility of the geometric representation. In the
elliptic basis the arithmetic image acts trivially modulo two, by
the three rational two-torsion sections and the triviality of the
Tate twist modulo two. The same conjugation by the index-two lattice
as in (1) therefore gives the congruence $g_{21}\equiv0\pmod4$.
Conversely the determinant-one part of the displayed group is already
the geometric projection by (1), and the arithmetic determinant has
all cube values. This proves (3).
\end{proof}

The cubic restriction in (3) is essential at the adelic level.
The units modulo each prime $\ell\equiv1\pmod3$ contribute a quotient
of order three by cubes. By \cref{thm:boundary} the direct sum of the primitive
lattices has index four in integral middle cohomology. Openness
here allows the resulting congruence conditions at two. The result concerns the generic representations. It does
not give a uniform specialisation theorem at a prescribed rational
point.

\begin{corollary}[The two discriminant groups]\label{cor:glueaction}
On each of the two primitive lattices the geometric and arithmetic
actions on the discriminant group at two have image of order two.
Their joint image on these groups is the graph of an isomorphism.
\end{corollary}
\begin{proof}
The discriminant group of the small lattice is its reduction modulo
two via $x\mapsto x/2$, by \cref{thm:boundary}. In
\cref{thm:jointadelic} both images there reduce to the upper
unitriangular group of order two. The full middle lattice, modulo the
sum of the two primitive ones, embeds in the direct sum of their
discriminant groups by orthogonal projection. Each component map is
injective by primitivity of the opposite lattice. All three finite
groups have order four, so the two projections are equivariant
isomorphisms. This gives the assertion.
\end{proof}

\subsection{Detection by reductions of a connection on a curve}
\label{ss:curvejet}
Our argument was suggested by the minimum Lie algebra question of
Katz \cite{KatConjB}. We will test arbitrary linear subspaces,
each fixed in characteristic zero before the primes are chosen.

Write $F=\QQ(u)$ and $\partial=d/du$. Spread a differential module
$M$ over $F$ by taking a basis and localising $\ZZ[u]$ at the
denominators of the connection matrix. At the generic point in
characteristic $p$ the $p$-curvature in direction $\partial$ is
\[
        \psi_p=\nabla_\partial^p-\nabla_{\partial^p}
             =\nabla_\partial^p.
\]
Indeed $\partial^p$ is a derivation killing $u$. The Leibniz rule
makes $\psi_p$ linear over $\FF_p(u)$. It is horizontal in the
endomorphism connection since $\nabla_\partial$ commutes with its
powers. A rational change of basis conjugates both sides of any
membership test for all sufficiently large primes.

\begin{lemma}[Finite descent of a linear test]\label{lem:linjet}
Let $A$ be a differential module of dimension $a$ over $F$, $H\subset A$
an $F$-subspace, and $s_p$ a horizontal element of $A_p$ at all large
$p$. There is a largest differential submodule $H^\nabla\subset H$.
For all sufficiently large $p$,
\[
       s_p\in H_p\quad\Longleftrightarrow\quad
       s_p\in (H^\nabla)_p.
\]
If $A$ is a direct sum of pairwise nonisomorphic simple differential
modules and each component of $s_p$ is nonzero for all large $p$,
only $H=A$ can pass the test at infinitely many primes.
\end{lemma}
\begin{proof}
Starting at $H_0=H$ take the kernels
\[
 H_{i+1}=\ker\bigl(H_i\longrightarrow A/H_i,\quad
                       x\longmapsto\nabla_\partial x\bmod H_i\bigr).
\]
The extra term of the Leibniz rule lies in $H_i$, so these maps
are linear. A stationary step gives a differential submodule.
Every differential submodule in $H$ is retained throughout, and
there are at most $a$ strict drops. Clear denominators and preserve
one nonzero maximal rank minor of each positive-rank map in the
finite list. For all large primes the kernels commute with reduction.
A horizontal element in $H_p$ survives every step. The converse is
inclusion. Finally every submodule of the stated direct sum is a sum
of some of the summands, by semisimplicity and the vanishing of maps
between distinct simple modules. No projection can be omitted.
\end{proof}

\begin{lemma}[A puncture test]\label{lem:logjet}
Suppose $M$ is regular singular at $u=b\in\QQ$ and its complex local
monodromy there is unipotent and nontrivial. Then $\psi_p\ne0$ for
every sufficiently large $p$.
\end{lemma}
\begin{proof}
Put $z=u-b$, $\delta=z\partial$. Use a logarithmic lattice with
nilpotent residue $R$ at $z=0$. Here is a construction over a
number field. By regular singularity there is a lattice over the
local ring stable under $\nabla_\delta$. The eigenvalues of its
residue are integers. To see this, write the connection as
$d+A(z)\,dz/z$ in that lattice, and integrate on the circles
$z=\epsilon e^{i\theta}$. The horizontal equation has matrix
$-iA(\epsilon e^{i\theta})$, converging uniformly to $-iA(0)$.
By continuity of solutions the holonomy tends to
$\exp(-2\pi iA(0))$. The characteristic polynomial is constant
on these circles by conjugacy and all its roots are one. Hence
each eigenvalue of $A(0)$ is integral. See also
\cite[Sections~11--12]{KatNilB}. Multiplication
of the lattice by a power of $z$ sets the smallest eigenvalue to
zero. To lower all strictly positive eigenvalues by one, lift a
basis of their generalised eigenspaces and divide these lifts by
$z$, leaving lifts of the generalised zero space unchanged. Stability
follows since the chosen sum is invariant modulo $z$. The new residue
is block triangular with the shifted and unchanged diagonal blocks.
Iteration gives the required lattice. If $R=0$, the connection
matrix for ordinary differentiation is regular there, contradicting
nontrivial local monodromy.

Spread this basis and its logarithmic matrix, preserving a nonzero
entry of $R$. In characteristic $p$,
\[
        (z\nabla_\partial)^p=z^p\nabla_\partial^p+z\nabla_\partial .
\]
Indeed commuting $\nabla_\partial$ past $z$ gives the Stirling
numbers of the second kind as coefficients of $z^j\nabla_\partial^j$.
The intermediate coefficients vanish modulo $p$ by cyclic permutation
on partitions of $p$ letters. Consequently $z^p\psi_p$ on the
logarithmic lattice has value $R^p-R=-R$ at the puncture for
$p>\dim M$, since $\delta$ vanishes there. Nonvanishing persists
even if the calculation required a finite extension of constants.
\end{proof}

\begin{proof}[Proof of \cref{thm:curvpencil}]
The Gauss--Manin connection on the smooth proper pencil is regular
singular by \cite[Theorem~14.1]{KatNilB}. This property passes to
direct summands. The two projectors and the cup product are
horizontal by functoriality. The latter takes values in a constant
line on the geometric base. The $p$-curvature preserves the summands
and is infinitesimally symplectic by the iterated product rule for
the pairing. It therefore belongs to $\mathfrak g_p$.

The two summands of $\mathfrak g$ are simple as differential modules.
Indeed a differential submodule defines, after shrinking the open
curve, a flat subbundle in the complex topology. Removing finitely
many points does not decrease the monodromy image. The fibre would
therefore be invariant under the Zariski closure
$\Sp_{10}\times\SL_2$ by \cref{thm:pencilmain}. On either adjoint
representation such a subspace is an ideal of a simple Lie algebra.
The dimensions $55$ and $3$ are distinct. Both puncture tests apply
at $u=7$, by the nonzero unipotent transformations in the proofs
of \cref{thm:r5pencil,thm:jointadelic}. Apply \cref{lem:linjet}
to $\mathfrak g$ and its intersection with the test space.
Forming the intersection commutes with reduction outside finitely
many primes by the same rank argument.
\end{proof}

\begin{corollary}[Tensor test]\label{cor:curvtensor}
Let $L$ be a fixed tensor construction on the two de Rham factors
using finite direct sums, tensor products, duals and horizontal
direct summands. For $v\in L$ over $\QQ(u)$ the following are equivalent.
\begin{enumerate}
\item $\psi_{p,L}v_p=0$ for infinitely many primes of definition.
\item $\mathfrak g v=0$.
\item $\psi_{p,L}v_p=0$ for every sufficiently large prime.
\end{enumerate}
In the primitive exterior square of rank $44$, no nonzero rational
section passes the first test.
\end{corollary}
\begin{proof}
Take the linear subspace of $\mathfrak g$ annihilating $v$.
The $p$-curvature acts by the derived action on these constructions
by the iterated product rule, duality and compatibility with
horizontal projectors. Apply \cref{thm:curvpencil}. In the exterior
square the invariant line is the inverse alternating form by Schur's
lemma. Its contraction is nonzero in characteristic zero. Thus the
primitive kernel has zero invariants.
\end{proof}
The tensor is fixed before reduction and need not be horizontal.
Even a rational multiple of a horizontal invariant is allowed.
The result concerns the generic point of the curve. It neither
excludes vectors depending on $p$ nor controls the value of
$\psi_p$ at a prescribed section such as $u=1$.

\section{Differential congruences with variable Cartier spaces}\label{ten:digits}
We allow the digit polynomial and the dimensions of the spaces at
successive levels to vary. The scalar congruences for the pencil
motivate this extension. The result applies independently to
projective products with fractional exponents.
\subsection{The ghost expansion}\label{ten:ghost}
Let $\sigma$ lift Frobenius on the coefficient ring, for instance by
$u\mapsto u^p$ over the Gauss valuation ring of $\QQ_p(u)$.
The following identity is used in both arguments
\cite{R7MV,R7VZ}.
For a digit $B$ set $R_0(B)=B$ and
$R_j(B)=B^{p^j}-(B^\sigma(x^p))^{p^{j-1}}$ for $j\ge1$.
The first difference is divisible by $p$, and each further powering
raises the precision by at least one by the binomial theorem.
Thus $R_j(B)$ is divisible by $p^j$. Telescoping gives
\[
 B^{p^i}=\sum_{j=0}^i R_j(B^{\sigma^{i-j}})(x^{p^{i-j}}).
\]
Each summand has support in $p^i$ times the Newton polytope of $B$.
A choice $j_i$ covers the cuts between consecutive positions in
$[i-j_i,i]$.
At an uncovered cut after $r$ positions all later exponents are
divisible by $p^r$. A block of length $r$ with all its interior
cuts covered costs at least $r-1$ powers of $p$, since the sum
of the lengths of the covering intervals is at least $r-1$.

\subsection{Minors with varying Cartier spaces}\label{ss:paths8}
There is a common determinant estimate for ordinary coefficient
extraction, Picard--Fuchs residuals and character orbits with
varying Hodge numbers. We first give the algebraic argument.
Work over the Gauss valuation ring of $\QQ_p(u)$ with $\sigma$ fixing $\QQ_p$ and sending $u$ to $u^p$. A digit $F_r$
is a Laurent polynomial over this ring, possibly different at
each position $r\ge0$. Fix a list of columns, with lengths
$s_j\ge1$ and terminal lattice indices $v_j$. Assign finite sets
$J_t$ to layers $t\ge1$, with $v_j\in J_{s_j}$. Consider rows
\begin{equation}\label{eq:row8}
 B_{\alpha j}=[x^{p^{s_j}v_j}]
 E_\alpha(p^{s_j},x)\prod_{r=1}^{s_j-1}F_r(x)^{p^r},
 \qquad E_\alpha(T,x)=\sum_{h\ge0}T^h E_{\alpha h}(x)
\end{equation}
with finitely many terms and integral coefficients. Only
$E_{\alpha0}$ needs the following support condition. Write
$\Delta(G)$ for the Newton polytope and take the empty set for
the zero polynomial. For $t\ge1$ require
\[
 \left(\Delta(E_{\alpha0})+
 \sum_{1\le r<t}p^r\Delta(F_r)\right)\cap p^t\ZZ^m
                      \ \subseteq\ p^t J_t
\]
in the lattice of $m$ variables. A second type of row starts
at $i\in J_1$ and has entries
\[
 \sigma\left([x^{p^{s_j-1}v_j-i}]
                  \prod_{r=1}^{s_j-1} F_r(x)^{p^{r-1}}\right).
\]
The scale here matters. The first cut is forced, so this is
coefficient Frobenius on a shorter product, not the ordinary
$p$-th power of that product. After scaling exponents by $p$ the
prefix supports are bounded by the same polytopes as before.
Use the same support condition with $x^{pi}$ in place of the
first polynomial. Sets may be enlarged to enforce this condition.

\begin{theorem}[Minors at different lengths]\label{thm:minors8}
For any square selection of rows and columns put
$a_t=\#\{j:s_j\ge t\}$ within the selection and $g_t=|J_t|$.
Then
\begin{equation}\label{eq:cost8}
 v_p(\det B)\ \ge\ C=\sum_{t\ge1}(a_t-g_t)_+ ,
 \qquad b_+=\max(b,0).
\end{equation}
There is a finite equality test over the residue field. For each
edge in the construction below divide its weight by $p$ to the
power of its cost and reduce. Sum the signed products on the
vertex-disjoint families of cost $C$. Equality holds exactly when
this sum is nonzero.
\end{theorem}
\begin{proof}
Make one source for each row and one private sink for each column.
Use internal vertices $(t,i)$ for $i\in J_t$ up to the largest
length. The edge from $(s_j,v_j)$ to sink $j$ has unit weight
and zero cost. A row of the second type enters $(1,i)$ by a unit
edge of cost zero.

For the other edges use the ghost expansion in \cref{ten:ghost}.
For positions $r,\ldots,t-1$, set the first position temporarily
to zero by renumbering. Let $G_{r,t}$ be the sum of the products
in that expansion covering every intervening cut. Thus position
$k$ counted from zero contributes
$R_{j_k}(F_{r+k}^{\sigma^{k-j_k}})(x^{p^{k-j_k}})$,
$0\le j_k\le k$, with the intervals $[k-j_k,k]$ covering the
$t-r-1$ cuts. The edge from $(r,i)$ to $(t,l)$ for $1\le r<t$
has weight
\[
 \sigma^r\left([x^{p^{t-r}l-i}]G_{r,t}\right)
 \quad\text{and cost }t-r-1 .
\]
From an ordinary source $\alpha$ use $r=0$, $i=0$ and replace
$F_0$ by $E_{\alpha0}$. The valuation of every weight is at least
the indicated cost since $\sum j_k\ge t-r-1$.

For a full ghost product cut at every uncovered position. At such
a cut $t$ the suffix exponents are divisible by $p^t$, hence so
is the prefix exponent in any contribution to the target.
The support condition forces the prefix through $(t,i)$ with
$i\in J_t$. Conversely the blocks along a path can be concatenated
uniquely with precisely these uncovered cuts. This proves the
path formula for the constant part in $T$. For the other terms
add a direct edge from source $\alpha$ to the \emph{private sink}
$j$ of cost $s_j$, with weight the full entry in \eqref{eq:row8}
minus its constant-in-$T$ contribution. This is divisible by
$p^{s_j}$ and cannot be used as a prefix of another entry.

Expand the determinant as a signed sum of path families.
At the first shared vertex in a fixed topological order exchange
the tails of the two paths of least source indices there. This is
a sign-reversing involution preserving weight and cost, the
Lindstr\"om--Gessel--Viennot argument \cite{GV8}. In a surviving
family a path of length parameter $s$ pays one for every layer
from $1$ to $s$ it does not visit, including the last layer for
a direct edge. At layer $t$ at most $g_t$ of the $a_t$ paths
can visit a vertex. Summation proves \eqref{eq:cost8}. Dividing
by $p^C$ leaves exactly the asserted sum modulo $p$.
\end{proof}

In particular for $g_t=1$ and strictly increasing lengths
$s_1,\ldots,s_k$ the bound is $s_1+\cdots+s_{k-1}$.
It is optimal for unrestricted rows of the first type.
Take one variable, $J_t=\{0\}$, $F_r=1+x$, and one constant
row $E=1$. For $1\le i<k$ take
$E_i=T x^{-b_i}$ with $b_i=\sum_{1\le r<s_i}p^r$.
The support condition for $E=1$ follows from
$\sum_{1\le r<t}p^r<p^t$. The $i$-th nonconstant row vanishes
in earlier columns, equals $p^{s_i}$ at $i$, and is divisible
by $p^{s_j}$ in column $j$. The unique lowest valuation term
assigns the constant row to the last column and takes the other
diagonals. Sharpness for a differential family will be proved
separately.

\subsection{Picard--Fuchs relations on a character orbit}\label{ss:orbit8}
Let $f_i$ be nonzero forms over $\QQ(u)$ in $x_0,\ldots,x_n$,
of degrees $d_i$, including the $n+1$ coordinate forms.
Fix fractions $0<\theta_{i,0}<1$ of common denominator $m$
with $w_0=\sum_i d_i\theta_{i,0}$ integral. At $p\nmid m$ take
the unique fractions in $(0,1)\cap m^{-1}\ZZ$ with
$p\theta_{i,r+1}\equiv\theta_{i,r}\pmod1$. Thus the orbit runs
in the inverse direction to multiplication by $p$. Set
\[
 w_r=\sum_i d_i\theta_{i,r},\quad
 J_r=\{l\in\ZZ_{>0}^{n+1}: |l|=w_r\},\quad
 g_r=\binom{w_r-1}{n},\qquad
 F_r=\prod_i f_i^{p\theta_{i,r+1}-\theta_{i,r}} .
\]
Here $|l|=\sum l_j$ and a binomial with upper entry below $n$
is zero. The $w_r$ are integers. The digit exponents lie in
$[0,p-1]$, and $\deg F_r=pw_{r+1}-w_r$.

Use the chart $x_0=1$ on the complement of all the forms,
and the finite \'etale cover adjoining their $m$-th roots.
Write $\Phi=\prod f_i^{-\theta_{i,0}}$ and
$\Omega=\bigwedge_{j=1}^n d\log x_j$. Choose homogeneous
polynomials $A_\lambda$ of degree $w_0$ and operators
$D_\lambda\in\QQ(u)[d/du]$ satisfying the open identity
\begin{equation}\label{eq:exact8}
                 \sum_\lambda D_\lambda(A_\lambda\Phi)\Omega
                             =0\quad\text{in relative de Rham cohomology}.
\end{equation}
Derivatives are at fixed coordinates, extended to the roots.
For a terminal index $v\in J_s$ write
\[
 H_{A,s}(v)=[x^{p^s v}]\, A\prod_i f_i^{p^s\theta_{i,s}-\theta_{i,0}},
 \qquad T_s(v)=\sum_\lambda D_\lambda H_{A_\lambda,s}(v).
\]
Fix the final vector of fractions $\beta$ and the same $v$ at all
selected lengths $s$, so $\theta_{\cdot,s}=\beta$.

\begin{theorem}[Differential minors]\label{thm:orbit8}
For all sufficiently large primes the following rows together
satisfy \eqref{eq:cost8} with the displayed $g_t$.
\begin{enumerate}
\item Ordinary rows $H_{A,s}(v)$.
\item Rows $p^{-s}T_s(v)$ from any fixed finite list of
relations \eqref{eq:exact8}.
\item Rows starting at layer one with $i\in J_1$ as in
\cref{thm:minors8}.
\end{enumerate}
In particular a determinant of $k$ unnormalised differential rows
has valuation at least $\sum_j s_j+C$. If the differential
relations are absent, the terminal indices and phases can vary.
\end{theorem}
\begin{proof}
On the affine cover the primitive in \eqref{eq:exact8} may be
taken in global sections. Projecting to the same character as
$\Phi$ gives $\Phi\sum_j b_j\iota_{\delta_j}\Omega$ with
$\delta_j=x_j\partial_{x_j}$ for $1\le j\le n$. Indeed the
coordinate ring upstairs is free in the root monomials of
exponents between zero and $m-1$, even if the cover is
disconnected. The coefficients $b_j$ are in the localisation by
the forms. Homogenise them to degree $w_0$ using $x_0$.

Put $\Psi_T=\prod_i f_i^{T\beta_i-\theta_{i,0}}$, interpreting
conjugation by logarithmic differentiation. The polynomial identity
\begin{equation}\label{eq:conj8}
 \Psi_T^{-1}\left(\sum_\lambda D_\lambda(A_\lambda\Psi_T)-
            \sum_{j=1}^n\delta_j(b_j\Psi_T)\right)
                  + T\sum_{j=1}^n v_j b_j
                 =\sum_{h\ge1} T^h C_h
\end{equation}
has no constant term by exactness. Its coefficients are homogeneous
of degree $w_0$ with denominators in the $f_i$ over $\QQ(u)$.
There are finitely many possible pairs $(\beta,v)$, independently
of $p$. Clear those denominators with $F_0$. Indeed every digit
exponent there is at least $p/m-1$, so for large $p$ there is
also a spare factor of each coordinate. The same applies to
$F_0 b_j$ and to $F_0 A$. Fixing rational presentations of the
finitely many coefficients excludes only finitely many further
primes for Gauss integrality.

Multiply \eqref{eq:conj8} by $\Psi_T$ and take $T=p^s$.
The logarithmic derivative on the prescribed monomial multiplies
its coefficient by $p^s v_j$. Thus the two primitive terms cancel
after extraction. Omitting the last linear term on the left would
only be permissible for a constant term. Since
$\Psi_{p^s}=\prod_{r<s}F_r^{p^r}$, the ordinary first polynomial
is $F_0 A$ and the normalised differential one is
$\sum_{h\ge1}T^{h-1}F_0 C_h$. All first coefficients have positive
exponents in every coordinate and degree $p w_1$. At layer $t$
the prefix has degree $p^t w_t$ by telescoping and is still strictly
positive, including for rows starting at layer one. This proves
the required support condition, hence the theorem. For ordinary
rows nothing in the first factor depends on the target.
\end{proof}

The proof gives a test for an individual prime when a primitive
is supplied. It suffices to check the stated polynomial, valuation
and support conditions directly. This does not furnish a numerical
exceptional set for the order-ten operator of \cref{cor:hasse6}.

\subsection{The Hodge interpretation of the layer dimensions}
For this interpretation suppose the forms define smooth divisors
meeting transversely, with the same properties on reduction. Adjoin
auxiliary hyperplanes in general position after a finite unramified
extension, avoiding existing zero-dimensional strata. Use them as a
projective coordinate system $z_0,\ldots,z_n$. For each such model,
the auxiliary coordinates and the original coordinates used in
the coefficient matrices can differ by an invertible linear change.
Pull back along the map $[z_j]\mapsto[z_j^m]$, and adjoin
$y_i^m=f_i(z_0^m,\ldots,z_n^m)$ in the bundles $\mathcal O(d_i)$.
This finite locally free cover is smooth: at a point the vanishing
right sides are part of a regular parameter system by transversality,
and the other roots are étale. It is proper by finiteness.
Use the character of the independent multiplications on the roots
that is trivial on the auxiliary coordinates and is
$\prod_i\zeta_i^{m\theta_{i,t}}$ on the $y_i$. This descends through
the common projective scaling since $w_t$ is integral.
\begin{proposition}[The Hodge contribution]\label{prop:hodge8}
Suppose the divisors form a transverse arrangement on $\PP^n$
with good reduction as above. In the positive
pullback character of fractions $\theta_{\cdot,t}$ the dimension
of the zeroth Hodge graded piece in degree $n$ is $g_t$.
The one-step matrix, with incoming row $i$ and outgoing column $l$,
is
\[
                 ([x^{pl-i}]F_t)_{i\in J_t,\,l\in J_{t+1}} .
\]
Modulo $p$ it represents Frobenius from phase $t+1$ to $t$
on coherent cohomology with the Frobenius twist on scalars.
The transpose, with the corresponding scalar twist, gives
Cartier on the dual spaces.
\end{proposition}
\begin{proof}
Use the simultaneous cover just constructed. On a chart the eigengenerator is the product of the
root coordinates to powers $m\theta_{i,t}$, using a larger common
multiple prime to $p$ throughout if needed. On changing chart
these generators have transition functions of $\mathcal O(-w_t)$.
Hence the eigenspace of $H^n(\mathcal O)$ on the cover is
$H^n(\PP^n,\mathcal O(-w_t))$. The same argument works in
characteristic zero. In the standard \v Cech basis its elements
are represented by $x^{-i}$ times the formal eigengenerator.
Raising a generator from phase $t+1$ to the $p$-th power introduces
exactly $F_t$. Projecting $x^{-pl}F_t$ onto strictly negative
powers gives the matrix. Duality between Frobenius and the Cartier
trace gives the last assertion, equivalently by extracting matching
opposite exponents in the residue pairing.
\end{proof}

Let $h_t(j)$ be the ordinate at horizontal coordinate $j$ of the
Hodge polygon of this character. Replace every slope $e$ by
$\min(e,1)$ and write $\bar h_t$ for the resulting polygon.
For $a_t$ within its rank,
$\bar h_t(a_t)=(a_t-g_t)_+$. Thus the path bound is the sum of
these ordinates, using a different abscissa at each cut. On a
full period of constant abscissa in a family of curves the cost
per layer averages to the corresponding ordinate of the averaged
Hodge polygon. In higher dimension this argument alone cannot
distinguish slopes one and two. The determinant is a coefficient
minor, whereas the cohomological Newton polygon concerns
Frobenius on the full character cohomology.

\begin{example}\label{ex:empty8}
Take $x_0,x_1,x_0+x_1$ on $\PP^1$ with all three fractions
$2/3$. For $p\equiv2\bmod3$ the odd layers have $g_t=0$ and
the even layers $g_t=1$. At length $2b$, with $A=x_0x_1$ and
$v=(1,1)$, the entry equals $\binom{2N}{N}$ where
$N=(p^{2b}-1)/3$. Its valuation is exactly $b$. Indeed each
base-$p$ pair of digits of $N$, starting at the low end, is
$((2p-1)/3,(p-2)/3)$. Doubling produces precisely one carry per
pair. This attains every empty-layer contribution. Replacing the
third form by $u(x_0+x_1)$ and applying $u\,d/du+2/3$ multiplies
the entry by $2p^{2b}/3$ in addition to the unit $u^{2N}$.
The resulting differential valuation is $3b$ for $p>2$.
\end{example}

\subsection{Exact differential precision on hypergeometric orbits}
\label{ss:hyper8}
A scalar torus calculation gives sharp precision with no restriction
on the length of the orbit. Take $d\ge2$, rational numbers
$0<\alpha_i<1$, and $p$ prime to their denominators.
Use the inverse orbit rule in \cref{ss:orbit8} starting at
$\alpha_{i,0}=\alpha_i$. Set
\[
 m_{i,s}=p^s\alpha_{i,s}-\alpha_i,\quad
 H_s(u)=\sum_{k\ge0}\prod_i\binom{m_{i,s}}k u^k,\quad
 \vartheta=u\,d/du,\quad
 D=\vartheta^d-(-1)^d u\prod_i(\vartheta+\alpha_i).
\]
The operator annihilates the diagonal series with coefficients
$\prod_i\binom{-\alpha_i}{k}$ by the adjacent term ratio.
Write $\sigma$ for substitution $u\mapsto u^p$ and $H_s^{[r]}$
for the polynomial of length $s$ starting at phase $r$, before
applying $\sigma$. Put $T_s=DH_s$.

\begin{theorem}\label{thm:hyper8}
If $t>s\ge1$ have the same terminal vector $\beta$, then
\[
 v_p\left(T_t (H_{s-1}^{[1]})^\sigma
     -p^{t-s}T_s (H_{t-1}^{[1]})^\sigma\right)\ \ge\ t+s .
\]
Equality holds if
$S_2=\sum_{i<j}\beta_i\beta_j\prod_{l\ne i,j}\alpha_l$
is a $p$-unit. Thus equality holds for all sufficiently large
$p$ and all such lengths. For all fractions equal to $1/2$,
equality holds at every odd prime not dividing $\binom d2$.
\end{theorem}
\begin{proof}
The adjacent coefficient identity including the top endpoint gives
\[
 \frac{T_s}{u p^s}=(-1)^d
 \frac{\prod_i(\vartheta+\alpha_i-p^s\beta_i)
                 -\prod_i(\vartheta+\alpha_i)}{p^s} H_s .
\]
The quotient operator is polynomial in $p^s$ and $\vartheta$
over $\ZZ_p$. Set $z_d=u/(z_1\cdots z_{d-1})$.
Then $H_s$ is the constant term of $\prod_i(1+z_i)^{m_{i,s}}$
with digits $F_r=\prod_i(1+z_i)^{p\alpha_{i,r+1}-\alpha_{i,r}}$.
A prefix of length $l$ has exponents between zero and
$p^l-1$ in each independent row before projection. The differences
from the last exponent are multiples of $p^l$ only when all are
zero. Thus $J_l=\{0\}$ works, including for a forced first cut.

For all $t>s$ at every starting phase $r$, \cref{thm:minors8}
with the plain first digit and the forced cut gives
\[
 \frac{H^{[r]}_t}{(H^{[r+1]}_{t-1})^\sigma}
 \equiv
 \frac{H^{[r]}_s}{(H^{[r+1]}_{s-1})^\sigma}\pmod {p^s}
\]
in $\ZZ_p[[u]]$, since all constant coefficients are one.
Taking logarithmic derivatives and using
$\vartheta\sigma=p\sigma\vartheta$ gives
$\vartheta H_t/H_t\equiv\vartheta H_s/H_s\bmod p^s$,
by induction on $s$ simultaneously at every phase, starting with
the tautological modulus $1$. Writing $L_h(H)=\vartheta^h H/H$,
the recursion $L_{h+1}=\vartheta L_h+L_1L_h$ gives this congruence
for every $h$. Apply the displayed polynomial quotient with the
common $\beta$, and use $p^t\equiv p^s\bmod p^s$. Multiply back
by the plain ratios and clear their unit denominators. This gives
the claimed bound even when some initial digits vanish.

Finally the coefficient of $u$ in the original difference is
\[
 (-1)^d p^t\left((p^t-p^s)S_2+
       \sum_{j=3}^d(-1)^j(p^{(j-1)t}-p^{(j-1)s})S_j\right)
\]
where $S_j$ sums over $j$ factors $\beta_i$ and the complementary
$\alpha_i$. This has valuation $t+s$ under the unit condition.
There are only finitely many possible strictly positive values of
$S_2$. For half parameters $S_2=2^{-d}\binom d2$.
\end{proof}

\section{Scope and open questions}
Does the rank-four test of \cref{thm:r5line} succeed for the
crystalline Hodge line at $u=1$ for every sufficiently large
coefficient prime? The rank in \cref{prop:cyclic44} is computed with
covariant derivatives on the curve. No identification of these
derivatives with iterates of the Frobenius of the fixed fibre has
been proved here. The bounded-degree statement of \cref{cor:r5special}
also fixes the finite set of coefficient primes in advance.

For the moving period, can one determine the exact set of primes at
which the congruence in \cref{thm:R7D} holds at every level? At a
specified parameter, does the reduction modulo $p$ of
$p^{-s}T_s$ survive evaluation? The valuation in that theorem is the
minimum over Laurent coefficients. Its proof allows cancellation at
a given point. The mixed-order version in \cref{thm:R7geom} requires
the indicated congruence class of primes.

\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883829}{10.5281/zenodo.25883829}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
Device programs and recorded outputs accompany the host checks.
The device logs document earlier runs. Rechecking a summary does
not repeat the enumeration that produced it.
For a direct computation of \cref{tab:frob}, use the split torus sums
in \cref{ss:data} for $1\le r\le5$, count the elliptic curve over the
prime field and iterate $a_{p^r}=a_p a_{p^{r-1}}-p a_{p^{r-2}}$
with initial value $a_1=2$. Compute the first five elementary symmetric
functions by Newton's identities and recover the remaining coefficients
by \ref{P2}. The accompanying programs \file{code/exact/split.cpp} and
\file{code/exact/verify.py} implement integer convolution and recovery.
The modular tests in \cref{comp:galois} can be checked by factoring
the given polynomials over the indicated finite fields.
The three boundary matrices and the involution calculations in
\cref{thm:boundary} are generated by \file{code/unified/boundary.py}.

The directory \file{code/jets} contains the period elimination, the
primitive operator, the independent jet tests and the calculation in
the primitive exterior square. In \file{code/r7pf}, \file{verify.py}
checks the leading operator coefficients used for exact precision.
The sum at the second section is reproduced by \file{code/r5/pencil.py}.
The finite congruence counts are checks on specialisations and are
separate from the all-level determinant bounds.

\section*{Provenance}
OpenAI ChatGPT and Codex assisted with mathematical development,
editing, calculations and review. The proofs are written mathematical
arguments. They have not been formally verified.

\end{document}